\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[sort,nocompress]{cite}
\usepackage{lmodern,amsmath,amssymb,amsthm,geometry}
\usepackage{enumitem,needspace}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={A Complete Proof of the Eaton--Moret\'o Conjecture},
 pdfsubject={Minimal positive character heights in blocks of finite groups},
 pdfauthor={Shengmin Zhang},pdfkeywords={Eaton--Moret\'o conjecture, character heights, defect groups, block induction},
 pdfdisplaydoctitle=true,bookmarksnumbered=true}
\setlist[itemize]{endpenalty=10000}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newtheorem{target}[theorem]{Conjecture}
\theoremstyle{definition}

\theoremstyle{plain}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\Syl}{Syl}
\DeclareMathOperator{\mh}{mh}
\DeclareMathOperator{\Out}{Out}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Lin}{Lin}
\newcommand{\N}{\mathrm{N}}
\newcommand{\C}{\mathrm{C}}
\newcommand{\OO}{\mathrm{O}}
\newcommand{\Z}{\mathrm{Z}}

\newcommand{\normal}{\mathrel{\unlhd}}

\DeclareMathOperator{\Br}{Br}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\GL}{GL}

\newcommand{\bM}{\mathbf M}

\newcommand{\bC}{\mathbf C}
\newcommand{\bJ}{\mathbf J}
\newcommand{\bA}{\mathbf A}
\newcommand{\bZ}{\mathbf Z}
\DeclareMathOperator{\SO}{SO}
\DeclareMathOperator{\Spin}{Spin}
\newcommand{\tJ}{\widetilde J}
\newcommand{\btJ}{\widetilde{\mathbf J}}
\newcommand{\tc}{\widetilde\chi}
\newcommand{\tb}{\widetilde b}
\newcommand{\tP}{\widetilde P}
\newcommand{\tM}{\widetilde M}
\newcommand{\ts}{\widetilde s}

\newcommand{\Res}{\operatorname{Res}}

\makeatletter
\newcommand*{\sectionanchor}[1]{\phantomsection\begingroup\protected@edef\@currentlabel{\p@section\thesection}\label{#1}\endgroup}
\newcommand*{\subsectionanchor}[1]{%
  \phantomsection
  \begingroup
    \protected@edef\@currentlabel{\p@subsection\thesubsection}%
    \label{#1}%
  \endgroup
}
\makeatother

\title{\bfseries\boldmath A Complete Proof of the Eaton--Moret\'o Conjecture}
\author{Shengmin Zhang\\
\small School of Mathematical Sciences, Peking University, Beijing 100871, China}
\date{}
\begin{document}
\maketitle
\begingroup
\renewcommand{\thefootnote}{}
\begin{NoHyper}
\footnotetext{Email address: \href{mailto:zhangshengmin26@stu.pku.edu.cn}{{\it zhangshengmin26@stu.pku.edu.cn}}}
\end{NoHyper}
\endgroup
\begin{abstract}
We prove that every $p$-block $B$ satisfies the Eaton--Moret\'o conjecture. Let $G$ be finite and $B$ a $p$-block of $G$ with nonabelian defect group $D$. If $p^r=\min\{\theta(1):\theta\in\Irr(D),\ \theta(1)>1\}$, $r$ is the least positive height $h_B(\chi)$ among $\chi\in\Irr(B)$. We reduce the problem to $G$ with $G/\Z(G)$ almost simple. If $p$ is odd, we study how $D$ acts on components $K_i$ and on height-zero characters $\theta_i$ of their blocks $b_i$.
\end{abstract}

\section{Introduction}
How does a defect group $D$ constrain the degrees $\chi(1)$ in its block $B$? Let $G$ be finite and $p$ a prime. If $B$ is a $p$-block of $G$, the height $h_B(\chi)$ of $\chi\in\Irr(B)$ satisfies $\chi(1)_p=|G:D|_p\,p^{h_B(\chi)}$. When $D$ is abelian, Kessar and Malle~\cite{KQ} establish $h_B(\chi)=0$. If $D$ is nonabelian, let $p^r$ denote the least nonlinear degree of $D$. Eaton and Moret\'o~\cite{EM} ask whether $r$ is the least positive $h_B(\chi)$.

\begin{target}[{Eaton--Moret\'o conjecture, {\rm Eaton and Moret\'o~\cite{EM}}}]\label{conj:EM}
Suppose that $B$ is a $p$-block of a finite group $G$ with defect group $D$.
Put $\mh(B)=\min\{h_B(\chi):\chi\in\Irr(B),\ h_B(\chi)>0\}$ and
$\mh(D)=\min\{r>0:p^r=\theta(1),\ \theta\in\Irr(D)\}$,
where $\min\varnothing=\infty$. Then, $\mh(B)=\mh(D)$.
\end{target}

Denote by (U) the bound $\mh(B)\le\mh(D)$ and by (L) the bound $\mh(D)\le\mh(B)$. Eaton and Moret\'o~\cite[Theorem~C]{EM} derive $\mh(D)\le\mh(B)$ from Dade's conjecture for $G$ in a suitable form. If $G$ is quasisimple and $B$ principal, Brunat and Malle~\cite{BM} prove that $\mh(B)=\mh(D)$. They also treat every $B$ of a finite reductive group $G$ in characteristic $p$. Moreover, if $p\ge5$, Malle and Schaeffer Fry~\cite[Theorem~3]{MSF} exclude $B$ violating (U) minimally with $G$ almost quasisimple. For principal $B$, Arranz et al.~\cite{AGS} prove that $\mh(B)\le\mh(D)$. If $G$ is $p$-solvable, Liu et al.~\cite{LWZZ} prove that $\mh(B)=\mh(D)$.

\begin{theorem}\label{EMtotal}
Let $B$ be a $p$-block of a finite group $G$ with defect group $D$. Then, $\mh(B)=\mh(D)$. In particular, $B$ satisfies the Eaton--Moret\'o conjecture.
\end{theorem}

Fix $p$. If (L) fails at $p$, choose a counterexample $B$ to (L). Otherwise choose $B$ violating (U). Then, minimize $(|G:\Z(G)|,|G|)$ lexicographically and call $B$ a \emph{minimal counterexample}. Put $r=\mh(D)$ and $K=\OO^p(G)$, the smallest normal subgroup of $G$ with $p$-group quotient.

\begin{theorem}\label{thm:reduction}
Suppose that $B$ is a minimal counterexample.
\par\noindent{\rm (i)}~The block $B$ is quasiprimitive, $G=KD$, $F^*(G)=K$ is quasisimple and $\C_G(K)=\Z(K)=\Z(G)$. Moreover, $G/K$ is an abelian $p$-group.
\par\noindent{\rm (ii)}~In \textup{(U)}, $\OO_p(G)=1$. If $p=2$, $D\cap K$ is nonabelian in both cases.
\par\noindent{\rm (iii)}~In \textup{(L)}, $\OO_p(G)=\Z(G)_p$, $D'\cap\Z(G)=1$ and $\mh(D/\Z(G)_p)=r>1$.
\end{theorem}

Section~\ref{sec:reduce} relates $h_B(\chi)$ to heights on $N\normal G$. If $D$ permutes the components $K_i$ of $N$ nontrivially, induction from index $p$ detects the action of $D$. Section~\ref{sec:preliminaries} proves that $K$ is quasisimple (Theorem~\ref{thm:reduction}). Then, Section~\ref{sec:large} treats $K/\Z(K)$ and establishes Theorem~\ref{EMtotal}.

\section{Preliminary results}\label{sec:reduce}

Choose a splitting $p$-modular system $(\mathcal K,\mathcal O,k)$ of characteristic $(0,p)$ with $k$ algebraically closed. Denote by $e_B$ the block idempotent over $\mathcal O$ or $k$. If $b$ on $N\normal G$ lies below $B$, some $D^g\cap N$ is a defect group of $b$, with $g=1$ for invariant $b$ \cite[Chapter~9]{NB}, \cite{L}. Write $\Irr_0$ for characters of height $0$.

\begin{lemma}\label{small}
Suppose that a nonabelian $p$-group $D$ satisfies $[D:T]\le n=p^{\mh(D)}$. Then, $D'\le T$, with $T'=D'$ if $[D:T]<n$. Each $\lambda\in\Lin(T)$ extends to $D$ or induces irreducibly with degree $n$. Nonlinear degrees on $T$ are at least $n/[D:T]$.
\end{lemma}
\begin{proof}
Since $[1_T^D,1_D]=1$, the remaining degree is $<n$ in $1_T^D$, so $D'\le T$. Characters trivial on $D'$ extend through $D/D'$. Otherwise reciprocity excludes linear constituents of $\theta^D$ for $\theta\in\Irr(T)$. Thus, $[D:T]\theta(1)\ge n$, with $\theta^D$ irreducible if $\theta(1)=1$. Hence, $T'=D'$ if $[D:T]<n$.
\end{proof}

\begin{lemma}\label{downtrace}
Let $\chi\in\Irr(B)$ be of height $h$ and $D\le U\le G$. Some constituent $\tau$ of $\chi_U$ satisfies $\tau(1)_p\le |U:D|_p p^h$. Thus, $\chi_D$ contains a linear character if $h<\mh(D)$.
\end{lemma}
\begin{proof}
Write $e_B=\Tr_D^G(z)$ over $\mathcal O$. On each $\tau$-isotypic space, $\Tr_D^U(z)$ acts as $1\otimes A_\tau$. Moreover, a stable lattice makes $\operatorname{tr}(A_\tau)$ integral. Hence, compare valuations in $\chi(1)=|G:U|\sum_\tau\tau(1)\operatorname{tr}(A_\tau)$.
\end{proof}

\begin{lemma}\label{normalQ}
Let $T\normal J$ be a $p$-subgroup and $j$ a block of $J$ of defect $E$.
\par\noindent{\rm (i)}~$e_j\in k\C_J(T)$. If $p$-subgroups satisfy $U\ge T$, projection modulo $T$ maps $\Br_U(e_j)$ to $\Br_{U/T}(\bar e_j)$.
\par\noindent{\rm (ii)}~$j$ dominates one block modulo $T'$, of defect $E/T'$. Its inflations lie in $\Irr_0(j)$ if $E'=T'$ and exhaust $\Irr_0(j)$ if $E=T$.
\end{lemma}
\begin{proof}
In a $U$-fixed coset modulo $T$ only $U$-fixed elements contribute in $k$. On central idempotents $\Br_T$ is idempotent. Since every defect contains $T$, no block maps to $0$, so $\Br_T(e_j)=e_j$.

Thus, $e_j$ is an orbit sum on $C=\C_J(T)$. Blocks of $C$ correspond to blocks of $CT'/T'$. By Burnside on $T/\Phi(T)$, $\C_{J/T'}(T/T')$ contains $CT'/T'$ with $p$-power index. Hence, each orbit under $J/T'$ lifts uniquely by block covering. By (i), $\bar e_j$ is a block. Apply \cite[Theorem~9.9]{NB} for $E/T'$ and \cite{KQ} if $E'=T'$. Conversely, if $E=T$, \ref{downtrace} and Clifford theory imply that $T'\le\ker\chi$ for $\chi\in\Irr_0(j)$.
\end{proof}

Let $G$ stabilize a block $b$ of $N\normal G$ below $B$. Put $R=D\cap N$ and $H=\N_G(R)$, so $G=NH$. Denote by $\mu(B,b)$ the least positive height in $B$ above $\Irr_0(b)$, with empty minimum $\infty$.

\begin{lemma}\label{pairs}
Suppose that $T\le H_0\le G$ and $\C_G(T)\le H_0$. If a maximal pair $(T,u)$ in $H_0$ extends to a maximal $G$-pair on $D_1\le H_0$, $T=D_1$.
\end{lemma}
\begin{proof}
From $T$ to $D_1$ take a subnormal chain $T=T_0\le\cdots\le T_m=D_1$. Since $\C_G(T_i)\le\C_G(T)\le H_0$, normal subpairs agree in $G$ and $H_0$. Thus, $T=D_1$.
\end{proof}

If $G=MD$ with $M\normal G$, the unique block $b$ below $B$ on $M$ is invariant of defect $D\cap M$, with $e_b=e_B$ \cite[Lemma~2.4]{EM}. Conversely, if $G/M$ is a $p$-group and $b$ invariant, \cite[Corollary~9.6 and Theorem~9.17]{NB} implies that $e_b=e_B$ and $G=MD$. For $\chi\in\Irr(B)$ above $\theta\in\Irr(b)$, since $|G:D|=|M:D\cap M|$, by \cite[Corollary~11.29]{I}
\begin{equation}\label{RR-cl}
 h_B(\chi)=h_b(\theta)+v_p(\chi(1)/\theta(1))\text{ and }\chi(1)/\theta(1)\mid |G:M|.
\end{equation}

\begin{lemma}\label{RR-lift}
Suppose that $G$ stabilizes $a$ on $N\normal G$ below $B$. The block $A$ of $U=ND$ over $a$ is of defect $D$. Each $\tau\in\Irr(A)$ induces with a constituent $\psi\in\Irr(B)$ of height at most $h_A(\tau)$, positive if $\tau_N$ contains $\theta$ with $h_a(\theta)>0$.
\end{lemma}
\begin{proof}
Since $e_A=e_a$ and $e_ae_B=e_B$, $\Br_D(e_A)\ne0$ in $k\C_N(D)$. Thus, $D$ is a defect group by $|D\cap N||U:N|=|D|$. Put $Y=N\N_G(D)$, so $U\normal Y$. The correspondent $C$ in $Y$ covers $A$ since $\Br_D(e_B)=\Br_D(e_C)$ at $D$ and $e_a$ is central. Choose $\eta\in\Irr(C)$ above $\tau$ by \cite[Theorem~9.4]{NB}. Then, $\eta(1)/\tau(1)\mid |Y:U|$, so $h_C(\eta)\le h_A(\tau)$.

Project $e_B$ onto $\mathcal OY$ by deleting coefficients outside $Y$. Denote the image by $z\in\Z(\mathcal OY)$. Since $\C_G(D)\le Y$, the Brauer image of $ze_C$ is the nonzero idempotent $\Br_D(e_C)$. Hence, $ze_C$ is invertible in $\Z(\mathcal OY)e_C$. If $z$ acts by $u$ on $\eta$, each diagonal coset block of $e_B$ on $\eta^G$ contributes trace $u\eta(1)$ by centrality. Thus, $\sum_{\psi\in\Irr(B)}[\eta^G,\psi]\psi(1)=|G:Y|u\eta(1)$. Compare $p$-valuations and apply transitivity \cite[Corollary~6.4]{NB}. If $h_a(\theta)>0$, \cite[Theorem~3.1(ii)]{NRTV} implies that $h_B(\psi)>0$.
\end{proof}

In either case $B$ is quasiprimitive by \cite[Theorem~9.14]{NB}. Indeed, $B$ covers blocks whose stabilizers contain $Z=\Z(G)$ and Fong--Reynolds leaves $D$ and $h_B(\chi)$ unchanged. Write $n=p^r$ with $r=\mh(D)<\infty$ by \cite{KQ}. Assume (U) fails minimally at $B$. Both bounds hold for smaller $(|G:Z|,|G|)$. Since (U) fails, $h_B(\chi)\notin[1,r]$ for $\chi\in\Irr(B)$.

\begin{theorem}\label{U-op}
If $B$ violates \textup{(U)} minimally, $\OO_p(G)=1$.
\end{theorem}
\begin{proof}
Suppose that $V=\Z(\OO_p(G))\ne1$ and $C=\C_G(V)$. By \ref{normalQ}(i) and quasiprimitivity $e_B$ is a block on $C$. Choose $W/C\in\Syl_p(G/C)$ containing $DC/C$. Then, $e_B$ remains a block on $W$ with defect $D$ by Brauer images. Thus, $DC/C=W/C$ by the $p$-extension formula.

\begin{itemize}
\item[{\bf Step 1.}] We show that $|D_1:(D_1)_\lambda|=n$.
\end{itemize}
Let $\delta\in\Irr(D_1)$ be of degree $n$ for any defect group $D_1$ of $B$, with $\lambda$ below $\delta$ on $V$. By \ref{RR-lift} over $V$, some constituent of $\delta^G$ in $B$ is of height $\le r$, so of height $0$. By \ref{downtrace} and Clifford theory $\lambda$ extends to a conjugate $D_2$ of $D$. Conjugate $(D_1)_\lambda$ within $G_\lambda$ into $CD_2$ by Sylow conjugacy. Then, write $Q_1=(D_1)_\lambda^g$ for the conjugate. Since $\Br_{Q_1}(e_B)\ne0$, conjugate $Q_1$ further into $D_2$. Thus, $\lambda$ extends to $(D_1)_\lambda$. If $\lambda$ extended to $D_1$, twisting $\delta$ would contradict $\mh(D_1/V)>r$. Indeed, minimality for $G/V$ yields $\mh(D_1/V)>r$ since $B$ dominates a block of defect $D_1/V$ \cite[Theorem~9.9(b)]{NB}. Hence, an extension to $(D_1)_\lambda$ induces irreducibly with degree between $n$ and $\delta(1)$.

\begin{itemize}
\item[{\bf Step 2.}] We construct $\eta\in\Irr(A)$ with $0<h_A(\eta)\le r$.
\end{itemize}
Take $D_1=D$ and set $Q=D_\lambda$ and $Y=\N_G(Q)$. Then, $Q\normal D$ by \ref{small}. Moreover, $Q'<D'$ since the inducing character of $Q$ is nontrivial on $D'$. Choose a block summand $A$ of $f=\Br_Q(e_B)$ in $Y$ surviving at $D$. Hence, by transitivity of Brauer maps $D$ is a defect group of $A$. By \ref{normalQ}(ii), $A$ dominates a block of defect $D/Q'$. Since $D/Q'$ is nonabelian, choose $\bar\eta$ by \cite[corollary to Theorem~A]{BHZ} with $h(\bar\eta)>0$. Its inflation $\eta\in\Irr(A)$ is of positive height.

Choose $\mu$ under $\eta$ on $Q$, necessarily linear. Then, put $\nu=\mu_V$ and $L=\ker\nu$, with $I=G_\nu$ and $Y_0=I\cap Y$. The Clifford correspondent $\psi$ over $\nu$ contains $\mu$ on $Q$, so $Q'L\le\ker\psi$. Modulo $L$, $\bar Y_0=\N_{\bar I}(\bar Q)$ and $\Br_{\bar Q}(a)=\bar f$ for the image $a$ of $e_B$ in $k\bar I$ by \ref{normalQ}(i). The block $c$ of $\bar\psi$ lies under $\bar f$ since $f$ is a sum of blocks on $\C_G(Q)\le Y_0$. Indeed, the integral lift of $f$ acts as $1$ on $\eta$ and on $\psi$.

Let $\bar T$ be a defect group of $c$. Since $\Br_{\bar T}(a)\ne0$, we obtain that $Q\le T\le D_1$ for some defect group $D_1$ of $B$. If $T>Q$, $\mu$ extends to $D_1$. Otherwise $\mu^{D_1}$ is irreducible of degree $n$ by \ref{small}, contradicting Step~1 for $\nu$ since $T\le(D_1)_\nu$. Also, $D_1'V=Q'V$ by $\mh(D_1/V)>r$ and \ref{small}, trivially if $D_1/V$ is abelian. Hence, $D_1'=Q'(D_1'\cap V)\le Q'L$. Thus, $\nu$ extends to $T$ and $\bar T'=\bar Q'$, also if $T=Q$. By \ref{normalQ}(ii), $h_c(\bar\psi)=0$, so $0<h_A(\eta)=\log_p|D:T|\le r$.

\begin{itemize}
\item[{\bf Step 3.}] We lift $\nu$ to a character of $B$ of height $\log_p|D:T|$.
\end{itemize}
Extend a maximal $c$-pair on $\bar T$ to a maximal pair on $\bar E$ under $a$. Again $E\le D_2$ for a defect group of $B$, so $Q\normal D_2$ by \ref{small}. Thus, $\bar E\le\bar Y_0$ and $\bar E=\bar T$ by \ref{pairs}. In $\bar I$ apply \ref{RR-lift} over $V/L$ to the extension on $\bar T$. Inflate the resulting character of height $0$ to $I$ and induce irreducibly to $G$ by Clifford theory. Thus, on $C$ the idempotent puts the character in $B$ with degree of $p$-part $|G:T|_p$. Since $0<\log_p|D:T|\le r$, (U) holds for $B$, a contradiction.
\end{proof}

Suppose that $B$ violates (L) minimally. Choose $\chi\in\Irr(B)$ of height $0<h<r$. Every section $H$ of $G$ satisfies $|H:\Z(H)|\le|G:Z|$.

\begin{prop}\label{L-op}
Then, $\OO_p(G)=Z_p$ is cyclic and $\chi$ lies over a faithful $\lambda\in\Lin(Z_p)$ extending to $D$. In particular, $D'\cap Z=1$ and $\mh(D/Z_p)=r$.
\end{prop}
\begin{proof}
Suppose that $1\ne U\normal G$ is a $p$-subgroup in $\ker\chi$. Let $\bar B$ be the block of $\bar\chi$ modulo $U$ with defect $\bar T$. Since $h-\log_p(|D|/|T|)\ge0$, $|D|/|T|<p^r$. In $Y=\N_G(T)$ the block $a$ dominating the correspondent $\bar a$ of $\bar B$ lies under $\Br_T(e_B)$ by \ref{normalQ}(i). Thus, its defect group $E$ satisfies $T\le E\le D_1$ for some defect group $D_1$ of $B$. Hence, $D_1'=T'$ by \ref{small}.

Thus, $E$ centralizes $T/\Phi(T)$. Its centralizer $M$ in $Y$ is a $p$-extension of $C=\C_Y(T)$ by Burnside. Blocks correspond on $C,\bar C$, so unique covering matches orbits on $M,\bar M$. By \cite[Theorem~9.9]{NB} the defect $E$ below $a$ maps to a defect below $\bar a$, necessarily $\bar T$. Hence, $E=T$ and Brauer correspondence makes $T$ conjugate to $D$. This contradicts minimality since $\bar\chi$ is of height $h<r\le\mh(T/U)$.

Put $V=\OO_p(G)$. By \ref{downtrace} and Clifford theory $V'\le\ker\chi$, so $V'=1$. Take $\lambda$ under $\chi$ on $V$ with Clifford correspondent $\psi$ on $I=G_\lambda$. Its block $c$ lies under $e_B\in k\C_G(V)$ by \ref{normalQ}(i). Since $\C_G(T)\le I$ for $T\ge V$, a maximal $c$-pair on $T$ extends to a maximal $B$-pair on $D_1$. By \ref{small},
$0\le h_c(\psi)=h-\log_p|D_1:T|<r-\log_p|D_1:T|\le\mh(T)$.
Thus, \ref{downtrace} extends $\lambda$ linearly to $T$ and to $D_1$ since $T'=D_1'$ by \ref{small}. Now, $D_1\le I$, so $T=D_1$ by \ref{pairs}.

By minimality $I=G$ and $\ker\lambda=1$. Hence, $V=Z_p$ is cyclic and $D'\cap Z=1$ since $\lambda$ extends faithfully on $Z_p$. Twisting by extensions of powers of $\lambda$ yields $\mh(D/Z_p)=r$.
\end{proof}

In both cases $G=\OO^{p'}(G)$. Indeed, restriction to a normal subgroup $M$ of $p'$-index leaves $h_B(\chi)$ unchanged. Moreover, each character below $B$ occurs by \cite[Theorem~9.4]{NB}.

\begin{lemma}\label{base}
Some normal subgroup $N=K_1\cdots K_m$ is a central product of quasisimple $K_i$. Moreover, the action of $G$ on $\{K_1,\ldots,K_m\}$ is transitive and $\Z(N)\le Z$.
\par\noindent{\rm (i)}~Let $b$ below $B$ on $N$ be the product of blocks $b_i$. Then, $R=D\cap N$ is the product of noncentral defects $R_i=D\cap K_i$.
\par\noindent{\rm (ii)}~No $b_i$ is nilpotent. Moreover, in \textup{(U)}, $\Z(K_i)$ is cyclic of $p'$-order.
\end{lemma}
\begin{proof}
Choose $L/Z$ minimal normal in $G/Z$. Suppose that the block $b_L$ of $L$ below $B$ with defect $Q=D\cap L$ is nilpotent. By \cite[Theorem~2.6]{BHZ} a central $p'$-extension of $J$ with $Q\normal J$ and $J/Q\simeq G/L$ admits a block with defect $D$ and the same heights as $B$. Choose a maximal pointed group $Q_\delta$ on $L$. Moreover, by \cite[Proposition~3.4, Remark~3.5 and Theorem~7.5]{CMT}, $J$ extends $\Z(Q)$ by $\N_G(Q_\delta)/\C_L(Q)$ with the conjugation action. Thus, $Z_p\le\Z(Q)$ is central in $J$. Its Sylow lift stays central since $J$ lifts through a central $p'$-kernel. If $QZ=L$, $Q$ is normal in $G$, contradicting \ref{U-op} or \ref{L-op}. Thus, the index is $\le|G:L||Q:Z_p|<|G:Z|$, impossible.

Central defect implies nilpotence, so $Q\not\le Z$. Moreover, $L/Z$ is nonabelian since otherwise $L$ is nilpotent. Take last derived subgroups $K_i$ of the preimages $L_i$ of the simple factors of $L/Z$. Since $[L_i,L_j]\le Z$ for $i\ne j$ and $K_i$ is perfect, $[K_i,K_j]=1$. Thus, $L=NZ$. Lift through the central kernel of $\prod_i K_i\times Z\to L$. By central $p'$-summands and \cite[Theorem~9.9]{NB}, the block above $b_L$ maps its product defect onto $Q$. Intersecting with $N$ yields $R=\prod_iR_i$ since $Z_p\cap N$ lies in $\prod_i R_i$. If some $b_i$ were nilpotent, transitivity under $G$ would make all $b_i$ nilpotent. Thus, nilpotence descends to $b_L$ by products and central quotients. In (U), $Z$ is a $p'$-group. Moreover, its character below $B$ is faithful by minimality modulo $Z_0$, the kernel on $Z$.
\end{proof}

\begin{lemma}\label{fusion-project}
Let $a$ be invariant on $N\normal X$ with $X/N$ a $p$-group. Given a defect group $E$ above $a$ and a homomorphism $\pi$ on $X$, suppose that $\pi(E\cap N)\le\pi(E)'$. Then, every $p'$-automorphism $\alpha$ in the fusion of $a$ satisfies $\pi\alpha=\pi$.
\end{lemma}
\begin{proof}
Choose a maximal $a$-pair on $R=E\cap N$. Each subpair $(P,a_P)$ determines a unique block $c_P$ over $a_P$ in the $p$-extension $\C_X(P)/\C_N(P)$. If $P\normal Q\le R$, apply $\Br_Q$ to $e_{c_P}e_{a_P}=e_{a_P}$ and multiply by $e_{a_Q}$. Adding the conjugate idempotents under $\C_X(Q)$ for the orbit of $a_Q$ yields $\Br_Q(e_{c_P})e_{c_Q}=e_{c_Q}$. Hence, subnormal chains embed the subpairs $N$-equivariantly into a maximal pair on $E_1$ conjugate to $E$, with $E_1\cap N=R$.

In the saturated fusion system \cite{L}, $E_1\cap\ker\pi$ is strongly closed. The quotient on $A=\pi(E_1)$ is saturated \cite[Theorems~A.9--A.10]{DGPS} with $\pi$-projected fusion. Hence, given $s,s^g\in E_1$ write $g=dn$ with $d\in E_1$ and $n\in N$. Then, $(s^d)^{-1}s^g\in R$, so $\pi(s^g)\equiv\pi(s)\pmod{A'}$. Each homomorphism $A\to\mathbb F_p$ is stable. Thus, \cite[Corollary~1.2]{DGPS} implies that $\mathcal F=\mathcal F_A(A)$, so $\pi\alpha=\pi$.
\end{proof}

\begin{lemma}\label{move}
If $D$ moves some $K_i$, $\mh(D/R')=1$. Thus, $D$ can move $K_i$ only in \textup{(U)}.
\end{lemma}
\begin{proof}
Let $D_i$ stabilize a moved component $K_i$ and let $\pi_i$ denote the action of $ND_i$ on $K_i/\Z(K_i)$. Since $\Br_{D_i}(e_b)\ne0$ and $|D_i|=|R||ND_i:N|$, $D_i$ is a defect group over $b$.

If $\pi_i(R)\not\le\pi_i(D_i)'$, choose $\lambda\in\Lin(\pi_i(D_i))$ nontrivial on $\pi_i(R)$. Its pullback to $D_i$ is nontrivial on $R_i$ alone among the $R_j$. Choose $D_i\le M<D$ of index $p$ in $D$. The transfer character $\rho$ of $M$ satisfies $\rho(u)=\prod_{t\in D_i\backslash M}\lambda(tut^{-1})$ for $u\in R$ since $R\normal D$ lies in $D_i$. Only the identity coset contributes on $R_i$. Moreover, $\rho$ is trivial on $R_j$ whenever $K_j$ lies outside the $M$-orbit of $K_i$. The $D$-orbit of $K_i$ consists of $p$ distinct $M$-orbits since $D_i\le M\normal D$. Hence, $\rho^D$ is irreducible of degree $p$ and trivial on $R'$.

Suppose that $\pi_i(R)\le\pi_i(D_i)'$. Apply \ref{fusion-project} with projection to $K_i/\Z(K_i)$. Indeed, let $\alpha$ on $P\le R_i$ be a $p'$-automorphism in the fusion of $b_i$. Its inducing element centralizes $\Z(K_i)_p$, so $\alpha$ extends to $P\Z(K_i)_p$ without changing its action on $P$. Adjoining $\Z(K_i)_p$ leaves $\C_{K_i}(P)$ and the subpair block unchanged since $\Z(K_i)_p$ belongs to the maximal pair. Extend $\alpha$ by $1$ on the remaining direct factors $K_j$. The central quotient induces fusion in $b$ on $P\Z(K_i)_p\prod_{j\ne i}R_j$. Thus, $\alpha$ acts trivially modulo $\Z(K_i)$ and fixes $P\cap\Z(K_i)$ pointwise. Since $p$ does not divide $|\alpha|$, $\alpha=1$. Hence, $b_i$ is nilpotent, contrary to \ref{base}.
\end{proof}

\begin{lemma}\label{rank}
Suppose that $X$ is a nonabelian $p$-group with $d(X/\Z(X))\le3$, where $d(Y)$ denotes the generator number of $Y$. Then, $\mh(X)=1$. Moreover, $d(P)\le3$ for each $p$-subgroup $P\le\Out(S)$ of a nonabelian finite simple $S$.
\end{lemma}
\begin{proof}
Choose $M\ge[X',X]$ maximal in $X'$. In $Y=X/M$ we obtain that $|Y'|=p$, so $Y^p\le\Z(Y)$. The alternating commutator form on $Y/\Z(Y)$ is nondegenerate. Thus, $d(Y/\Z(Y))=2$, since $2$ is the only positive even integer $\le3$. Hence, $Y$ contains an abelian subgroup of index $p$.

By \cite[\S2.5]{GLS}, $|\Out(S)|\le4$ for alternating or sporadic $S$. If $S$ is of Lie type, let $\Delta$ denote the diagonal subgroup of $\Out(S)$ and $\Phi,\Gamma$ the field and graph subgroups. Their $p$-subgroups are cyclic except for $\Delta\simeq C_2^2$ in type $D_{2m}$. Then, $\Phi$ centralizes $\Delta$ and a graph involution $\gamma$ permuting two nonidentity elements of $\Delta$. Thus, Sylow $2$-subgroups embed in $D_8\times\Phi$. Projection to $D_8$ yields $d(P)\le3$.
\end{proof}

\section{Reduction to one component}\label{sec:preliminaries}
\subsection{Blocks and the action on components}
With $N,b,R$ as in Lemma~\ref{base} put $U=ND$, let $A$ be its block over $b$, and put $H=\N_G(R)$, $J=\N_N(R)$. Thus, $H$ is proper by \ref{U-op} or \ref{L-op}. Denote by $j$ and $c$ the Brauer correspondents of $b$ and $B$ in $J$ and $H$.

\begin{lemma}\label{local-use}
Suppose that $U<G$.
\par\noindent{\rm (i)}~In \textup{(L)}, $\chi$ lies over $\Irr_0(b)$ and some constituent $\tau$ on $U$ over $\Irr_0(b)$ satisfies $h_A(\tau)\le h$, so $h_A(\tau)=0$.
\par\noindent{\rm (ii)}~In \textup{(U)}, $\mu(A,b)=r$. If $\tau\in\Irr(A)$ satisfies $h_A(\tau)\le r$, $\tau$ lies over a character of $b$ extending to $ND_1$ for some $G$-conjugate $D_1$ of $D$.
\end{lemma}
\begin{proof}
In (i), \ref{downtrace} and minimality yield $\tau\in\Irr_0(A)$ since $A$ is of defect $D$ by \ref{RR-lift}. Apply \eqref{RR-cl} and conjugacy on $N$. In (ii), $\mh(A)=r$ by minimality. Thus, each $\tau$ lifts by \ref{RR-lift} to height $0$ in $B$. By \ref{downtrace} its restriction to $U$ contains $\rho\in\Irr_0(A)$. That constituent restricts irreducibly to $N$ by \eqref{RR-cl}. Then, apply conjugacy on $N$.
\end{proof}

\begin{prop}\label{common-transfer}
Suppose that an $H$-equivariant bijection $\Irr_0(b)\to\Irr_0(j)$ induces block-isomorphic triples for $\theta$ and its image at inertia in $G$ and $H$. Then, $G=ND$ and $R$ is nonabelian.
\end{prop}
\begin{proof}
Since $\N_G(D)\le H$, $c$ is of defect $D$. Moreover, $e_j=\Br_R(e_b)$ is central in $kH$ and $\Br_D(e_ce_j)=\Br_D(e_Be_b)=\Br_D(e_B)\ne0$. Thus, $c$ covers $j$. By \cite[Corollary~3.10]{NS}, the characters of $B$ over each $\theta\in\Irr_0(b)$ match at equal heights those of $c$ above its image. Choose one $\theta$ per $H$-orbit, equivalently per $G$-orbit. Moreover, by \ref{normalQ} in $J$ the local characters are precisely $\psi\in\Irr(c)$ trivial on $R'$. Thus, the lemma in $H$ matches their heights with those in $c_0$, a block of defect $D/R'$ in $H/R'$.

In (L) minimality excludes $\chi$ above $\Irr_0(b)$ since $\mh(D/R')\ge r$. Hence, $G=ND$ by \ref{local-use} and $R$ is nonabelian by \cite{KQ}. In (U) $\mh(D/R')=\mu(B,b)>r$ by minimality. Hence, $R'\ne1$. If $U<G$, restrict the triples to $U$ and compare $A$ with blocks on $\N_U(R)/R'$, so $\mu(A,b)=\mh(D/R')$, contradicting \ref{local-use}.
\end{proof}

\begin{lemma}\label{known}
{\rm Proposition~\ref{common-transfer}} holds as follows.
\par\noindent{\rm (i)}~Assume $p=2$ or $R_i$ cyclic.
\par\noindent{\rm (ii)}~Each $S_i=K_i/\Z(K_i)$ is alternating, sporadic, $ {}^2F_4(2)'$ or of Lie type in characteristic $p$.
\par\noindent{\rm (iii)}~Each $S_i$ is of type $A$ or $ {}^2A$, or $p$ is odd and $b_i$ unipotent on a natural cover $K_i$ of type $D$ in characteristic $\ne p$.
\end{lemma}
\begin{proof}
If $p=2$, apply \cite[Theorem~7.1]{NS} to $b$ with \cite[proof of Theorem~14.6]{RuhstorferAMPrimeTwo}. For defect $R$, Brauer correspondence selects $j$ for $b$. Suppose that $p$ is odd. Work in $\N_{K_i}(R_i)$. If $R_i$ is cyclic, \cite[proof of Theorem~2.7]{BHZ} treats $b_i$ with \cite[Theorem~1.1]{KoshitaniSpathCyclicDefect}.

When $S_i$ is sporadic, $ {}^2F_4(2)'$ or one of $A_5,\ldots,A_8$, see the checks for $K_i$ in \cite[Alperin--McKay conjecture]{BreuerAM}. If $K_i=2.A_n$ and $n\ge9$, apply \cite[Corollary~8.3]{SpaReduction} including spin. In characteristic $p$ apply \cite[Lemma~7.4]{BroughRuhstorferMax}. In (iii) for $K_i$ apply \cite[Theorems~7.1 and~9.1]{TangFurtherAM} to $b_i$. If an exceptional $p'$-kernel $W$ acts trivially, $b_i$ belongs to the central summand for $1_W$.

Apply \cite[Theorem~6.1 and Corollary~6.3]{NS} to $N$ with local groups $\N_{K_i}(R_i)$. On $\prod_i K_i$ tensor the maps for $b_i$ on tuples trivial on $W=\ker(\prod_i K_i\to N)$. Moreover, permutations of isomorphic $K_i$ induce identical cocycles on both products $\bigotimes_i V_i$ and $\bigotimes_i V_i^{\rm loc}$ of projective representations $V_i,V_i^{\rm loc}$. Since scalars agree, both descend modulo $W$. By \cite[Corollary~6.3]{NS} the relation descends. Locally, $\prod_i\N_{K_i}(R_i)$ equals $J$ since $R_i=R\cap K_i$. Only conjugates of $b_i$ enter the construction.
\end{proof}

Write $X=G/N$, $P=DN/N\simeq D/R$ and $Y=G[b]$ for Dade's ramification group. Thus, $E=Y/N$ consists of degrees $x\in X$ admitting homogeneous units in the $X$-graded algebra $\mathcal A=(\mathcal OG e_b)^N$. Put $C=\Z(\mathcal ON e_b)$. Moreover, $X$ acts by conjugation on $\mathcal A$.

\begin{lemma}\label{ram}
We have that $e_B\in\mathcal OY$, and $PE/E\in\Syl_p(X/E)$. Moreover, $Y$ fixes every $\theta\in\Irr(b)$ and normalizes each factor $K_i$.
\end{lemma}
\begin{proof}
By quasiprimitivity and \cite[Theorem~3.5(i)]{Murai}, $B$ uniquely covers an invariant block of $Y$, so $e_B$ is its idempotent. Similarly, choose $W/Y\in\Syl_p(X/E)$ containing $PE/E$. By Brauer images $D$ remains a defect group in $W$, so $PE/E=W/Y$ by the $p$-extension formula. Homogeneous units make $Y$ act on $\mathcal ON e_b$ by inner automorphisms. Moreover, $Y\le N\C_G(R)$ by \cite[Theorem~3.13]{Murai}, so \ref{base} implies that $Y$ normalizes every $K_i$.
\end{proof}

\begin{lemma}\label{twisted}
Let $\theta\in\Irr_0(b)$, $I=G_\theta$, and assume $\theta$ extends to $ND$. Put $X_0=I/N$. Represent the inverse Clifford class of $\theta$ on a cyclic central extension $\pi:\Gamma\to X_0$ with kernel $W$ and faithful character $\omega$.
\par\noindent{\rm (i)}~Thus, the characters of $B$ over $\theta$ correspond to the characters above $\omega$ in a union of blocks of $\Gamma$. Their defects project into $X$-conjugates of $P$.
\par\noindent{\rm (ii)}~For a corresponding character $\xi$ in a block of defect $F$ the original height is $h(\xi)+\log_p(|P|/|\pi(F)|)$.
\par\noindent{\rm (iii)}~If $X=PE$, $I=G$, and one block of $\Gamma$ occurs. Up to conjugacy $\pi(F)$ equals $P$ and $\mh(F)=\mh(P)$.
\end{lemma}
\begin{proof}
Choose a projective extension $V$ of $\theta$ on a stable lattice whose cocycle $\alpha$ takes values in $\mu_\infty$ (roots of unity) \cite[Chapter~11]{I}. Then, write $u_x$ for the basis of $\mathcal O_{\alpha^{-1}}X_0$. On $N$-fixed elements $ge_b\mapsto V(g)\otimes u_{gN}$ is scalar by Schur, inducing an $X_0$-map $\rho$ into $\mathcal O_{\alpha^{-1}}X_0$. By \ref{ram} and Clifford induction, $\rho(e_B)$ selects precisely the characters above $\omega$ corresponding to $\Irr(B\mid\theta)$. Hence, modulo the maximal ideal of $\mathcal O$, the scalar quotient of $\mathcal O\Gamma$ becomes the central summand of $k[\Gamma/W_p]$ for $\bar\omega$. Thus, blocks correspond modulo $W_p$. Relative traces on $X_0$ detect defect images since preimages under $\pi$ induce identical invariants and traces.

Write $e_B$ as a trace from $ND$ and project its coefficient onto $Y$ since $Y\normal G$ supports $e_B$. Mackey restriction to $I$ followed by $\rho$ yields traces from $X_0\cap P^x$ for $x\in X$. In each selected block center $C_0$ one trace is invertible since $C_0$ is local. Thus, (i) follows. In (ii) compare $[G:I]\theta(1)\xi(1)$ with $|G:D|_p=|N:R|_p|X:P|_p$.

If $X=PE$, $I=G$ by \ref{ram}. On $E$ reduction of $\rho$ induces an isomorphism from $(\mathcal OY e_b)^N$ modulo $\operatorname{rad}(C)$ to $k_{\bar\alpha^{-1}}E$ since each component of degree $x\in E$ is free of rank $1$ over $C$ on a unit. Central idempotents in $k_{\bar\alpha^{-1}}E$ lift centrally. Indeed, they involve only $p'$-elements by the central $p'$-extension for $\bar\alpha^{-1}$. In each such degree $x$ normalize the basis unit $u_x$ by $u_x^{|x|}=1$. Since powering by $|x|$ is bijective on $1+\operatorname{rad}(C)$, $u_x$ lifts uniquely with $\hat u_x^{|x|}=1$. Conjugation lifts via Teichm\"uller units $u\in\mathcal O^\times$. Lift coefficients of each idempotent $e$ to an invariant preimage of $e$. Then, lift $e$ in the complete center. Thus, $e_B$ maps to one block on $E$, uniquely covered since $X/E$ is a $p$-group.

Apply \ref{RR-lift} to an extension over $ND$. By (ii) a lift of height $0$ implies that $\pi(F)=P$ up to conjugacy. Splitting on $P$ extends $\omega$ to $\pi^{-1}(P)$, so all characters of $W_p$ extend to $F$. Twisting by extensions yields $\mh(F)=\mh(P)$.
\end{proof}

\begin{prop}\label{projection-bound}
In \textup{(U)}, $\mh(P)>r$. In either case, if $X=PE$, $G=ND$.
\end{prop}
\begin{proof}
In (U) choose $\psi$ of height $0$ over $b$ on the preimage $M$ of a Sylow $p$-subgroup of $X$ containing $P$. Then, $\psi$ extends some $\theta\in\Irr_0(b)$ by \eqref{RR-cl}. Corestriction implies that $[\alpha]$ is of $p'$-order $t$. Taking $t$th roots of a cochain trivializing $\alpha^t$ permits $|W|=t$ in \ref{twisted}. Moreover, by \ref{RR-lift} a character in $\Irr_0(B)$ lies above $\theta$. Thus, its defect is isomorphic to $P$ by \ref{twisted}(i),(ii). Each character of that $\omega$-block of $\Gamma$ lie over $\omega$. Since projective matrices on $Z$ are scalar by Schur's lemma, $NZ/N$ lifts centrally to $\Gamma$. Hence, $|\Gamma:\Z(\Gamma)|\le|G:NZ|$ and minimality implies that $\mh(P)>r$.

Suppose that $X=PE$ and $U<G$. In (U), a character of height $r$ in $A$ lies over some $\eta$ extending to a conjugate of $U$ by \ref{local-use}. Since $Y$ fixes $\eta$, conjugation yields an extension to $U$. Thus, Gallagher's theorem yields $\lambda\in\Irr(P)$ of degree $p^r$, impossible. In (L), by \ref{local-use} a constituent of $\chi_U$ extends its restriction $\eta$ to $U$. Apply \ref{twisted}(iii) to $\eta$. Thus, as above $|\Gamma:\Z(\Gamma)|\le|G:NZ|$, while $h(\xi)=h$ and $\mh(F)=\mh(P)\ge r$. This contradicts minimality.
\end{proof}

Outside \ref{known}, $p$ is odd and $S_i=K_i/\Z(K_i)$ is of Lie type in characteristic $\ne p$. Moreover, a Sylow $p$-subgroup of $\Out(S_i)$ is abelian and normal unless $p=3$ in type $D_4$ \cite[Section~2.5]{GLS}.

Put $D_i=\N_D(K_i)$ and $P_i=D_i/R$. Denote by $V_i$ the image of $D_i$ on $S_i$. Then, $V_i\cap S_i$ is the image of $R_i$. Indeed, $\Br_{D_i}(e_b)\ne0$, so $\Br_{D_i}(e_{b_i})\ne0$ by factorization. Thus, $D_i$ is a defect group in $K_iD_i$ by orders. Since $K_i$ is perfect, $K_i\C_{K_iD_i}(K_i)$ induces precisely the inner automorphisms of $S_i$. Intersect $D_i$ with $K_i\C_{K_iD_i}(K_i)$ and apply the product formula for $D_i$.

In (U) suppose that $L\le\Out(K_i)$ is a $p$-group stabilizing $b_i$ and fixing $\Z(K_i)$ pointwise. Denote by $J_i(L)$ an extension of $K_i$ by $L$ inducing the given action on $K_i$. Indeed, the classes governing existence in $H^3(L,\Z(K_i))$ and uniqueness in $H^2(L,\Z(K_i))$ vanish since $(|L|,|\Z(K_i)|)=1$. Thus, actions through $L$ induce pullbacks of $J_i(L)$ up to equivalence. Denote by $\mathcal E_i(L)$ the characters in $\Irr_0(b_i)$ extending to $J_i(L)$.

\begin{lemma}\label{choice}
Suppose that \textup{(U)} fails minimally at $B$.
\par\noindent{\rm (i)}~$\mathcal E_i(L)$ is nonempty and $\sum_{\eta\in\mathcal E_i(L)}(\eta(1)/|K_i:R_i|_p)^2\equiv0\pmod p$.
\par\noindent{\rm (ii)}~Suppose that $T\le P$. Choose a representative $K_i$ in each $T$-orbit and $\eta_i\in\mathcal E_i(L)$ for the image $L$ of $T_i=T\cap P_i$ in $\Out(K_i)$. Transport $\eta_i$ around each orbit. Hence, their product $\theta$ extends over $T^*$, the preimage of $T$ in $U$.
\end{lemma}
\begin{proof}
The block $a$ in $J_i(L)$ is nonnilpotent by \ref{base} and \ref{fusion-project}. For defect $Q$ over $R_i$, $\operatorname{foc}(a)\le R_i$ since $L$ is abelian. By \eqref{RR-cl} and Gallagher, $\Res_{K_i}$ maps $\Irr_0(a)$ onto $\mathcal E_i(L)$ with fibers of size $|L|$. Apply \cite[Theorem~1.1 and following paragraph]{KLN} to $a$. Divide the resulting sum by $|L|$ for (i), since
$v_p(\sum_{\xi\in\Irr_0(a)}\xi(1)^2)>2v_p(|K_i:R_i|)+v_p(|Q:\operatorname{foc}(a)|)\ge2v_p(|K_i:R_i|)+v_p(|L|)$.

In (ii) extend $\prod_i K_i$ by $T$. Modulo $W=\ker(\prod_i K_i\to N)$ the extension recovers the preimage of $T$ by coprimeness. Then, over $T_i$ project onto $K_i$ modulo $\prod_{j\ne i}K_j$. Tensor induction of the extension of $\eta_i$ restricts to the tensor on $K_i^T$. The product over all $T$-orbits is trivial on $W$ since each $b_i$ determines its character on $\Z(K_i)$.
\end{proof}

\begin{lemma}\label{test}
In \textup{(U)} suppose that $P\cap E\le T<P$, $|P:T|=p$ and $\theta\in\Irr_0(b)$ extends over the preimage of $T$ in $U$. Then, some $\N_X(TE)$-conjugate of $P$ fixes $\theta$. If $P$ fixes $\theta$, it extends to $U$.
\end{lemma}
\begin{proof}
Inducing to $U$ yields relative degrees totaling $p$, so heights are $\le1$. By \ref{RR-lift} and \ref{downtrace} as in \ref{local-use}, $\theta$ extends to a conjugate of $U$, even if $U=G$. By \ref{ram} conjugate within $X_\theta$ so that $TE\le P^gE\le X_\theta$. Both $PE$ and $P^gE$ normalize $TE$ by index. Thus, Sylow conjugacy modulo $E$ makes $PE$ and $P^gE$ conjugate in $\N_X(TE)$. If $P\le X_\theta$, choose $P^gE=PE$. The two defects in $YD$ are conjugate there by \ref{ram}, so $\theta$ extends to $U$.
\end{proof}

\subsection{Cyclic extensions of defect groups}\label{lg-start}
\begin{lemma}\label{pcentral}
Let $T$ be a defect group of $b$ on $X$ with modular idempotent $e$.
\par\noindent{\rm (i)}~Some $p'$-element $v\in\C_X(T)$ occurs in $e$ with nonzero coefficient. Moreover, each such $v$ satisfies $T\in\Syl_p(\C_X(v))$.
\par\noindent{\rm (ii)}~Then, $T\in\Syl_p(\C_X(\OO^p(\C_X(T))))$.
\end{lemma}
\begin{proof}
The coefficient at $g$ in the lift of $e$ equals $\Phi(g^{-1})/|X|$ for the regular block character $\Phi$. Projectivity implies that $\Phi$ vanishes on $p$-singular elements \cite{NB}. Since $\Br_T(e)\ne0$, some $v$ occurs. If $T\le U\in\Syl_p(\C_X(v))$, its coefficient survives in $\Br_U(e)$, so $U=T$. Now, $v\in\OO^p(\C_X(T))$ implies (ii).
\end{proof}

\begin{lemma}\label{pscalar}
Suppose that $\rho:X\to Y$ is onto with central kernel and $U\in\Syl_p(\rho^{-1}(T))$ for a $p$-subgroup $T\le Y$.
\par\noindent{\rm (i)}~Property {\rm \ref{pcentral}(ii)} lifts from $T$ to $U$ and descends for a $p'$-kernel.
\par\noindent{\rm (ii)}~If $D$ is a defect group in $X$, $\rho(D)$ satisfies {\rm \ref{pcentral}(ii)}.
\end{lemma}
\begin{proof}
A $p'$-element lifts to a $p'$-element by taking the $p'$-part. If a $p'$-element $x$ centralizes a $p$-element $y$, their lifts centralize each other for $p'$-order lifts of $x$ and $p$-power lifts of $y$, since a central commutator $[u,v]$ is of order dividing $(|u|,|v|)$. Thus, $\rho$ maps $p'$-elements of $\C_X(U)$ onto those of $\C_Y(T)$. A violating $p$-overgroup of $U$ maps to one since $U$ contains the kernel's $p$-part. Conversely, take a Sylow $p$-subgroup of the preimage containing $U$. In (ii) divide by $\ker(\rho)_p$. Apply the block quotient theorem to $X/\ker(\rho)_p$. Then, apply \ref{pcentral} and (i).
\end{proof}

If $T\normal P$ with $P$ a $p$-group, $P/T=\langle xT\rangle$ cyclic and $\mh(P)>1$, $P'=T'$. Indeed, if $x$ acts nontrivially on the dual of $T/T'$, the image of $x-1$ contains a fixed element $(x-1)a$ of order $p$ by the class equation. Thus, $x^pa=a$ but $xa\ne a$. Extend $a$ to $P_a$ by cyclicity. Induction yields degree $p$, contradicting $\mh(P)>1$. Hence, $[T,x]\le T'$. Moreover, if $M\normal P$ with $M\le T$ and $T/M$ nonabelian, $d(T/M)>2$ by \ref{rank} on $P/M$.

\begin{lemma}\label{proj3}
Let $P$ be a $p$-group, $T\normal P$ with $P/T$ cyclic and $\pi:T\twoheadrightarrow V\rtimes\langle s\rangle$. Suppose
\par\noindent{\rm (i)}~$|s|=p$, $V$ is abelian and cyclic over $\mathbb Z[\langle s\rangle]$, and $\Delta^2V\ne0$ for $\Delta=s-1$,
\par\noindent{\rm (ii)}~a lift $x$ of $s$ centralizes $\ker\pi$. Then, $\mh(P)=1$.
\end{lemma}
\begin{proof}
Otherwise $P'=T'$. Since $\Delta^p=0$ modulo $p$ and $(1+\cdots+s^{p-1})\Delta=0$, the cyclic module $\Delta V$ satisfies $|\Delta V:\Delta^2V|=p$. Each element of $\Delta V\setminus\Delta^2V$ generates by nilpotence of $\Delta$, so none is fixed. If $k\in\ker\pi$ and $y\in P$, $\pi(k^y)\in\Delta V$ centralizes $\pi(x^y)\in s\Delta V$, so $\pi(k^y)$ lies in $\Delta^2V$. Thus, $\pi^{-1}(\Delta^2V)=(\ker\pi)\gamma_3(T)\normal P$, contradicting the preceding observation.
\end{proof}

\subsectionanchor{perm}
Set $M_i=(C_{p^{b_i}})^{m_i}$ with $b_i\ge1$ and $m_i=p^{a_i}$ with $a_i\ge0$. Let $W_i\in\Syl_p(\mathfrak S_{m_i})$ act by permutation. Then, denote by $M_i^0,L_i$ the sum kernel in $M_i$ and the constants respectively. Take $\prod_i M_i^0\le A_1\le A_0=\prod_i M_i$ and $L\le A_1\cap\prod_i L_i$. Put $A=A_1/L$ and $T=A\rtimes\prod_i W_i$, well defined since $\prod_i W_i$ stabilizes $A_1$ and $L$.

\begin{prop}\label{permutation}
Assume $p$ odd and $T$ nonabelian, normal in a $p$-group $P$ with $P/T$ cyclic. Then, $\mh(P)=1$ in either case below.
\par\noindent{\rm (i)}~$p\ge5$, or $A_1=A_0$ and $L=1$.
\par\noindent{\rm (ii)}~$p=3$, $A_1$ is the kernel of $\varphi:A_0\to C$ for cyclic $C$ via coordinate sums, and $b_i\ge2$ for each $i$ if $P>T$.
\end{prop}
\begin{proof}
Induct on $|T|$. Let $J=\langle H:H\normal T,\ H'\!=1\rangle$, so $A\le J\normal P$. If $w$ is the permutation part of $h\in H$, $(w-1)^2A=0$ by $[A,H,H]=1$. A moved coordinate $e_j$ contradicts $(w-1)^2A=0$ in unrestricted (i). On cycles of length $\ge5$ take $(w-1)e_j$ since $(w-1)^3e_j$ is nonconstant. At $p=3$ with $m_i\ge9$ subtract a coordinate outside the triple $\tau$. Modulo $3$ the second difference equals $1_\tau$ possibly minus $1_{\tau'}$ for another triple $\tau'$, still nonconstant. Thus, $J$ projects trivially to each $W_i$ with $m_i>p$.

If any such $W_i$ occurs, $T/J$ is their product times $C_p^d$ for some $d$. Grouping letters in $p$-tuples expresses each such $W_i$ as $C_p^{m_i/p}\rtimes W$ with $W\in\Syl_p(\mathfrak S_{m_i/p})$ by orders. Thus, induction in $P/J$ applies again.

Now, each moved $W_i$-orbit contains $p$ points. Project to one orbit $\Omega_i$, modulo constants unless unrestricted. Then, cycle $s$ centralizes the kernel. The module is $M_i$ if unrestricted, otherwise $M_i/L_i$ or $(M_i^0+L_i)/L_i$ since constants remove sums divisible by $p$. A coordinate $e_j$ or difference $e_j-e_{j+1}$ generates. Modulo $p$ the Jordan length is $p$ if unrestricted, at least $p-2$ otherwise. If $p=3$ with $b_i\ge2$, $(s-1)^2=-3s$ on $M_i^0$ yields $\Delta^2 V\ne0$ modulo constants. Thus, \ref{proj3} applies.

Only (ii) with $b_i=1$ on moved orbits remains, so $P=T$. If $A_1$ projects onto some moved $M_i$, the quotient $(M_i/L_i)\rtimes W_i$ is nonabelian of order $27$. Otherwise one orbit moves. Indeed, some $M_j$ with largest $\varphi(M_j)$ cancels $\varphi(M_i)$ for every $i\ne j$. Then, $A$ is abelian of index $3$.
\end{proof}

\begin{lemma}\label{natural-lift}
Let $p\nmid 2q$ and let $T\le Y$ be a nonabelian $p$-group satisfying {\rm \ref{pcentral}(ii)}. Assume that
\par\noindent{\rm (1)}~$\mathrm{PSL}_n^\epsilon(q)\le Y\le\mathrm{PGL}_n^\epsilon(q)$, or
\par\noindent{\rm (2)}~$Y$ is the simple projective image of $\operatorname{Sp}$ or $\Omega$ over $\mathbb F_q$.
\par\noindent Then, $T$ is as in {\rm Section~\ref{perm}}, with $A_1=A_0$ and $L=1$ in (2) or if $p\nmid q-\epsilon$ in (1).
\end{lemma}
\begin{proof}
Lift $T$ to a Sylow subgroup $U$ of its matrix preimage in $X$, the cover in (2) (symplectic for $B$ in even characteristic). Thus, \ref{pscalar} implies {\rm \ref{pcentral}(ii)} for $U$. Over $\overline{\mathbb F}_q$ decompose the natural module $V$ as $\bigoplus_j V_j\otimes E_j$ for distinct simple $U$-modules $V_j$. If $V_j$ is nontrivial, $\mathrm{GL}(V_j)$ centralizes $\C_{\GL(V)}(U)$ by Schur. In (2), a central scalar $z$ of order $p$ excludes $V_j\simeq V_j^*$. On $V_j^*$ take inverse transpose. Thus, on $V$ the form pairs $V_j,E_j$ separately with their duals. In characteristic $2$ each side is totally singular. Otherwise $\sqrt{Q|_{V_j\otimes E_j}}$ for the quadratic form $Q$ is linear and invariant.

Moreover, Frobenius $F$ permutes the matrix summands generated by $U$ or pairs. One coordinate determines an $F$-orbit of length $f_i$. After $f_i$ steps $F^{f_i}$ may include inverse transpose by $V_j\leftrightarrow V_j^*$. Then, remove inner twists of $F^{f_i}$ by Lang--Steinberg. The product is $F_0=\prod_i\mathrm{GL}_{m_i}^{\eta_i}(q^{f_i})$ with $m_i=\dim V_j$ a $p$-power. The scalar implies that $p^{b_i}=(q^{f_i}-\eta_i)_p>1$. Hence, $M_i\rtimes W_i$ is Sylow by $v_p(q^{f_i j}-\eta_i^j)=b_i+v_p(j)$ in linear or orthonormal bases.

Now, $U$ is Sylow in $X\cap F_0$ by \ref{pcentral}(ii). In (2) the isometry quotient modulo $\Omega$ is a $2$-group. Similarly, in (1), $\det$ is a product of powers of $\det_i$, trivial on $M_i^0$ and even permutations. If $p\nmid q-\epsilon$ the determinant imposes no condition on $A_1$. The scalar kernel $L$ is constant on each orbit, with $L=1$ in unrestricted cases.
\end{proof}

\begin{prop}\label{classical}
Assume $p$ odd, $p\nmid q$ and $V_i$ nonabelian with $D$ stabilizing $K_i$. Suppose that the inner part $T$ (including diagonals in type $A$) is a defect image under $X\to X/Z$ with $Z\le\Z(X)$. Then, $\mh(V_i)=1$ in either case below.
\par\noindent{\rm (i)}~Suppose that $S_i$ is classical without triality at $p=3$.
\par\noindent{\rm (ii)}~Assume that $S_i$ is exceptional at $p\ge5$ with $S_i\ne{}^2F_4(2)'$.
\end{prop}
\begin{proof}
Put $P=V_i$. If $S_i$ is of type $A$, include diagonals in $T$. By \cite[Section~2.5]{GLS}, $P/T$ is cyclic. If $\mh(P)>1$, $T'=P'\ne1$ by Section~\ref{lg-start}. By \ref{pscalar}, $T$ satisfies \ref{pcentral}(ii). In (i) apply \ref{natural-lift} and \ref{permutation}. Indeed, at $p=3$ in type $A$ with $3\mid q-\epsilon$, $\det$ imposes one cyclic condition. If $P>T$, $q$ is a cube, so $9\mid q-\epsilon$ and $b_i\ge2$ since $\eta_i=\epsilon^{f_i}$.

In (ii) lift $T$ to $X=\mathbf X^F$ simply connected through the central $p'$-kernel.
Choose $z\in\Z(T)\cap T'$ of order $p$. Thus, by Steinberg $\mathbf H=\C_{\mathbf X}(z)$ is connected. Lift $T$ through $\Z(\mathbf H)^\circ\times\mathbf H_{\rm sc}\to\mathbf H$ to a Sylow preimage $\widehat T$ and $z$ to $w\in\widehat T'$. Commutation with $w$ maps $\Z^\circ(\mathbf H)\times\mathbf H_{\rm sc}$ into the finite kernel $C$, so $w$ is central with torus coordinate $1$. A nonidentity coordinate of $w$ requires type $A_{p-1}$ with $p=5,7$ by rank. This excludes $ {}^2B_2,{}^2G_2$ and $F_4,{}^2F_4,{}^3D_4$ since $A_4$ would lie in a single-length $D_4$, impossible by determinant ratio $5/4$.

The derived scalar $w$ excludes linear constituents in dimension $p$, so the action is irreducible. Each $p'$-element of $\C_X(T)$ lifts into $\C(\widehat T)$ by coprimeness and acts scalarly. Let $M$ denote the image of all $F$-translates multiplied together. Then, $M$ is centralized by $\OO^p(\C_X(T))$ and normalized by $T$. Thus, $T\cap M\in\Syl_p(M)$ by \ref{pcentral}. Projection $\pi$ onto the adjoint orbit yields $\mathrm{PSL}_p^\eta(v)\le\pi(M)\le\pi(\mathbf H^F)\le\mathrm{PGL}_p^\eta(v)$ by \ref{natural-lift}. Since the lift on $V$ is irreducible, $p\mid v-\eta$. Hence, $\pi(T)$ is Sylow by the index $p$. The diagonal module satisfies $\Delta^2 V\ne0$ by \ref{permutation}. Since the cycle lifts in $T\cap M$ centralizing $\ker(\pi|_T)$, apply \ref{proj3}.
\end{proof}

\subsection{Triality, Levi subgroups and component stabilizers}\label{triality}

\begin{lemma}\label{trial-full}
Let $S$ be of type $D_4(q)$ with $3\nmid q$. Suppose that a nonabelian $3$-subgroup $R\le S$ satisfies {\rm \ref{pcentral}(ii)}. If a triality automorphism normalizes $R$, $R\in\Syl_3(S)$.
\end{lemma}
\begin{proof}
Lift $R$ uniquely to a Sylow $3$-subgroup of its preimage in $J=\operatorname{Spin}_8^+(q)$ since the kernel is a $2$-group. By \ref{natural-lift} the natural module $V$ contains $U\oplus U^*$ with $\dim U=3$ since $R$ is nonabelian and $\dim V=8$. Thus, $U$ occurs simply. At most one pair $L,L^*$ remains. Frobenius fixes each pair and $3\mid q-\epsilon$ determines both signs. Hence, $R=A\rtimes C_3$ with $A=(C_{3^b})^m$ and $3^b=(q-\epsilon)_3$, where $m=3$ or $4$. If $m=4$ orders suffice.

If $m=3$, $A$ is characteristic by \ref{permutation}. Its coordinates $a_1,a_2,a_3$ vary independently with $a_4=1$, so $\dim V^A=2$. On each half-spin module $V^\pm$ the minuscule weights $(\pm e_1\pm e_2\pm e_3\pm e_4)/2$ of given parity restrict nontrivially to $A$ even after doubling, also in characteristic $2$. Indeed, the covering kernel is a $2$-group. Triality cycles weights for $V,V^+,V^-$. Inner-diagonal twists leave $V$ unchanged and field twists leave $\dim V^A$ unchanged. Thus, normalizing $A$ contradicts $(V^\pm)^A=0$.
\end{proof}

\begin{prop}\label{D4three}
Let $S$ be of type $D_4(q)$ with $3\nmid q$ and $P\le\Aut(S)$ a $3$-group inducing triality. If $T=P\cap S$ is nonabelian and satisfies {\rm \ref{pcentral}(ii)} in $S$, $\mh(P)=1$.
\end{prop}
\begin{proof}
Suppose that $\mh(P)>1$. By \ref{trial-full}, $T$ is Sylow in $S$. If $P/T$ is cyclic apply \ref{natural-lift} and \ref{permutation}(i). Otherwise $P/T$ is conjugate to $\langle\tau\rangle\times\Phi$ with triality $\tau$ and field group $\Phi$ of order $3^j>1$. Indeed, diagonals form a $2$-group and every noncyclic subgroup of $C_3\times C_{3^j}$ contains $C_3\times1$. Thus, $P$ is Sylow in $SP$.

Write $q=q_0^{3^j}$ and $3^b=(q-\epsilon)_3>1$. In simply connected $D_4$ put $F_0=\operatorname{Int}(n)F_{q_0}$ for split $F_{q_0}$ and $n=1$ or the Tits lift of $-1$ according as $\epsilon=1,-1$. Hence, Braid relations imply that $n$ centralizes each simple representative $n_i$ by both length-additive factorizations of $w_0$. Pinned triality $\tau$ and field maps fix $n$. Moreover, $n^2$ is central by $(2\rho^\vee)(-1)$. Thus, $F_0^{3^j}=F=\operatorname{Int}(n)F_q$. Lang--Steinberg conjugates $F,F_0$ to split maps leaving $\tau$ unchanged modulo $\operatorname{Inndiag}(S)$ \cite{MT,GLS}.

The pinned torus yields $A_0=(C_{3^b})^4$ as Sylow $3$-subgroup. Then, a Sylow $3$-subgroup $W_0$ of the Tits group extended by $\tau$ embeds in $W(D_4)\rtimes\langle\tau\rangle$ by the $2$-kernel. Hence, $|W_0|=9$ and $W_0^3=1$ since $C_9$ requires rational dimension $6$. The representatives are $F,F_0$-fixed, so $P\simeq A_0\rtimes(W_0\times\langle F_0\rangle)$ by orders with scalar $\epsilon q_0\equiv1\bmod3$.

Write $W_0=\langle g,h\rangle$ with $g$ a Weyl three-cycle. Then, $h$ acts nontrivially on the rational $g$-fixed plane $V$ of torus characters since $V^\perp$ cannot represent $C_3^2$ faithfully. On the saturated fixed lattice $\det(h-1)=3$, so $h$ acts nontrivially modulo $3$ in the full lattice. Restrict to $A_0$ and raise to $3^{b-1}$. Some character $\lambda$ of $A_0$ is moved by $h$ and fixed by $g,F_0$. Thus, $\lambda$ extends trivially over its complement stabilizer $H_\lambda$ and induces with degree $3$.
\end{proof}

\begin{prop}\label{trial-U}
Let $K=S=\mathrm P\Omega_8^+(q)$, $3\nmid q$, and $K<G\le\Aut(K)$ with $G/K$ a $3$-group inducing triality. Assume that $B$ covers an invariant $3$-block of $K$ of full defect.
\par\noindent{\rm (i)}~If the $3$-block of $K$ is unipotent, some $\chi\in\Irr(B)$ satisfies $h_B(\chi)=1$.
\par\noindent{\rm (ii)}~If the block of $K$ is not unipotent, some $\eta\in\Irr(K)$ of height $1$ extends to $G$ in $B$.
\end{prop}
\begin{proof}
Lift the given block of $K$ to the block $b$ of $J=\operatorname{Spin}_8^+(q)$ on which $\ker(J\to K)$ acts trivially. Let $s\in J^*$ be the semisimple $3'$-element labelling $b$. Since the diagonal outer automorphisms form a $2$-group, we may choose a complement $H$ to $K$ in $G$ inside the product of the pinned triality group $\langle\tau\rangle$ and the field automorphism group. Thus, $H$ stabilizes the class of $s$.

\begin{itemize}
\item[{\bf Step 1.}] We determine the possible types of $\C_{J^*}(s)$.
\end{itemize}
Since $3\nmid\chi(1)$ for $\chi\in\Irr_0(b)$, $\C_{J^*}(s)$ contains a Sylow $3$-subgroup by Jordan decomposition \cite{GM,CE}. By \ref{D4three} take $Q\in\Syl_3(J^*)$ on $\mathbf T^*$ of type $\epsilon$ with $3\mid q-\epsilon$ and a lift of $(123)$. Its torus part $A$ satisfies $\C(A)=\mathbf T^*$ since no root vanishes on full $3$-torsion and $W(D_4)$ acts faithfully on $A$.

Thus, $s$ lifts with orthogonal coordinates $(a,a,a,c)$ on inverse pairs since $(123)$ fixes the lift modulo $\{\pm1\}$. Testing $\pm e_i\pm e_j$ leaves $D_4,A_3$ or $A_2$. Triality cycles perpendicular line classes for $A_3$ represented by $e_4,(1,1,1,\pm1)/2$, whereas field maps stabilize roots annihilating $s$. Hence, this excludes $A_3$. In $D_4$, $s=1$ and $b$ is principal \cite[Remark~5.11]{MSF}. Apply \cite[Theorem~3.5]{MMR} since $G>K$ and $G=\OO^{3'}(G)$ by simplicity and $G=KD$.

\begin{itemize}
\item[{\bf Step 2.}] In type $A_2$ we construct an invariant $\psi\in\Irr(b)$ of height $1$.
\end{itemize}
Then, $a^2\ne1$ and $c\ne a^{\pm1}$. The centralizer of $s$ is connected. In odd characteristic $\ell$ the centralizer in $\mathrm{SO}_8$ is $\GL_3\times\mathbf T_1$ with $\dim\mathbf T_1=1$, even if $c^2=1$. Conjugacy to $-s$ requires $a^{-1}=-a$ and $c^{-1}=-c$ by multiplicities, impossible. In characteristic $2$ apply Steinberg and geometric bijectivity of $\mathbf J\to\mathbf J^*$. If a $3$-element $u$ centralizes $s$, the centralizer of $su$ remains connected of type $A_2,A_1$ or toral by lifting $u$ to the product. Indeed, the scalar $2$-kernel adds no component.

Given $|\zeta|=3$ take the rational coroot value $t=(\zeta,\zeta^{-1},1,1)$. Both $s,t$ are powers of $st$, so the distinct eigenvalues of $t$ on the triple imply that $\C(st)$ is toral. Its unique series character $\psi$ satisfies $\psi(1)_3=|J^*:\mathbf T^{*F}|_3=3$. Transport $s$ and $\mathbf T^*$ back by connectedness of $\C(s)$. The class of $t$ remains unchanged since all $A_2$ coroots are conjugate. Each field map $\sigma$ satisfies $\sigma(\zeta)=\zeta^{\pm1}$. Connectedness at $st$ implies rational conjugacy, so $\psi$ is invariant.

At $s$ the torus yields absolute multiplicities $1,2,1$ since the norm is $6$, extremal multiplicities are $1$ and Frobenius acts by $\epsilon q$. The degrees are proportional to $1,q(q+\epsilon),q^3$. Reduction modulo $q$ and $q^2\ne2(q+\epsilon)$ exclude vanishing signed subsums with multiplicities $1,2,1$. Moreover, on $3$-regular elements the virtual character equals $\pm\psi$ by \cite{DL}. Thus, block independence places $\mathcal E(J,s)$ in the block of $\psi$. At each $su$ rational torus characters span the series $\mathcal E(J,su)$ by type $A$ uniformity and Jordan decomposition \cite{GM,STV}. On $3$-regular elements these match those at $s$ on each torus $\mathbf T$. Since irreducibles are nonzero at $1$, every series lies in $b$.

\begin{itemize}
\item[{\bf Step 3.}] We extend $\psi$ to $G$.
\end{itemize}
On the pinned Borel radical $U$ take the same nontrivial additive character $\nu$ via the absolute trace $\Tr$ on simple roots. Thus, $\nu$ is $H$-invariant. In a regular embedding $\widetilde{\mathbf J}$ with connected center, a lift of $st$ centralizes only a torus $\widetilde{\mathbf T}^*$. Its signed irreducible occurs simply in $\nu^{\widetilde J}$ by \cite{DL,DiMi} and restricts to $\psi$ with unchanged radical $U$. Thus, $\psi$ descends to $K$ with $[\nu^K,\psi]=1$. Extend $\nu$ trivially to $UH$ and induce to $G$. Since the result extends $\nu^K$, its invariant constituent $\psi$ of multiplicity $1$ extends. Unique covering places it in $B$.
\end{proof}

\subsectionanchor{class3}
Let $F$ be a Frobenius map over $\mathbb F_q$, possibly twisted, with $3\nmid q$.

\begin{lemma}\label{E6-proper}
Suppose that $M=\mathbf M^F$ for connected reductive $\mathbf M$ of semisimple rank $\le8$ with components of types $A,D$. Assume each triality factor is $F$-stable.
\par\noindent{\rm (i)}~Take $\bar M=M/Z$ with $Z=1$. If $\mathbf M$ is a proper Levi of $J_{\rm sc}$ in type $E_6$, allow $Z$ in its rational center of $3$-power order.
\par\noindent{\rm (ii)}~If a nonabelian defect $T$ of a $3$-block of $\bar M$ is normal in a $3$-group $P$ with cyclic quotient, $\mh(P)=1$ provided $q$ is a cube for $P>T$.
\end{lemma}
\begin{proof}
Lift $T$ through $Z$ and $\Z(\mathbf M)^\circ\times\mathbf M_{\rm sc}\to\mathbf M$ to the unique Sylow subgroup $\widehat T$ above $T$. By connectedness the kernel $C$ is central. Its $3'$-part splits off, so $F$ stabilizes $\widehat T$.

\begin{itemize}
\item[{\bf Step 1.}] We treat a triality factor $ {}^3D_4(q)$.
\end{itemize}
It splits off since each $F$-stable subgroup $A$ of the central four group satisfies $A^F=H^1(F,A)=1$. Put $\bar M={}^3D_4(q)\times C$ and $T=Q\times T_1$. If $Q$ is abelian, $Q$ contributes a central factor of $T$. Otherwise $Q$ is Sylow with $d(Q)=2$ by \cite[Section~4]{BM} and \cite[Proposition~3.6]{Ket}. Apply \ref{rank} if $P=T$. Otherwise $9\mid q-\eta$ for some $\eta$. Moreover, $\gamma_3(Q)\ne1$ since $G_2(q)$ in $ {}^3D_4(q)$ contains $\mathrm{SL}_3^\eta(q)$ \cite[Proposition~3.6]{Ket} and $(s-1)^2=-3s$ on the base of $\SL_3^\eta(q)$ for a three-cycle $s$.

If $\mh(P)>1$, $P'=T'$. Thus, $Q^y$ projects onto $Q$ modulo $Q'$ for $y\in P$, so onto $Q$ by Burnside. Hence, $T_1^y$ projects into $\Z(Q)\cap Q'\le N=\gamma_3(Q)(Q')^3$ since a central generator of cyclic $Q'/\gamma_3(Q)$ would imply that $\gamma_3(Q)=\gamma_4(Q)$. Consequently, $T_1N=T_1\gamma_3(T)(T')^3\normal P$, contradicting Section~\ref{lg-start} for $Q/N$.

\begin{itemize}
\item[{\bf Step 2.}] We project onto a nonlinear simple $\widehat T$-space $V$.
\end{itemize}
On a remaining natural module $W$, $\dim V=m$ with $m=3$ or $9$ by rank and duality, with $m=9$ only in $A_8$. Then, as in \ref{natural-lift}, let $\mathrm{SL}(V)$ centralize multiplicities and act contragrediently on $V^*$. Simple connectedness lifts the action to $\Spin(W)$ in orthogonal types. Multiply along the $F$-orbit of $V$, allowing component permutations. Then, choose node $i$ fixed in $D_4$ for diagram involutions. Let $U$ denote the rational points of $\mathbf U$ modulo $Z$.

Each $3'$-element centralizing $T$ lifts into $\C(\widehat T)$ by coprimeness. Thus, on $V$ it acts on multiplicities and centralizes $U$, also on spin by connectedness. Hence, $T$ normalizes $U$ with $T\cap U\in\Syl_3(U)$ by \ref{pcentral}. Projection onto $V$ modulo scalars annihilates central kernels $Z_0$. By \ref{classical}(ii) and descent for simply connected $H_i$ with fixed points $H_i^F$, \mbox{$\mathrm{PSL}_m^\eta(v)\le\pi(U)\le\pi(UT)\le\mathrm{PGL}_m^\eta(v)$}, $v=q^d$, $b=v_3(v-\eta)\ge1$.
Hence, the kernel on $T$ centralizes $U$ by scalars on all translates.

If $m=9$, $\pi(T)$ contains $\pi(M^0)$ for sum-zero diagonals $M^0$ and Sylow permutations $W$. The permutation kernel in $T$ is abelian since the actions on $\widehat T$ are scalar or diagonal. Hence, in $T$ the kernel is characteristic by the $9$-letter argument in \ref{permutation}. Thus, apply \ref{permutation} to $W$ in the quotient of $P$. If $m=3$, $\pi(T)$ is Sylow in $\PSL_m^\eta(v)$ or $\mathrm{PGL}_m^\eta(v)$ by index $3$. When $b\ge2$, either module satisfies \ref{proj3}(i) by \ref{permutation}. The cycle $s$ lifts in $T\cap U$ for (ii).

\begin{itemize}
\item[{\bf Step 3.}] Suppose that $b=1$ on every nonlinear orbit.
\end{itemize}
Then, $3\nmid d$, $q$ is not a cube and $P=T$. A general Sylow image of order $27$ suffices. Assume special images of order $9$.

Let $\mathbf V=\prod_i\mathrm{SL}(V_i)$ on nonlinear constituents $V_i$ or dual pairs, with image $\mathbf U_*$ with kernel $\Delta\le E=\Z(\mathbf V)$. By orbit lengths and signs $F$ acts with $3'$-order on $E$, so $E=E^F\times(F-1)E$. Given $1\ne a\in\Delta^F$ solve $h^{-1}F(h)=a$ in $\mathbf V$ by Lang. Its image projects outside $\PSL_3^\eta(v)$ since simultaneous rational lifts require $a\in(F-1)E$. This contradicts Step~2 on $\mathbf U_*^F$ by projective index $3$.

Hence, $F-1$ is bijective on $\Delta$ and $\mathbf U_*^F\simeq\mathbf V^F$. A Sylow product $\prod Q_j$ mapping onto $T\cap(\mathbf U_*^F Z/Z)$ consists of factors of order $27$ mapping onto projective groups of order $9$. They generate $T$ modulo a central kernel $C$ by scalars, linearity elsewhere and spin $2$-kernels. If $Z=1$ choose degree $3$ on one factor and $1$ elsewhere. Extend the scalar character across $C$. A single orbit suffices also for $Z\ne1$ since its image remains nonabelian.

If $Z\ne1$, multiple orbits require two $A_2$ factors (possibly with $A_1$) or two triples in $A_5$ by proper $E_6$ subdiagrams, since $D_5$ allows one nonlinear pair. With two $A_2$ factors the derived Levi $\mathbf M'$ is simply connected. Rational centers generate $C_3^2$. Some $1\ne a\in E^F$ maps into $\Z^\circ(\mathbf M)$ since the ambient center surjects onto $\Z(\mathbf M)/\Z^\circ(\mathbf M)$ \cite{MT}. In $A_5$ choose $a$ in the torus $(cI_3,c^{-1}I_3)$. Either connected torus centralizes $\widehat T$ and the $3'$-lifts since the two triples $V_1,V_2$ are inequivalent and invariant. Multiply $h_0$, the image of $h$ by a torus solution of $F(x)x^{-1}=a^{-1}$. Thus, the rational product projects outside $\PSL_3^\eta(v)$, contradicting Step~2 with $\mathbf T$ adjoined.
\end{proof}

Let $\mathbf J$ be simply connected of type $E_6$ with $J=\mathbf J^F=E_6^\epsilon(q)_{\rm sc}$. Assume $a=v_3(q-\epsilon)\ge1$ and put $Z_J=\Z(\mathbf J)=\Z(J)$ of order $3$. Take $\mathbf X=\mathbf J$, $\mathbf J/Z_J$ or the central product over $Z_J$ of $\mathbf J$ with a torus $\mathbf T_1$ of dimension $1$ or a simply connected $A_2$, both factors $F$-stable. Denote the complementary factor by $\mathbf C$, trivial for $\mathbf J,\mathbf J/Z_J$. Then, in $X=\mathbf X^F$ let $J_0$ denote the image of $J$ and put $C=\mathbf C^F$. Let $\pi$ project to the adjoint form of $\mathbf J$. Then, $X_0=J_0 C=\pi^{-1}(S_0)$ for $S_0=\pi(J_0)$. The index is $3$ except for $\mathbf X=\mathbf J$ by Lang since $F$ fixes $Z_J$.

\begin{prop}\label{E6joint}
Let $T$ be a nonabelian defect of a $3$-block of $X$ or $S_0$, normal in a $3$-group $P$ with $P/T$ cyclic. If $q$ is a cube whenever $P>T$, $\mh(P)=1$.
\end{prop}

\begin{proof}
Set $R=T\cap J_0$ and $Q=\pi(T)$ with $\bar R=\pi(R)$. For $S_0$ alone take $J_0=X_0=S_0$ with $\pi=1_{S_0}$ and $C=1$. Then, the covered block on $J_0$ is of defect $R$ with full preimage $R_*$ in $J$. Thus, the central $3$-quotient of the direct product yields $T\cap X_0=R(T\cap C)$, so $Q\cap S_0=\bar R$.

\begin{itemize}
\item[{\bf Step 1.}] Consider non-quasi-isolated blocks of $J$.
\end{itemize}
Suppose that the block of $J$ is not quasi-isolated. For $X$ the dual element $s_J$ is conjugate to the first coordinate $\pi_1(s_X)$ under the dual isotypy $\mathbf X^*\to\mathbf J^*\times\mathbf C^*$ by \cite[Proposition~4.6]{STV} on taking $3'$-parts. By Steinberg $\C(s_X)$ is connected. Indeed, take the cover $\widetilde{\mathbf X}^*$ by $\Z^\circ(\mathbf X^*)$ and simply connected components $H_i$. Let $u$ lift $s_X$ with $3\nmid |u|$. Each lift $v$ of a centralizer element satisfies $[u,v]=1$ since $[u,v]$ lies in the derived $3$-kernel.

The minimal Levi $\mathbf L^*$ containing $\C(s_X)$ is rational since $\mathbf L^*=\C(\Z^\circ(\C(s_X)))$. It is proper on $\mathbf J^*$ by projection. Thus, by \cite[Theorem~7.7]{BDR}, $T$ is conjugate to a defect in $\mathbf L^F$. For $S_0$ apply the argument to $J$ and divide by $Z_J\le R_*$. All components of $\mathbf L$ are classical with at most one $D_4$, so \ref{E6-proper} applies.

If $3\mid q-\epsilon$, the quasi-isolated blocks of $J$ include $b_0$ and another unipotent block with $D_4$ Levi \cite[\S4]{BM}. Only $b_s$ for an involution $s$ of type $A_5A_1$ may occur in addition \cite[\S4, Table~3]{KQ}. For $J$ see \cite[Proposition~5.5, proof]{MSF} and for $b_s$ see \cite[Theorem~5.10, proof]{MSF}. If $\epsilon=-1$, include Ennola duals for $J$ and omit lines $14,15$ otherwise.

\begin{itemize}
\item[{\bf Step 2.}] Exclude the principal block if $\mh(P)>1$.
\end{itemize}
Then, $R_*$ is Sylow. On $\mathbf T$ with scalar Frobenius $\epsilon q$ Lang yields the full Weyl group $W(E_6)$ in the rational normalizer. For sign $-1$ combine $w_0$ with the diagram involution. Thus, degrees $2,5,6,8,9,12$ imply that $\N_J(\mathbf T)$ contains a Sylow $3$-subgroup of $J$, also after projection to $J/Z_J$. Cycles on the three affine $A_2$ arms and their Weyl rotation generate $W=C_3\wr C_3$ of order $3^4$ \cite[Section~3 and Table~III]{Bon}.

Thus, $Q$ is Sylow in $S_0$ or its adjoint form $S_{0,\rm ad}$. Its torus part $A$ satisfies $Q/A=W$, $A_0=A\cap\bar R\simeq L/(L\cap3^aL^*)$ via the coroot and coweight lattices $L\subset L^*$ of index three. If $P=T$ apply \ref{rank} to $W$.

Suppose that $P>T$ and $\mh(P)>1$, so $a\ge2$ and $P'=T'$. No $1\ne w\in W$ satisfies $(w-1)^2A_0=0$. Indeed, take a power of order $3$. On the saturated moving lattice $L_m=\ker_L(1+w+w^2)$ of rank $\ge2$, $(w-1)^2=-3w$. Vanishing implies that $L_m\le3^{a-1}L^*\le3L^*$, impossible since $|3L^*/3L|=3$ and $L_m$ projects onto dimension $\ge2$ modulo $3L$.

Given $k$ in the preimage $N$ of $A$ in $T$, $[R,k,k]=1$ since $k$ acts torally and $R_*$ normalizes the torus. If $y\in P$, $\pi(R^y)\normal Q$ agrees with $\bar R$ modulo $Q'$ by $P'=T'$. The quotient by $\pi(R^y)$ is cyclic modulo $Q'$, so it is cyclic. Thus, $\pi(R^y)$ contains $Q'$ and equals $\bar R$. Project $[R^y,k^y,k^y]=1$. By the test on $A_0$, $\pi(k^y)$ acts trivially in $W$. Hence, $N\normal P$ and \ref{rank} applies in $P/N$ since $T/N=W$ is two-generated.

\begin{itemize}
\item[{\bf Step 3.}] Choose a torus $\mathbf A$ for each remaining block.
\end{itemize}
Put $A_*=(\mathbf A^F)_3$ and assume $\mathbf A\ge Z_J$. In the isolated case take $\mathbf A$ maximal with scalar Frobenius $\epsilon q$. By \cite[Lemma~4.2, Proposition~4.3]{KQ}, $\C_{\mathbf J}(A_*)=\mathbf A$. Moreover, \cite[Table~3, line~13]{KQ} (Ennola dual for $\epsilon=-1$) implies that $A_*\le R_*\le\N_J(\mathbf A)$ with Weyl image Sylow in the $A_5A_1$ stabilizer of the torus character $\theta$. The dual involution $s$ determines the subsystem $A_5A_1$ containing $\mathbf A$ and representatives. Its covering kernel is $C_2$ by determinants $6\cdot2$ and $3$. Thus, $F$ determines a linear or unitary $6$-space and an $A_1$ group. Represent disjoint cycles $s_1,s_2$ by permutations in a basis $\mathcal B$ of $V$. Thus, comparing orders yields
$R_*=(M^0\rtimes\langle s_1,s_2\rangle)\times B_1$,
where $M^0$ is the sum kernel in $(C_{3^a})^6$, $B_1$ cyclic from $A_1$ and $Z_J$ scalar on $\mathbb F_{q^2}^6$.

If $b$ is the second unipotent block, take $\mathbf A=\Z^\circ(\mathbf L)$ for the $D_4$ Levi $\mathbf L$ deleting nodes $1,6$ with scalar Frobenius $\epsilon q$. By \cite[proof of Proposition~5.5]{MSF}, $A_*\simeq(C_{3^a})^2$ and $[R_*:A_*]=3$ with $R_*\le\N_J(\mathbf L)$. We claim that $\C_{\mathbf J}(A_*)=\mathbf L$. Indeed, omitted roots $\alpha_1,\alpha_6$ form a basis on the torus $\mathbf A/Z_J$. The character lattice enlarges by index $3$ since the $D_4$ root lattice is saturated in the $E_6$ weight lattice (the index divides $4$ and $3$). The kernel generator $(1,0,-1,0,1,-1)$ of the Bourbaki Cartan matrix modulo $3$ projects to $(1,-1)$. No nonzero positive restriction $(1,0),(0,1),(1,1)$ lies in the kernel, so $\C_{\mathbf J}^\circ(A_*)=\mathbf L$. Moreover, $\N_{\mathbf J}(\mathbf L)/\mathbf L$ acts faithfully on $\mathbf A$. A finite-order integral matrix $M\equiv I\pmod3$ equals $I$ by expanding a prime power at $I$.

A generator $x$ modulo $A_*$ induces the relative Weyl rotation $s$ of order three, so $s^2+s+1=0$ and $\det(s-1)=3$. Hence, $A_*^s=Z_J$ and $x^3\in Z_J$.

If $T\le X_0$, $Q=\bar R$. Otherwise choose $v$ by \ref{pcentral}. Its $3'$-lift centralizes $R_*$ by coprimeness. Hence, it centralizes $\mathbf A$ as well. Lift a generator of $T/(T\cap X_0)$ to a $3$-element $(j,c)$ with $c=1$ for adjoint $X$. By Lang choose a $3$-element $t\in\mathbf A$ with $F(t)t^{-1}=F(j)j^{-1}\in Z_J\setminus\{1\}$, so $t^3\in A_*$. The rational image $g_1$ of $(t,c)$ lies in the same coset modulo $X_0$ and centralizes $v$ since $c$ centralizes the complementary lift of $v$ by coprimeness. Thus, $[t,R_*]\le A_*$ with action on $T\cap C$ unchanged. Consequently, $(T\cap X_0)\langle g_1\rangle$ is a $3$-subgroup of $\C_X(v)$ of order $\ge|T|$, so conjugate to $T$ there. Transport the embedding in $P$. Then, $Q$ is generated by the image of $t$ and $\bar R$.

\begin{itemize}
\item[{\bf Step 4.}] In the isolated case we project $T$ onto the first triple modulo constants $L_1$.
\end{itemize}
Both supports of $s_1,s_2$ are invariant. Moreover, each discrepancy $z$ is central. Since $F$ contributes a scalar, coordinate ratios are $3^a$th roots. This maps $T$ onto $((C_{3^a})^3/L_1)\rtimes\langle s_1\rangle$ since the second triple compensates. If $a=1$ the quotient is nonabelian of order $27$ and $P=T$. Otherwise the lift of $s_1$ in $R$ centralizes the kernel $N$, scalar on the first triple $V_1$. Complementary factors centralize $s_1$. Then, apply \ref{proj3} by \ref{permutation}.

\begin{itemize}
\item[{\bf Step 5.}] We prove that $\mh(P)=1$ for the second unipotent block.
\end{itemize}
Write $Q=V\rtimes\langle\bar x\rangle$ with $\bar x$ the image of $x$. Then, $V$ is the image of $A_*$ or the full rational $3$-part of $\mathbf A/Z_J$. The former subgroup is of index $3$ in the latter, and $t$ represents any extra coset. On $A_*$ and the adjoint lattice $\det(s-1)=3$ implies a single Jordan block modulo $3$. Thus, both are cyclic, as is $A_*/Z_J$. If $a\ge2$, $(s-1)^2V=-3sV\ne0$ and $x$ centralizes $\ker(\pi|_T)$ since the kernel acts trivially on $\mathbf J$. Apply \ref{proj3}.

If $a=1$, $P=T$. With diagonal extension $Q$ is nonabelian of order $27$. Otherwise $T=R(T\cap C)$ with $[R,T\cap C]=1$ and $|R_*|=27$. If one factor $H$ is abelian, extend across $H$ the scalar character of a degree-$3$ representation of the other factor $H_1$. In type $A_2$ the Sylow order is $27$.

If both are nonabelian, $\mathbf C$ is of type $A_2$. Choose $v$ by \ref{pcentral}. Its complementary $3'$-lift is scalar since $T\cap C$ acts irreducibly in dimension $3$. Thus, $C\le\C_X(v)$ and $T\cap C$ is Sylow in $C$. Choose monomial coordinates with torus $\mathbf T$ of scalar Frobenius $\pm q$ since $Z_J$ is rational. Solve Lang equations on $\mathbf A$ and $\mathbf T$ with discrepancies from $1\ne z$ in the multiplication kernel. The two $3$-parts map to a rational element $y$ outside $X_0$. Moreover, by Step~3, $y$ centralizes $v$ and normalizes $R,T\cap C$, contradicting $T\in\Syl_3(\C_X(v))$.
\end{proof}

\subsectionanchor{final3}
\begin{prop}\label{rest3}
Let $p=3$ and $P=V_i$ be nonabelian with $S_i$ exceptional in characteristic $\ne3$. Suppose that $K_i$ is of cyclic center and $D$ stabilizes $K_i$. Exclude $ {}^2F_4(2)'$ and $G_2(2)'$. Then, $\mh(P)=1$.
\end{prop}
\begin{proof}
Assume $\mh(P)>1$. Include diagonals in the inner part $T$ of $P$ in type $E_6^\epsilon$ when $3\mid q-\epsilon$. Thus, $P/T$ is cyclic and $T'=P'\ne1$. Moreover, $q$ is a cube if $P>T$. On exceptional covers of $F_4(2),{}^2E_6(2)$ apply \cite[Proposition~3.3 and its proof]{MSF}. In $ {}^2E_6(2)$ the diagonal group acts faithfully on $C_2^2$ by \cite[Theorem~6.3.1]{GLS} and \cite[p.~30]{Idem}. Thus, $\Delta$ stabilizes no nontrivial cyclic quotient of $C_2^2$. In $G_2(4)$, $|P|=27$. Otherwise in $G_2,{}^3D_4,{}^2F_4$, $T$ is Sylow with $d(T)=2$ by \cite[\S4]{BM} and \cite[Proposition~3.6]{Ket}, contradicting \ref{rank}. Moreover, for $ {}^2B_2,{}^2G_2$ torus orders imply abelian Sylow $3$-subgroups.

In the indicated $E_6^\epsilon$ case normal intersection and central $3$-passage make $T$ a defect group in $S_i$ or the adjoint form, contradicting \ref{E6joint}. In $F_4,E_7,E_8$ and the other $E_6$ sign lift through the central $3'$-kernel to simply connected $Y=\mathbf Y^F$. Then, choose $z\in\Z(T)\cap T'$ of order $3$. Hence, $\mathbf H=\C_{\mathbf Y}(z)$ is connected with $T$ a defect group in $\mathbf H^F$. Indeed, a block summand of $\Br_{\langle z\rangle}(e)$ surviving at $T$ cannot survive at $U>T$ by transitivity.
Since $z\in T'$, some simply connected component $H_1$ of $\mathbf H$ satisfies $3\mid|\Z(H_1)|$ by \ref{classical}(ii). By \cite[Proposition~1.2]{LLS} the types are $A_2^2$ in $F_4$, $A_5$ or $A_2^3$ in $E_6$, and $A_2A_5$ or $E_6$ in $E_7$. In $E_8$ they are $A_8$ or $A_2E_6$. Moreover, a central isogeny on $\mathbf H$ leaves the root system unchanged. In $E_6$ the rational center is $1$, so take the adjoint component for $\bar z$ lifting to order $3$. Without an $E_6$ component apply \ref{E6-proper}.

In $E_7$ the $E_6$ centralizer with torus $\mathbf T_1$ is a Levi $\mathbf L$ by centralizing $\mathbf T_1$ and comparing subdiagrams. Its derived group $\mathbf L'$ is simply connected with $\Z(\mathbf L')\le\Z^\circ(\mathbf L)$ since $\Z(\mathbf Y)$ of order $\le2$ surjects onto $\Z(\mathbf L)/\Z^\circ(\mathbf L)$. In $E_8$ the subsystem $E_6 A_2$ admits covering kernel $C_3$ by determinants $3\cdot3$ and $1$. Each coroot lattice $L$ is saturated since its saturation index $d$ satisfies $d^2\mid3$, so $C_3$ meets both trivially. The common center $C_3$ contains $z$ and is rational. Thus, $3\mid q-\epsilon$ on $E_6$. Apply \ref{E6joint}.
\end{proof}

Suppose that $D$ stabilizes $K_i$. Let $L$ denote the image of $D$ in $\Out(K_i)$.

\begin{lemma}\label{trial-choice}
At $p=3$ suppose that $K_i$ is of type $D_4(q)$ with $3\nmid q$ and $L$ induces triality. Assume $R_i$ noncyclic and $b_i$ outside the unipotent case of {\rm \ref{known}}.
\par\noindent{\rm (i)}~If $R_i$ is abelian, $\mh(V_i)=1$. Some $\eta\in\Irr_0(b_i)$ satisfies $|L:L_\eta|=3$ and extends over $L_\eta$. Every automorphism inducing triality moves $\eta$.
\par\noindent{\rm (ii)}~If $R_i$ is nonabelian in \textup{(U)}, some $\eta\in\Irr(b_i)$ of height $1$ extends over $L$.
\end{lemma}
\begin{proof}
Triality permutes the multiplier involutions of $S_i$ transitively when present. Thus, $K_i=S_i$ by centrality of $\Z(K_i)$, also for $D_4(2)$ by \cite[Theorem~6.3.1]{GLS} and \cite[p.~30]{Idem}. In (ii), $b_i$ is of full defect by \ref{trial-full}. Take $G$ to be the preimage of $L$ in $\Aut(S_i)$. Then, apply \ref{trial-U}(ii).

In (i) lift to $J=\operatorname{Spin}_8^+(q)$ with $3'$-kernel. Put $e=\operatorname{ord}_3(q)$ and take the $e$-cuspidal pair $(\mathbf M,\lambda)$ of $b_i$ by \cite[proofs of Propositions~4.8 and~4.10]{BHZ}. Thus, $R_i=\Z(\mathbf M^F)_3$ and $\lambda$ is of central defect. Hence, $3\nmid|\N_J(\mathbf M,\lambda):\mathbf M^F|$. Thus, the outer $3$-group lifts on $(\mathbf M,\lambda)$ inducing $V_i$ on $R_i$. Indeed, $\C_J(R_i)=\mathbf M^F$ and the root block on $\mathbf M^F$ contains one inflation from the quotient $b_0$. A Sylow $3$-subgroup of the pair stabilizer induces $V_i$. Compare the tori via the $D_4$ root lattice at $3$.

Then, in the dual center of $\mathbf M^*$ consider lines for maximal $e$-split Levi subgroups of type $A_3$ containing $\mathbf M^*$. If $e=2$, the longest element $-1$ reduces to split type. In coordinates $e_j$ the lines are axes $\langle e_j\rangle$ and half-sum lines $(\pm1,\pm1,\pm1,\pm1)/2$ of either parity. Triality permutes the $3$ classes of $\ell$. Moreover, each $\ell$ determines a distinct subgroup $T_\ell$ of order $3$. By the roots $\pm e_j\pm e_k$, $\C(T_\ell)$ is the corresponding Levi. Noncyclic $R_i$ implies semisimple rank $\le2$. Moreover, at ranks $0,1$ each class contains $4,2$ lines respectively, and in type $A_2$ one line. Indeed, impose orthogonality to $e_1-e_2,e_2-e_3$ in order. Two orthogonal roots $\alpha,\beta$ admit one class, by $e_1-e_2$ with $e_1+e_2$ or $e_3-e_4$, contradicting triality.

The graph image of $L$ is $\mathfrak A_3\le\mathfrak S_3$. The kernel $L_0$ embeds in field automorphisms since $\Delta$ is a $2$-group. Thus, $L_0$ is cyclic, stabilizing each class. Sizes $1,2,4$ imply that $L_0$ fixes a line $\ell$, so $L_0$ fixes both generators $t$ of $T_\ell$. Repeat on the primal torus. Outside $A_2$ the root determinant is prime to $3$, so projection matches the dual of $R_i/3R_i$ with the vector space of order-$3$ elements. In type $A_2$ the kernel $L_0$ fixes three lines in dimension $2$, so $L_0$ acts trivially. Triality acts nontrivially on $V$ and on $V^*$. Hence, some $\nu\in\Lin(R_i)$ with inertia quotient $L_0$ extends there and induces with degree $3$.

Let $\widehat t$ denote the corresponding twist of $\mathbf M^F$. Put $\Psi=R_{\mathbf M}^{\mathbf J}(\lambda\widehat t)$ and denote its block projection by $\Psi_b$. Then, by \cite[proof of Lemma~3.13]{BHZ}, $\Psi$ lies in the series of $st$ for the $3'$-element $s$ attached to $\lambda$. On $3$-regular elements $\Psi$ agrees with $R_{\mathbf M}^{\mathbf J}(\lambda)$ in the lifted block. Since $\operatorname{IBr}(J)$ is linearly independent across blocks, $\Psi_b$ also agrees with $R_{\mathbf M}^{\mathbf J}(\lambda)$ there. Thus, $\Psi_b(1)_3=|J:\mathbf M^F|_3\lambda(1)_3=|J:R_i|_3$ by central defect. Equivariance implies $L_0$-invariance. Some $\eta$ of height $0$ with nonzero coefficient is fixed. Indeed, $L_0$-orbits of length $>1$ and positive heights contribute multiples of $3|J:R_i|_3$. Then, $K_i$ admits $\eta$ by descent and $\eta$ extends over $L_0$ by cyclicity. Triality $\tau$ moves the series of $\eta$ by the three classes of the $3$-part.
\end{proof}

\begin{lemma}\label{component-height}
Let $p$ be odd and $S_i$ of Lie type in characteristic $\ne p$. If $V_i$ is nonabelian, $\mh(V_i)=1$ as follows.
\par\noindent{\rm (i)}~Either \textup{(U)} fails outside {\rm \ref{known}}, or $L$ induces triality at $p=3$ in \textup{(L)}.
\par\noindent{\rm (ii)}~In \textup{(L)}, $K_i=K$, $G=KD$ and $\C_G(K)=\Z(K)=Z$.
\end{lemma}
\begin{proof}
Suppose that $\mh(V_i)>1$. In (ii), $V_i\simeq D/Z_p$ and $Z$ is cyclic by \ref{L-op} since $\chi$ is faithful on $Z_{p'}$ by minimality. In (i) a Sylow lift $Q$ to $J_i(L)$ satisfies $|Q|=|R_i||L|$. Since $Q$ acts as $D$ on $K_i$, $\Br_Q(e_{b_i})\ne0$, so $Q$ is a defect. Similarly, triality in $D_4$ allows $J_i(L)$ since $\Z(K_i)$ is a $3'$-group. Thus, intersections of $V_i$ with inner or inner-diagonal groups $H$ are defect images by intersection with $H$ and central passage.

Apply \ref{classical} for classical $S_i$ without triality and exceptional $S_i$ at $p\ge5$. If $L$ induces triality at $p=3$, apply \ref{D4three} for nonabelian $R_i$. Abelian $R_i$ contradicts \ref{common-transfer} under \ref{known}. Otherwise apply \ref{trial-choice}(i) to $R_i$. Similarly, in exceptional types at $p=3$ apply \ref{rest3}. Note that $G_2(2)'\simeq\mathrm{PSU}_3(3)$, while \cite[Proposition~3.2]{MSF} excludes $ {}^2F_4(2)'$ in (ii).
\end{proof}

\begin{lemma}\label{fixed}
Assume \textup{(U)}. Suppose that $D$ moves some $K_j$ but stabilizes $K_i$.
Then, $V_i$ is abelian and every member of $\Irr(b_i)$ extends over the outer image of $P$ on $K_i$.
\end{lemma}
\begin{proof}
Denote by $L$ the outer image of $D$. A Sylow lift $Q$ of $V_i$ to $J_i(L)$ is isomorphic to $V_i$ with $|Q|=|R_i||L|$. Since $Q$ acts as $D$ on $K_i$, $\Br_Q(e_{b_i})\ne0$. If $Q$ is abelian, \cite{KQ} and \eqref{RR-cl} imply that every $\eta\in\Irr(b_i)$ extends. Otherwise $\mh(V_i)=1$ by \ref{component-height}. Since $m>1$, $|S_i||L|<|G:Z|$, so minimality yields height $1$ above some $\eta\in\Irr(b_i)$.

By \eqref{RR-cl}, if $h_{b_i}(\eta)>0$, $h_{b_i}(\eta)=1$ and $\eta$ extends. Tensor with extensions on other $P$-orbits by \ref{choice}, contradicting \ref{RR-lift}. If $\eta$ is invariant of height $0$, pull the projective multiplicity representation $\rho$ of degree $p$ from $L$ to $P$. Tensor $\rho$ with the remaining extensions. Thus, $\theta$ on $N$ lies under $\psi\in\Irr(U)$ of degree $p\theta(1)$. As in \ref{test}, by \ref{RR-lift} and \ref{downtrace}, $\theta$ extends over a conjugate of $U$. Invariance and defect conjugacy in $YD$ imply that $\theta$ extends to $U$. Hence, Gallagher contradicts $\mh(P)>r$ in \ref{projection-bound}.

Thus, $|L:L_\eta|=p$ and $\eta$ extends over $L_\eta$. If triality occurs, choose $\eta$ by \ref{trial-choice}. Indeed, positive $h_{b_i}(\eta)$ excludes (ii), while (i) yields $|L:L_\eta|=p$ and the extension of $\eta$. Put $T=P_\eta$ and $W=\N_X(TE)$. By \ref{ram}, $E$ fixes each $\eta$ since factor characters agree on $\Z(K_i)$. Hence, $P\cap E\le T$ and $PE/E$ is Sylow in $W_i/E$. No $W_i$-conjugate of $P$ fixes $\eta$. Indeed, the outer Sylow $p$-subgroup is normal except in type $D_4$ at $p=3$. Field automorphisms centralize triality, or \ref{trial-choice} (i) excludes $L$-invariance.

Thus, each $j=i^w$ with $w\in W$ is $T$-fixed. At $i$ choose $\eta$. Then, at each other $j$ choose $\eta_j$ extending over the outer image of $F_j\in\Syl_p(W_j)$ containing $T$ by \ref{choice}. By Sylow conjugacy modulo $E$, no $\eta_j$ comes from $\eta$. Then, complete other orbits by \ref{choice}. The $W$-conjugate of $P$ fixing the tuple by \ref{test} must stabilize $i$, so it fixes $\eta$, a contradiction.
\end{proof}

\begin{prop}\label{nomove}
Each of $K_1,\ldots,K_m$ is normal in $G$.
\end{prop}
\begin{proof}
Indeed, in \ref{known}, $G=ND$ by \ref{common-transfer}. Apply \ref{move} in (L). In (U), $\mh(D/R')>r$ by \ref{common-transfer} (proof), so apply \ref{move} to $G$. Outside \ref{known} conjugates of $D$ generate the permutation action by \ref{ram} and $G=\OO^{p'}(G)$. Thus, \ref{move} suffices in (L).

In (U) suppose that $P$ moves $K_i$. Choose a shortest nonsingleton $P$-orbit $\Lambda$ of size $p^a$ and a maximal subgroup $T$ of $P$ containing a point stabilizer on $\Lambda$. Then, $P\cap E\le T$ and the $p$ orbits of $T$ on $\Lambda$ each contain $p^{a-1}$ points. Write $W=\N_X(TE)$ and choose a $W$-orbit $\Delta$ of $T$-orbits meeting $\Lambda$. Since $E$ fixes every $K_i$, $\Delta$ admits an action of $W/TE$. On $\Delta$, $TE$ acts trivially and $P$ induces a Sylow subgroup of order $p$.

Suppose that $P$ fixes no point of $\Delta$. If $i\in\Omega\in\Delta$, $W_\Omega/TE$ is of $p'$-order. Thus, $F\in\Syl_p(W_i)$ containing $T_i$ lies in $(TE)_i=T_iE$. Let $L$ denote the image of $F$ in $\Out(K_i)$. Then, transport each $\eta\in\mathcal E_i(L)$ around $\Omega$ by $T$. Adjust a $W_\Omega$-equivalence between tuples by $T$ to fix $i$. Then, adjust by $T_iE$ to normalize $F$ by Sylow conjugacy. By \ref{ram} this fixes $\eta'$. Uniqueness of $J_i(L)$ makes $\N_{W_i}(F)/F$ act on $\mathcal E_i(L)$. Hence, a single orbit implies constant $\eta(1)$ and $p'$-cardinality, contradicting \ref{choice}(i).

Choose one tuple on $\Omega$ and transport an inequivalent tuple throughout $\Delta\setminus\{\Omega\}$. At $j=i^w$ with $w\in W$, $F^w$ is Sylow in $T_jE$, so an $E$-conjugate contains $T_j$. Since $E$ fixes the transported character $\eta_j$, it extends over $T_j$. Complete outside $\Delta$ by \ref{choice}. The conjugate in \ref{test} would fix $\Omega$, a contradiction.

A fixed member of $\Delta$ is a $P$-orbit of size $p^{a-1}$, so $p^{a-1}=1$ by minimality. Its block $b_i$ is of noncyclic abelian defect $R_i$ by \ref{fixed} and \ref{known}. By \ref{base}, $b_i$ is nonnilpotent. Thus, the degrees in $\Irr(b_i)$ differ \cite[Theorem~A, proof, Step~6]{BHZ}. Hence, $\Aut(K_i)_{b_i}$ admits at least $3$ orbits by \cite[Theorem~3.1]{BHZ} on $\Irr(b_i)$. Transport to $j\in\Delta$ by $x\in W$. Since $T\le P^xE$, its preimage $D_T$ in $D$ lies in $YD^x$ with $\Br_{D_T}(e_B)\ne0$. Thus, $D_T$ lies in a $Y$-conjugate of $D^x$ by \ref{ram}. Hence, all choices extend over $T$ by \ref{fixed}. Apply \cite[Theorem~2.1]{BHZ} to $\langle x\in W^\Delta:|x|\text{ is a power of }p\rangle$, generated by $p$-elements in the permutation image $W^\Delta$. Then, some partition of $\Delta$ into $\le3$ parts admits no Sylow $p$-subgroup stabilizing each part. Choose distinct $\Aut(K_i)_{b_i}$-orbits by part and complete outside $\Delta$ as above, contradicting \ref{test}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:reduction}}
\begin{proof}%Proof of Theorem~\ref{thm:reduction}
Since $G$ acts transitively on $\{K_1,\ldots,K_m\}$, Proposition~\ref{nomove} implies that $m=1$. Hence, $N=K_1$ is quasisimple. In the cases of \ref{known}, $G=ND$ by \ref{common-transfer}. Otherwise $X/E$ is a section of $\Out(N)$ since $\C_G(N)\le Y$. As $G=\OO^{p'}(G)$, if the outer Sylow $p$-subgroup is normal, $X=PE$, so \ref{projection-bound} implies that $G=ND$. This leaves triality in type $D_4$ at $p=3$. In (L), a nonabelian image of $D$ contradicts \ref{component-height}. Even if $R$ is abelian, \ref{trial-choice}(i) implies that $V_i$ is nonabelian. In (U), \ref{trial-choice}(ii) contradicts \ref{RR-lift} for $B$. In \ref{trial-choice}(i), let $L$ be the image of $D$ in $\Out(N)$. Then, the kernel $L_0$ of the graph action of $L$ is cyclic by \ref{trial-choice}. Thus, $\eta$ induces with relative degree $3$ in $U=ND$. By \ref{RR-lift} and \ref{downtrace} a conjugate of $D$ fixes $\eta$, contradicting triality.

Thus, $K=N$ by perfectness and $R$ is nonabelian at $p=2$ by \ref{common-transfer}. Moreover, $\mh(G/K)>1$ by \ref{projection-bound} or inflation. The centralizer of $K$ is nilpotent since modulo $\Z(K)\le Z$ it embeds in $G/K$. Its Sylow $p$-subgroup is central and its $p'$-part lies in $K$, so $\C_G(K)=Z$. Hence, $G/KZ\le\Out(K/\Z(K))$ and \ref{rank} implies that $G/K$ is abelian. Thus, $G'=K$ and $F^*(G)=K$ since $F(G)\le Z$ and other components would centralize $K$.

It remains to prove that $Z=\Z(K)$. If (U) fails, this follows from $\OO_p(G)=1$ and $G=KD$. In (L) write $G/KZ$ as a product of cyclic groups $C_{m_j}$ of orders $m_1,\ldots,m_s$. Then, lift generators to $g_j\in D$ with $g_j^{m_j}\in Rz_j$ and $z_j\in Z_p$. Choose $t_j^{m_j}=z_j^{-1}$ in a cyclic overgroup $T$ of $Z_p$. In $G*T$ over $Z_p$ put $D_A=\langle R,g_jt_j\mid 1\le j\le s\rangle$ and $A=KD_A$. Modulo $K$ the lifts $g_jt_j$ generate an abelian group since $G'=K$. Their orders equal $m_j$ by projection. Hence, $A/K\simeq G/KZ$, $A/\Z(A)\simeq G/Z$ and $D_A\cap K=R$.

Extending the central character to $T$ extends $\chi$ to $AT$, irreducibly on $A$. Since $D_AT=DT$, the Brauer images of $e_b$ at $D_A,D$ agree, so $D_A$ is a defect by orders. Thus, $|A:D_A|=|G:D|$ leaves $h$ unchanged. Moreover, $D_A'=D'$ meets $T$ trivially by \ref{L-op}. Linear characters on $D\cap T$ and $D_A\cap T$ extend. Twisting yields the degrees of $DT/T$ for $D$ and $D_A$. Thus, $\mh(D_A)=r$, so minimality implies that $Z=\Z(K)$ since $|A:\Z(A)|=|G:Z|$.
\end{proof}

\section{The two inequalities for almost simple quotients}\label{sec:large}

\subsection{Cyclic extensions and the upper bound at three}
Put $S=K/\Z(K)$ as in Theorem~\ref{thm:reduction}. For $p=3$ let $F$ denote a Frobenius map over $\mathbb F_q$ with $3\nmid q$.
\begin{lemma}\label{cyclic-Levi}
In \textup{(U)} suppose that $K\le H\normal G$ with $G/H$ cyclic. Write $H=J/Z$ and $J=\mathbf J^F$ for a simple algebraic group $\mathbf J$ in characteristic $\ne p$ with $Z\le\Z(J)$ a $p$-group. Let $b$ lie below $B$ on $H$.
\par\noindent{\rm (i)}~Suppose that the dual $p'$-element $s$ of the lift $b_J$ admits a connected centralizer $\mathbf C$ with minimal containing Levi $\mathbf M^*$ proper. Assume that a generator modulo $H$ lifts to $\sigma$ on $\mathbf J$ with $\sigma F=F\sigma$ and $\sigma$ a product $\sigma_d\sigma_f\sigma_g$ with $\sigma_d$ inner-diagonal, $\sigma_f$ a field map and $\sigma_g$ a diagram map.
\par\noindent{\rm (ii)}~Let $\mathbf M$ be dual to $\mathbf M^*$ and put $\bar M=\mathbf M^F/Z$. Some $p$-element $g$ generating $G/H$ modulo $H$ normalizes $\bar M$ and a block $c$ whose defects are $H$-conjugate to those of $b$.
\par\noindent{\rm (iii)}~Moreover, the block $A$ of $\bar M\langle g\rangle$ over $c$ satisfies $\{h_A(\eta):\eta\in\Irr(A)\}=\{h_B(\chi):\chi\in\Irr(B)\}$. Take $g=1$ if $G=H$.
\end{lemma}
\begin{proof}
The lift $\sigma$ stabilizes $b_J$ by central passage, so it stabilizes $e_s^J$. Choose a rational torus pair $(\mathbf T,\theta)$ in $\mathbf M$ dual to $(\mathbf T^*,s)$ in $\mathbf M^*$. By \cite[\S2, Proposition~4.8, proof]{Ru}, \cite{CE} the dual of $\sigma(\mathbf T,\theta)$ is rationally conjugate to $(\mathbf T_1^*,s)$ with $\mathbf T_1^*\le\C_{\mathbf J^*}(s)\le\mathbf M^*$. Thus, dualizing in $\mathbf M^*$ by restricting roots yields in $\mathbf M$ a pair conjugate by $J$ to $\sigma(\mathbf T,\theta)$. Adjust $\sigma$ accordingly.

Indeed, either pair determines $\mathbf M$. Over a common splitting extension $\mathbb F_{q^a}$ take roots $\alpha$ for which $\theta\circ\operatorname{Norm}_{F^a/F}$ is trivial on $\alpha^\vee(\mathbb F_{q^a}^{\times})$. The dual roots are trivial on $s$ since dual norm is inclusion. Testing $\alpha^\vee$ for $\alpha$ is invariant since $q$-powers permute units. The span of $\{\alpha\}$ determines the Levi dual to $\C_{\mathbf J^*}(Z^\circ)$ for $Z^\circ=\Z^\circ(\C_{\mathbf J^*}(s))$. Thus, the adjusted lift normalizes $\mathbf M$ and by duality stabilizes $e_s^M$ for $M=\mathbf M^F$.

The full centralizer lies in $\mathbf M^*$. By \cite[Theorems~1.3 and~7.7]{BDR} signed Lusztig induction $R_{\mathbf M}^{\mathbf J}$ matches $b_J,c_M$ and defects. Moreover, degrees scale by $|J:M|$ without the characteristic $\ell$-part. Both central actions on $\mathcal X$ agree. Modulo $Z$ heights and central characters agree. Thus, $\Irr(b)\leftrightarrow\Irr(c)$ matches defects. Hence, transporting $\mathbf P$ by \cite[Lemma~2.23]{Ru} and independence on $\mathcal E(J,s)$ for $s$ imply equivariance. Choose the $p$-part $g$ of the adjusted representative or $1$ for trivial quotient.

In both extensions $\theta$ extends to inertia. Thus, by \eqref{RR-cl}, over $\theta$ of height $h$ the heights equal $h+\log_p d$ for its $g$-orbit length $d$, as in (iii).
\end{proof}

\begin{prop}\label{e6up}
If $B$ violates \textup{(U)} minimally at $p=3$ and $S$ is of type $E_6^\epsilon(q)$ with $3\nmid q$, $G/K$ induces only field actions modulo $\operatorname{Inn}(S)$.
\end{prop}
\begin{proof}
Suppose otherwise. Then, $3\mid q-\epsilon$ and a diagonal automorphism occurs. Since $\Z(K)$ is cyclic of $3'$-order and the usual multiplier is $C_3$, $K=S$. At $ {}^2E_6(2)$ the diagonal group acts faithfully on $C_2^2$ \cite[Theorem~6.3.1]{GLS}, \cite[p.~30]{Idem}, so again $K=S$. Let $K_0$ be simply connected with $Z_0=\Z(K_0)$ and $\widehat K$ adjoint with $|\widehat K:K|=3$. Put $H=J/Z$ with $(J,Z)=(\widehat K,1)$ if $\widehat K\le G$ and $(K_0,Z_0)$ otherwise. The diagonal and field $3$-parts centralize each other and $G/H$ is cyclic.

Lift the block $b$ of $H$ below $B$ to $b_J$ of $J$. Moreover, the block on $K$ is not quasi-isolated \cite[Theorem~5.10]{MSF}. Thus, $b_J$ is not quasi-isolated. Indeed, for $J$ adjoint, the dual $3'$-element maps to that for $K_0$ \cite[Proposition~4.6]{STV} by restriction. The kernel is $C_3$, so unique $3'$-lifts match centralizers. By Steinberg $\C(s)$ is connected since $K_0$ is simply connected.

On either $J$ the generator acts through $\operatorname{Inndiag}(J)$ and field maps \cite[Section~2.5]{GLS}. Action on $K$ determines that on $H$ since $\C_H(K)=1$. Apply \ref{cyclic-Levi} to the minimal Levi containing $\C(s)$. Then, $Y=\bar M\langle g\rangle<G$. Indeed, $Y=G$ implies that $K\le\bar M$ by perfectness. Positive root counts contradict $|K|_\ell\le|\bar M|_\ell$ for $\ell\mid q$ prime.

The block over $c$ is of defect $P$ with $T=P\cap\bar M$ a defect group of $b$ up to conjugacy. Moreover, $P$ is nonabelian by \cite{KQ,BHZ} since heights match $h_B$ on $B$. If $T$ is abelian, $\mh(P)=1$ by Section~\ref{lg-start}. If $T$ is nonabelian and $P>T$, $G>H$, so field projection makes $q$ a cube. Since $P/T$ is cyclic and Levi types are $A_i$ ($i\le5$), $D_4,D_5$, Lemma~\ref{E6-proper} implies that $\mh(P)=1$. Thus, minimality and \ref{cyclic-Levi}(iii) yield height $1$ in $B$.
\end{proof}

\subsection{The lower bound at two}\label{proj2}
In (L) at $p=2$ put $S=K/\Z(K)$ and $P=DZ/Z$ with $T=P\cap S$. Then, $T$ is nonabelian and $\mh(P)>1$. Let $D_8$ be dihedral and $Q_8$ quaternion, both of order $8$. Assume $q$ odd throughout.

Suppose that $m=2h$ is a $2$-power. Take $Y$ equal to $\mathrm{PGL}_m^\eta(v)$ or $\mathrm{PCSp}_m(v)$ with special subgroup $Y_0$. Extend $Y$ to $A$ by field maps and inverse transpose $\gamma$ where applicable. In dimension $2$ they act in $\mathrm P\Gamma\mathrm L_2(v)$ \cite{GLS}, including $v=3$ since $\Aut(S_4)=S_4$.

\begin{lemma}\label{space2}
Let $H$ be a $2$-group.
\par\noindent{\rm (i)}~If $H\le\mathrm P\Gamma\mathrm L_2(v)$ is nonabelian, $\mh(H)=1$. A Sylow subgroup $Q$ admits a map to $C_2$ nontrivial on $Q\cap\PSL_2(v)$.
\par\noindent{\rm (ii)}~Suppose that $H$ acts transitively on $d$ factors through $A\wr\mathfrak S_d$ with independent Sylow subgroups of $Y_0$ in the image. Then, $\mh(H)=1$ unless $dh=1$, $v\equiv3,5\bmod8$ and the image of $H$ is abelian.
\end{lemma}
\begin{proof}
A torus normalizer $\N(T)$ contains a dihedral Sylow $2$-subgroup of order $2(v-\delta)_2$ with $4\mid v-\delta$ and $\delta=\pm1$. Each subgroup needs $\le2$ generators plus one field generator $\sigma$. Thus, (i) follows from \ref{rank}. Reflection parity on $\N(T)$ is nontrivial on $\PSL_2(v)$ since both diagonal classes meet $T$. It extends across field automorphisms since $T$ splits for even field degree.

Take $h$ planes $V_j$, orthogonal where applicable. In $\mathrm{GL}^\eta$ and $\mathrm{Sp}$ the $2$-part equals the $h$th power of plane order at $2$ times $|h!|_2$ by pairing indices. Moreover, similitudes on $V_j$ admit every multiplier $\mu$. Field and graph maps stabilize $\bigoplus_j V_j$, yielding a projective wreath action on $dh$ planes. Special groups on $V_j$ act independently. Moreover, permutations satisfy $\det=1$. Hence, $W$ acts transitively with Sylow permutations per $Y$-factor. Applying (i) in Sylow coordinates yields $Y^d$ yields $C_2^{dh}\rtimes W$. If $dh>1$, take $M$ maximal in $W$ containing a point stabilizer $W_j$. Adding coordinates on each $M$-orbit yields $D_8$. Otherwise (i) suffices since abelian image of $Q\cap\PSL_2(v)$ requires $(v^2-1)_2=8$.
\end{proof}

For $X=\mathrm{SL}_n^\epsilon(q)$ or $\mathrm{Sp}_{2n}(q)$ above $S$, the Sylow lift $U$ of $T$ in $X$ satisfies \ref{pcentral}(ii) by \ref{pscalar}.

\begin{lemma}\label{simple-space}
Consider a $P$-orbit of nonlinear simple $U$-spaces $V_j$. Moreover, in symplectic type include $V_j^*$ and exclude orthogonal simple spaces $V_j$. Then, $P$ acts as in {\rm \ref{space2}(ii)}.
\end{lemma}
\begin{proof}
Descend $F$-orbits by \ref{natural-lift}. On alternating $V_j$, Schur determines both forms on $V_j\otimes E_j$ up to reciprocal scalars. Moreover, $\SL,\mathrm{SU},\mathrm{Sp}$ over $v=q^d$ centralize $\C_X(U)$ and are normalized by $U$. Thus, \ref{pcentral}(ii) puts independent Sylow groups in $U$, also on dual pairs $V_j,V_j^*$. Representatives of $P$ \cite[Section~2.5]{GLS} normalize $U$ and permute its simple matrix algebras $\End(V_j)$. On each $\End(V_j)$ field and transpose modify conjugation by $g\in\GL(V_j)$. Thus, one coordinate of $P$ determines translates and partners of $V_j$. The linear part centralizes $F$ projectively and scales forms. Scalars and $F$ act trivially projectively.
\end{proof}

\subsectionanchor{twoac}
\begin{lemma}\label{lev2}
If $q$ is odd, each defect of a $2$-block of $Y$ is a Sylow $2$-subgroup of the indicated rational Levi $M$, allowing trivial factors.
\par\noindent{\rm (i)}~If $Y=\mathrm{GL}_n^\epsilon(q)$ take $\prod_i\mathrm{GL}_{l_i}^{\eta_i}(q^{d_i})$ with $\eta_i=\epsilon^{d_i}$. Each factor attains all determinants of $Y$.
\par\noindent{\rm (ii)}~For $Y=\mathrm{Sp}_{2n}(q)$ take $\mathrm{Sp}_{2b}(q)\times\prod_i\mathrm{GL}_{l_i}^{\eta_i}(q^{d_i})$.
\end{lemma}
\begin{proof}
Moreover, the odd-order element $s$ admits Levi centralizer $\mathbf M^*$ \cite[Lemma~3.3]{KM}. Eigenvalue orbits of $s$ determine dual factors. In $\SO$ pair reciprocals, with the $1$-eigenspace dual to $\mathrm{Sp}$. Then, by \cite[Theorem~7.7]{BDR} take defects in $M$. Since $s$ is central, twist the unipotent $M$-block \cite[Lemma~3.3]{KM}, \cite[Theorem~9.12]{CE}. On $T_i$ of order $q^{d_i}-\epsilon^{d_i}$ the determinant norm of exponent $\sum_{j<d_i,\,j\ge0}(\epsilon q)^j$ is onto.
\end{proof}

\begin{lemma}\label{D8actual}
Let $X=\mathrm{SL}_n^\epsilon(q)$. If $T$ is a nonabelian projective image of $U$, a defect group at $2$, $T$ maps onto $D_8$.
\end{lemma}
\begin{proof}
By covering in $\mathrm{GL}_n^\epsilon(q)$, $U$ is Sylow subject to $\det=1$ by \ref{lev2}. Write $l_i=2h+e\ge2$ with $e=0,1$. Then, take $h$ planes and $e$ lines by orders. If $h\ge2$ choose a nonsingleton plane orbit $\Lambda$. Special groups and permutations on $\Lambda$ act with determinant $1$. Thus, reflection sums in \ref{space2} annihilate $\Z(X)$ and yield $D_8$.

If $h=1$ an extra factor or line compensates $\det$ by \ref{lev2}. Thus, the dihedral image $I$ satisfies $|I|\ge8$. On a lone plane $V$ the special Sylow group $Q$ suffices unless projectively abelian. Then, $v=q^{d_i}\equiv3,5\bmod8$, so $d_i$ is odd and $(v-\epsilon^{d_i})_2=(q-\epsilon)_2$. All plane $2$-scalars are ambient, so $T$ is abelian.
\end{proof}

\begin{prop}\label{twolin}
If $B$ violates \textup{(L)} minimally at $p=2$, $S\ne\PSL_n^\epsilon(q)$ for odd $q$.
\end{prop}
\begin{proof}
If $n=2$ apply \ref{space2}(i). Otherwise \ref{simple-space} and \ref{space2} leave nonlinear planes $V_i$ with $v\equiv3,5\bmod8$ and abelian projective image. The special $C_2^2$ is self-centralizing in $D_8$. Hence, its special lift is $Q_8$ by order and uniqueness of $-I$. Independent lifts generate $U$ modulo scalars on $V_i$, central in $U$. Since every map $Q_8\to D_8$ is of abelian image, $T$ cannot map onto $D_8$. This contradicts \ref{D8actual} by lifting through $X$ via central $2$-passage and trivial odd summand unless $S$ admits an exceptional multiplier.

Only $\mathrm{PSU}_4(3)$ remains \cite{GLS}. Minimality makes $\chi$ faithful on $\Z(G)_{2'}$, so $\Z(G)_{2'}$ is cyclic. The rotations of $\Out(S)=D_8$ act faithfully on the exceptional $\mathbb F_3^2$ \cite[Theorem~6.3.1]{GLS}, \cite[p.~31]{Idem}, with generator squaring to $-1$ by its minimal polynomial. Since $G/K$ fixes the surviving quotient pointwise, $|P:T|\le2$.

Since $v=3^d\equiv3,5\bmod8$, $d=1$ in dimension $4$. In the rational determinant kernel of \ref{natural-lift}, $U$ is Sylow by \ref{pcentral}(ii). Distinct planes compensate $\det$, yielding $D_8$. A repeated plane imposes $\det(g)^2=1$ in $\mathrm{GU}_2(3)$, of order $16$ at $2$, so $|T|\le4$ modulo scalars. With one plane $V$, each line of multiplicity $1$ compensates by norm, even on a $2$-cycle. A repeated line imposes $\det(g)c^2=1$ with $c\in C_4$. Thus, $|U|\le32$ and $|T|\le8$. Now, \ref{rank} applies since $d(T)=2$.
\end{proof}

\begin{prop}\label{twosp}
If $B$ violates \textup{(L)} minimally at $p=2$, $S\ne\operatorname{PSp}_{2n}(q)$ for odd $q$.
\end{prop}
\begin{proof}
Take $n\ge2$ by \ref{twolin}. Apply \ref{lev2}(ii) to $U$ since $X$ covers $K$ \cite{GLS}. If $l_i\ge2$, a plane orbit from \ref{D8actual} spans irreducible $W$ by quaternion actions and transitivity. Moreover, $W\not\simeq W^*$. At $v=q^{d_i}$ take a scalar of order $4$ on one plane if $4\mid v-\eta_i$, otherwise torus eigenvalues $\lambda,\lambda^{\eta_i v}$ with $|\lambda|=2(v+\eta_i)_2=(v^2-1)_2$. Inversion moves both spectra. Conjugacy in $Y$ allows the other planes $V_j$ to remain fixed pointwise. Thus, $W,W^*$ contradict \ref{simple-space} and \ref{space2} since a Sylow $2$-subgroup of $\mathrm{PGL}_2(v)$ is nonabelian.

Hence, $l_i=1$ throughout. Symplectic orbits yield irreducible alternating $W$. By \ref{space2} and nonabelianity of $T$, $b=1$ and $q\equiv3,5\bmod8$. Thus, $U$ is a product of $Q_8$ with an abelian group $A$. If $P=T$ extend the scalar character of $Q_8$ across $A$. Otherwise the odd field degree $f$ leaves a nonsquare similitude $g$ stabilizing the unique nonlinear plane $W$. Since $\det(g|_W)$ is nonsquare, $g$ enlarges $C_2^2$, contradicting \ref{space2}.
\end{proof}

\subsectionanchor{twoort}
By low-rank isomorphisms take $S=\mathrm P\Omega(V)$ with $N=\dim V\ge7$. The spinor norm on $\mathrm{SO}(V)$ is of kernel $\Omega(V)$ \cite{MT,GLS}.

\begin{lemma}\label{orthmodel}
Suppose that $U$ is the full preimage of $T$ in $\Omega(V)$.
\par\noindent{\rm (i)}~After conjugation $U$ is a Sylow $2$-subgroup of
\begin{equation}\label{orth-eq}
 \left(\mathrm{SO}(V_0)\times\prod_i
 \mathrm{GL}_{l_i}^{\eta_i}(q^{d_i})\right)\cap\Omega(V),
 \text{ where }\dim V_0+2\sum_i d_i l_i=N.
\end{equation}
\par\noindent{\rm (ii)}~Each factor $\GL_{l_i}^{\eta_i}(q^{d_i})$ contributes determinant modulo squares to $\nu$. Moreover, $\nu$ is onto on $\mathrm{SO}(V_0)$ if $\dim V_0\ge2$.

\par\noindent{\rm (iii)}~We may take $P$ acting by projective semilinear similitudes normalizing $U$.
\end{lemma}
\begin{proof}
In split $D_4$ conjugate the outer $2$-group fixing the vector node, transporting $K$ and $B$. Thus, semilinear similitudes represent $P$ and normalize $U$ since $T\normal P$. Lift through the spin cover of $K$ with central $2$-kernel. As in \ref{lev2}, the odd element $s$ admits a connected Levi centralizer $\mathbf M^*$. The Levi block $b_M$ is of full defect since $\Z(\mathbf M)/\Z^\circ(\mathbf M)$ is a quotient of $\Z(\Spin(V))$. Project the defect in \cite[Theorem~7.7]{BDR} through $\Spin(V)$. The spin Levi above $\SO(V)$ comes from $F$-orbits of dual pairs $V_i,V_i^*$, yielding \eqref{orth-eq}.

Then, a torus coordinate of $\GL_{l_i}^{\eta_i}(q^{d_i})$ becomes hyperbolic over $\overline{\mathbb F}_q$. It cannot lift to the lattice $L$ of even coordinate sum for $\Spin(V)$. Thus, the double cover $\pi$ is connected. Lang yields rational index $2$. Since $\SL$ is simply connected, it lifts. Thus, $\det(g)$ is square for each lift $g$. Similarly, choose $T$ on $V_0$ if $\dim V_0\ge2$.
\end{proof}

Apply \ref{simple-space} also to dual pairs $V_i,V_i^*$ and alternating spaces $V_i$ with alternating multiplicity form on $E_i$. Special groups lift to $\Spin(V)$, so \ref{pscalar} and \ref{pcentral}(ii) yield independent Sylow $2$-subgroups.

\begin{lemma}\label{orthlinear}
In {\rm \eqref{orth-eq}} every $l_i=1$.
\end{lemma}
\begin{proof}
If $l_i\ge2$ take the planes of \ref{D8actual} over $v=q^{d_i}$. Suppose that $l_i\ge3$, another factor occurs or $\dim V_0\ge2$. Compensating $\nu$ yields full Sylow projection on each $W$ and plane permutations of determinant $1$. A largest orbit spans irreducible $U_1$ by independence and transitivity. Hence, on $U_1$ each invariant nondegenerate pairing $\beta$ on $U_1$ restricts nondegenerately to $W$ by the special group $\SL_2^{\eta_i}(v)$, contradicting \ref{twosp}. Thus, \ref{space2} excludes even $l_i=2$.

On a lone plane $W$ with $\dim V_0\le1$, a Sylow subgroup $Q$ acts irreducibly. The quaternion subgroup $Q_8$ makes self-duality alternating. By \ref{space2}, $v\equiv3,5\bmod8$, so $q$ is nonsquare and $d_i$ odd. Scalars and $Q_8$ generate the lift since $Q_8$ induces $C_2^2$. Its derived involution acts as $-1$ on all translates and duals, so $V_0=0$ makes $T$ abelian.

If $\dim V_0=1$ and $P=T$, $P$ contains an abelian subgroup of index $2$. Otherwise field degree is odd and $G/Z=\mathrm{SO}(V)$ with defect $P$ by the $2$-multiplier. With symplectic dual \ref{orthmodel} yields \eqref{orth-eq} without $\nu$. Moreover, a nonlinear factor $\GL_{l_i}^{\eta_i}(q^{d_i})$ maps onto $D_8$ as in \ref{D8actual}. So does a residual $V_0$ of dimension $\ge3$ by the calculation below. Otherwise $P$ is abelian.
\end{proof}

Put $c=v_2(q-\delta)\ge2$ with $\delta=\pm1$ and $d=\dim V_0$. Then, split off $r$ planes of sign $\delta$ leaving $V_1$. If $d=2j+1$ take $r=j$. If $d=2j$ take $r=j$ in sign $\delta^j$ and $r=j-1$ otherwise. Choose dihedral groups of order $2^{c+1}$ on the planes, Sylow permutations in $\mathfrak S_r$ and a Sylow subgroup on $V_1$. The product is Sylow by the $2$-parts $2^{1+j(c+1)}|j!|_2$ and $2(q^j-\nu)_2\,2^{(j-1)(c+1)}|(j-1)!|_2$ in odd dimension and even dimension $2j$ of sign $\nu$ respectively. Then, impose determinant $1$. If $d$ is odd the line compensates, yielding $D_8$ if $r>0$ via a dihedral factor $D_{2^{c+1}}$ or sums on $\Lambda$ as in \ref{space2}.

\begin{prop}\label{twoorth}
If $B$ violates \textup{(L)} minimally at $p=2$, $S$ is not of type $B,D,{}^2D$ over $\mathbb F_q$ with $q$ odd.
\end{prop}
\begin{proof}
By \ref{orthmodel} and \ref{orthlinear} impose $\nu=1$ including general tori. Each rotation group $C_{2^c}$ surjects onto the spinor quotient \ref{orthmodel}(ii). If $r=0$ or $d=2$ the group $U$ is abelian.

\begin{itemize}
\item[{\bf Step 1.}] Suppose that $r\ge2$.
\end{itemize}
Take the unique largest plane orbit $\Lambda$ of size $k=2^{\lfloor\log_2 r\rfloor}$ with sum $W$. Rotations correct spinor norms on $\Lambda$. Thus, correcting $\det$ and spinor norm on another plane $W_j$ yields full dihedral projection on $W_i$. Its own $-1$ distinguishes each plane since $-I=\rho^2$ for a rotation $\rho$ of order $4$. Thus, the transitive action on $W$ is absolutely irreducible. Since $V_1$ and tori contribute only lines, $P$ stabilizes $W$ acting by projective semilinear similitudes.

If $k\ge4$ conjugate into a Sylow $2$-subgroup permuting planes by orders on $W$. All multipliers $\mu$ occur simultaneously. If $q$ is square, the planes $W_i$ admit bases over $\mathbb F_\ell$. The image of $P$ contains a Sylow $2$-subgroup of $\mathrm P\Omega(W)$ by construction on $W$, inducing Sylow permutations by correcting $\nu$ on one $W_i$. Four blocks of size $k/4$ yield $D_8$.

If $k=2$, $W$ is split. Moreover, $U$ induces a Sylow subgroup in $\mathrm{PSO}(W)$ by correcting $\nu$ on a general torus if $r=2$ and $d\le6<N$, otherwise on the third plane. On $2\times2$ matrices with determinant form, $x\mapsto axb^{-1}$ with $\det a=\det b$ describes $\SO(W)$ by orders. Projectively take pairs in $\mathrm{PGL}_2(q)^2$ of equal determinant class. Thus, multipliers $\mu$ occur for arbitrary $(a,b)$. Transpose swaps $a,b$ and field maps $\sigma$ act semilinearly. Both projections of $P$ contain Sylow $2$-subgroups with independent special actions of $\PSL_2(q)$. Thus, apply \ref{space2}(i) on a stable factor $\mathrm{PGL}_2(q)$ or (ii) on both.

\begin{itemize}
\item[{\bf Step 2.}] Assume $r=1$.
\end{itemize}
Only $d=3$ or minus type $d=4$ remains. A torus corrects $\nu$ and $V_1$ absorbs $\det$. Moreover, the sole nonlinear plane $W$ admits full dihedral projection of order $2^{c+1}$. By \ref{space2}(i), $P$ acts through an abelian subgroup of $\mathrm{PGL}(W)$ on $W$, so $c=2$ and field degree is odd. Moreover, $\mathrm{PGO}(W)$ on $W$ is dihedral of order $2(q-\delta)$. Isometries form a subgroup of index $2$ by multiplier square class. In $D_8$ no abelian subgroup properly contains $C_2^2$. Hence, every multiplier is square and $P$ admits isometric representatives on $V$.

If $d=3$, $V_1$ is a nondegenerate line. If $d=4$, the Sylow four group on $V_1$ acts by independent signs on orthogonal $L_1,L_2$ of different norm classes. Indeed, $\det(V_1)$ is nonsquare in minus type at $4\mid q-1$ and the split plane at $4\mid q+1$. Both signs $\pm$ occur with trivial tori. Correct $\det$ and spinor norm on $W$ by reflection and rotation. Thus, $\lambda_i$ are distinct of multiplicity $1$. Torus characters occur in reciprocal pairs $\nu,\nu^{-1}$ with even multiplicity if $\nu=\nu^{-1}$.

Hence, isometries representing $P$ stabilize $L_i$ since norm classes differ. Representatives of $P$ fixing a given line $L$ pointwise form a group. Restriction to $W$ remains nonabelian since multiplying by $\pm I$ leaves a nontrivial commutator from $U$ unchanged. The dihedral image yields degree $2$.
\end{proof}

\subsectionanchor{invtwo}
Take $(\widetilde J_i,J_i)=(\mathrm{GL}_{m_i}^{\eta_i}(v_i),\mathrm{SL}_{m_i}^{\eta_i}(v_i))$ with $m_i=2,6$ or $(\mathrm{CSp}_6(v_i),\mathrm{Sp}_6(v_i))$ with $v_i$ odd. Moreover, allow simply connected $J_i=E_7(v_i)_{\rm sc}$ with central involution $c$ and regular embedding $(\mathbf J_i\times\mathbb G_m)/\langle(c,-1)\rangle$ into $\widetilde J_i$. Let $L_i/J_i$ be Sylow at $2$ in the cyclic quotient via $\det$, multiplier $\mu$ or squared torus coordinate. Scalars of $2$-power order cover its squares, so $L_i$ induces inner-diagonal actions with quotient $C_2$.

\begin{lemma}\label{twojoin}
Let $X_0=J_1J_2\normal X$ be a central product over $\langle c\rangle$ with $|X:X_0|=2$. Suppose that $X$ induces the image of $L_i$ on $J_i$ and $X_0$ acts by inner automorphisms. Let $T$ be a defect group in $X$.
\par\noindent{\rm (i)}~Then, $T\cap X_0=R_1R_2$ and $|T:T\cap X_0|=2$, with $R_i=T\cap J_i$ a defect group in $J_i$.
\par\noindent{\rm (ii)}~The image $Q_i$ of $T$ on $J_i$ comes from a defect group in $\widetilde J_i$. In types $A_1,E_7$, $Q_i$ is a defect group in adjoint $J_i^{\rm ad}$.
\end{lemma}
\begin{proof}
Moreover, the block below on each $J_i$ is $L_i$-invariant. In classical types a defect $D_i$ in $\widetilde J_i$ maps onto $L_i/J_i$ by \ref{lev2}. For the multiplier $\mu$, \cite[Lemma~3.3]{KM} and Lang on $\ker\mu$ yield all multipliers. Odd index leaves $|D_i|$ unchanged in $L_i$, so the inertia formula applies. In $E_7$ choose an odd-order $s$ whose series meets $b_i$ \cite[Theorem~9.12]{CE}. By Steinberg $\C(s)$ is connected. Thus, the odd lift $\hat s$ of $s$ is unique. Lang on the torus $\mathbf T$ lifts $s$ to the dual embedding. Restriction of $\mathcal E(\widetilde J_i,\ts)$ is bijective \cite[Lemma~4.8]{STV}, implying invariance.

Thus, $e_i$ remain block idempotents in $L_i$ and $e_1\otimes e_2$ maps to a block idempotent in $X_0,X$, as in (i). By \ref{pcentral} some odd $u$ in the support of $e_1e_2$ centralizes $T$ and lies in $X_0$. Its unique odd lift $(u_1,u_2)$ is fixed componentwise with $u_i$ in the support of $e_i$. Since $Q_i$ contains the image of $R_i$ with index $2$, a Sylow lift in $L_i$ centralizes $u_i$ with order $(|R_i|/2)\cdot2\cdot|\Z(\widetilde J_i)|_2=|R_i||L_i:J_i|$. Thus, the coefficient implies defect in $L_i$ and up to conjugacy in $\widetilde J_i$ by odd index. For $A_1,E_7$ the adjoint kernel is a central $2$-group.
\end{proof}

\begin{lemma}\label{matrixdef}
Suppose that $V$ is a nonabelian defect group in $\widetilde J_i$. Its projective image $Q$ is nonabelian. Moreover, $\mh(A)=1$ for any $2$-group $A$ of semilinear and graph automorphisms with $Q\normal A$.
\end{lemma}
\begin{proof}
In linear and unitary types \ref{lev2} yields $\GL_l^\eta(v)$ with $l\ge2$. Its plane orbit spans nonlinear simple $W$ as in \ref{twosp}. Hence, full projection for $\dim W=2$ implies nonabelian image in $\mathrm{PGL}_2(v)$. Otherwise independent special groups on $W$ and transitive plane permutations suffice. Since $V$ contains the central $2$-part, it uniquely lifts $Q$. Thus, $A$ normalizes $V$. Apply \ref{simple-space} and \ref{space2}.

For similitudes $V_s=V\cap\mathrm{Sp}_6(v_i)$ is Sylow in the Levi kernel $M_s$ of the multiplier. If $M_s$ is toral, so is the Levi $M$. A nonlinear factor $\GL_l^\eta(v)$ or symplectic factor of dimension $\ge4$ suffices by \ref{twosp}. Otherwise the symplectic plane $W$ alone is nonlinear. A nonsquare multiplier $\mu$ of $V$ yields nonsquare determinant on $W$, so the image is Sylow in $\mathrm{PGL}_2(v_i)$. Apply \ref{space2}(i).
\end{proof}

\begin{lemma}\label{spin-projection}
Let $R$ be a spin defect in dimension $N\in\{9,10,12,16\}$, Sylow in a nontoral Levi $M$. Suppose that a $2$-group $A$ of projective semilinear similitudes with $\bar R\normal A$ acts on the image $\bar R$.
\par\noindent{\rm (i)}~Then, $\bar R$ is nonabelian and $\mh(A)=1$ except possibly in {\rm (ii)}.
\par\noindent{\rm (ii)}~The exception requires $N=12$ with a single general plane and $q^3\equiv3,5\bmod8$.
\end{lemma}
\begin{proof}
Apply \eqref{orth-eq}. If $l_i\ge2$, a compensated stabilizer induces Sylow $2$-action in $\mathrm{PGL}_2(q^{d_i})$ by \ref{orthlinear}. Without compensation $\PSL_2(v)$ still contributes its Sylow subgroup. Only $l_i=2$ with $N=4d_i$ or $N=4d_i+1$ and $q^{d_i}\equiv3,5\bmod8$ can escape. Then, $d_i$ is odd, yielding (ii).

If all $l_i=1$, put $d=\dim V_0\ge3$. With two planes of sign $\delta$ take a transposition $\tau$ and a rotation $\rho$ of order $4$ on a moved plane. Correct $\nu$ by rotations on a fixed plane $W_3$ or general torus $T_0$, available if $r=2$ since $d\le6$. Then, $[\tau,\rho]$ is nonscalar. If $r=1$ and $d=3,4$ a general torus compensates. A rotation $\rho$ of order $4$ and a reflection corrected on $V_1$ yield $-1$ on this plane alone.

Thus, outside (ii), $\bar R$ is nonabelian. Apply \ref{orthlinear} and \ref{twoorth} (proofs) to $A$. Indeed, $R$ satisfies \ref{pcentral}(ii) by \ref{pscalar} without triality. For $\dim W=2$, (ii) covers the lone plane $W$.
\end{proof}

\begin{prop}\label{smalltwo}
If $B$ violates \textup{(L)} minimally at $p=2$ in odd characteristic, $S$ cannot be of type $G_2,{}^2G_2,{}^3D_4,F_4$ or $E_6^\epsilon$.
\end{prop}
\begin{proof}
In $ {}^2G_2(q)$ Sylow $2$-subgroups are abelian \cite[Proposition~4.1]{BM}. With $P,T,S$ as in Section~\ref{proj2} choose an involution $z\in T'\cap\Z(P)$ by the class equation. If $K$ is not the exceptional cover of $G_2(3)$, inflate the block of $K$ to the trivial central summand of $Y=\mathbf Y^F$ through its odd central kernel $Z_0$. Denote the lifted defect by $T$ and its unique involution above $z$ again by $z$. Then, the connected centralizer $\mathbf X=\C_{\mathbf Y}(z)$ admits $T$ as a defect group in $X=\mathbf X^F$ by the Brauer argument of \ref{rest3}.

Since $P$ fixes $z$, its standard lifts stabilize $\mathbf X$ and $T$, agreeing on $Y$ by perfectness. The lifts of $P$ induce inner-diagonal automorphisms of $\mathbf X$ and field and diagram maps. Moreover, $P$ may permute isomorphic factors. Rational $A_1$ factors admit projective semilinear actions. If $S$ is of type $G_2$ in characteristic $3$, the graph map $\gamma$ may exchange lengths. By \cite[Proposition~1.2]{LLS}, \cite[Table~1]{PW} $\mathbf X$ is of type $A_1^2$ in $G_2$, $A_1(q)A_1(q^3)$ on rational orbits in $ {}^3D_4$, and $A_1C_3$ or $B_4$ in $F_4$. In $E_6^\epsilon$ the types are $A_1A_5$ or $D_5T_1$. Moreover, $T_1$ is a torus of dimension $1$ and the odd center of $E_6$ lies in $\mathbf X$.

\begin{itemize}
\item[{\bf Step 1.}] Suppose that $\mathbf X$ contains two rational simple factors $J_i$.
\end{itemize}
The covers multiply with kernel $\langle(-1,-1)\rangle$ \cite[Table~1]{PW}, diagonal across four $A_1$ factors for triality. Thus, Lang yields $X_0$ of index $2$. A representative $x\notin X_0$ lifts with discrepancy $(-1,-1)$ under $F$, still nontrivial under $F^3$ on the triality orbit. Thus, $x$ induces both diagonals in \ref{twojoin}.

A defect $D_i$ in \ref{twojoin} is nonabelian. Otherwise lifts of $T$ centralize each other coordinatewise since scalars $c$ leave commutators unchanged. Frobenius $F$ determines each orbit. If $P$ stabilizes a factor $J_i$ with nonabelian image, apply \ref{matrixdef} to $\pi_i(P)$ for the projection of $P$. Exchanged factors are both $A_1$ over the same field. Their defects $D_i$ are Sylow \ref{lev2} since proper Levis in $A_1$ are tori. Thus, \ref{twojoin} yields independent special $2$-Sylows in $T\cap X_0$, so \ref{space2} applies.

\begin{itemize}
\item[{\bf Step 2.}] Consider the exceptional cover $\widehat S$ of $G_2(3)$.
\end{itemize}
By \ref{pcentral} in $K$, $T$ is Sylow in $\C_S(v)$ for some odd-order element $v$. Then, its odd lift centralizes lifted $2$-subgroups. Thus, $v\in\C_S(z)=(\mathrm{SL}_2(3)\circ\mathrm{SL}_2(3)).2$. If $v=1$, $T$ is Sylow in $\C_S(z)$ with dihedral images of order $8$ and independent special groups $C_2^2$. Apply \ref{space2}. Otherwise some coordinate $v_i$ of the lift satisfies $|v_i|=|\C_{\mathrm{PGL}_2(3)}(v_i)|=3$ in $\mathrm{PGL}_2(3)=S_4$. Then, $T$ projects trivially, lying in the other $\mathrm{SL}_2(3)$. Since $T$ is nonabelian, $T\simeq Q_8$, so $|P:T|\le2$ permits \ref{rank}.

\begin{itemize}
\item[{\bf Step 3.}] We reduce orthogonal components of $\mathbf X$ to spin groups.
\end{itemize}
Then, $\mathbf J=[\mathbf X,\mathbf X]$ is simply connected, of type $B_4$ in $F_4$ or derived type $D_5$ in a Levi of simply connected $E_6$. In the latter case $\Z(\mathbf X)$ is connected since the index divides $3$ and $4$ by both centers. By \ref{orthmodel} and \cite[Lemma~3.3]{KM}, $T$ is Sylow in a rational Levi $M$ of $X$. Thus, $R=T\cap\mathbf J^F$ is Sylow by normal intersection in $M\cap\mathbf J^F$. This Levi is nontoral since otherwise $T$ is abelian. Apply \ref{spin-projection} to projected $P$ for $N=9,10$.
\end{proof}

\subsectionanchor{sevene}
Suppose that $\mathbf Y$ is simply connected of type $E_7$ with Frobenius $F$ over $\mathbb F_q$ for $q$ odd. Put $Z=\Z(\mathbf Y)=\langle c\rangle$ of order $2$ and $Y=\mathbf Y^F$ with $S=Y/Z$ and $I=(\mathbf Y/Z)^F$. Then, $|I:S|=2$. The \emph{full lift} of $Q\le I$ is its preimage in $\mathbf Y$ over $\overline{\mathbb F}_q$, of order $2|Q|$ even without rational lifts.

\begin{prop}\label{eseven}
Let $X=S$ or $I$, let $Q$ be a defect group of a $2$-block
of $X$, and let $V$ be its full lift. Suppose that $V$ is
nonabelian.
\par\noindent{\rm (1)}~If $X=I$, $Q$ is nonabelian.
\par\noindent{\rm (2)}~If $Q$ is nonabelian and $Q\normal P\le\Aut(S)$
with $P$ a $2$-group and $P/Q$ cyclic, $\mh(P)=1$
provided $P=Q$ when $q$ is nonsquare.
\end{prop}
\begin{proof}
In (1) suppose that $Q$ is abelian and set $P=Q$. Inner-diagonal and field lifts of $P$ stabilize $V$ and $\Z(V)$ independently modulo $Z$ of powers of $F$. Choose a $P$-fixed involution $z=xZ$ in $\Z(V)/Z$ if nontrivial, otherwise in $\Z(Q)$. If $\Z(V)=Z$ and $Q$ is abelian, take $z\in Q\cap S$, possible since $V$ is nonabelian and $|I:S|=2$. Then, $V'\le Z$ implies that $V^2\le\Z(V)=Z$, so $Q$ is elementary abelian.

By Steinberg $\mathbf H=\C_{\mathbf Y}(x)$ is connected and $F$-stable since $F(x)\in xZ$. Thus, $\overline{\mathbf H}=\mathbf H/Z=\C_{\mathbf Y/Z}^\circ(z)$ since lifts centralizing $z$ conjugate $x$ into $xZ$. Put $V_0=\C_V(x)$ and $Q_0=V_0/Z=Q\cap\overline{\mathbf H}^F$. Then, $Q_0\normal P$ and $|Q:Q_0|\le2$ with $Q_0=Q$ precisely if $\Z(V)>Z$. By \cite[Proposition~1.2]{LLS} and \cite[Table~1]{PW} the triples $(\operatorname{type}(\mathbf H),|x|,|\C(z):\C^\circ(z)|)$ are $(A_1D_6,2,1)$, $(A_7,4,2)$ or $(E_6T_1,4,2)$.

As in \ref{rest3}, $Q$ is a defect group in $\C_X(z)$, so $Q_0$ is one in $X\cap\overline{\mathbf H}^F$, equal to $\mathbf H^F/Z$ if $X=S$ since rational lifts centralize $x$. Set $(\mathbf B,U)=(\mathbf H,V_0)$ for $X=S$ and $(\mathbf B,U)=(\overline{\mathbf H},Q_0)$ for $X=I$. Then, $U$ is a defect group in $\mathbf B^F$.

Given a simply connected component cover $\mathbf J$, the image of $J=\mathbf J^F$ is normal since conjugation lifts through $J$ compatibly with $F$. Intersect $U$ and lift to defect in $J$ through the central $2$-kernel, trivial in $E_6$. Types distinguish components, so $P$ acts by \ref{smalltwo} on each adjoint factor $J_{\rm ad}$, normalizing and containing the projected defect $Q_J$. Degree $2$ suffices by inflation and contradicts abelian $P$ in (1).

\begin{itemize}
\item[{\bf Step 1.}] Suppose that $\mathbf H$ is of type $E_6T_1$.
\end{itemize}
Centralizing the torus determines a Levi $\mathbf L$ of semisimple rank $6$ containing $E_6$, so $\mathbf L=\mathbf H$. Its derived group $\mathbf H'$ is simply connected. Both $\Z(\mathbf Y)$ and $\Z(\mathbf H')$ surject onto $\Z(\mathbf H)/\Z^\circ(\mathbf H)$, trivial by coprimeness. Thus, $Z$ lies in the torus with $Z\cap\mathbf H'=1$. The kernel is of order dividing $3$, so Lang yields odd index for $\mathbf B$. Hence, $U$ is $U\cap J$ times the central torus $2$-part. Apply \ref{smalltwo} for nonabelian projection of $U\cap J$ since normalization suffices. Otherwise $V_0$ is abelian by odd center of $J$ and torus lifting.

\begin{itemize}
\item[{\bf Step 2.}] Consider components supporting $U$.
\end{itemize}
Moreover, in the remaining types $\Z(\mathbf B)$ is a $2$-group. As in \ref{lev2}, $U$ is Sylow in a rational Levi $\mathbf M^F$ by \cite[Lemma~3.3]{KM}, \cite[Theorem~9.12]{CE}, \cite[Theorem~7.7]{BDR}. Roots of $\mathbf M$ determine the preimage Levi in $\mathbf J$ with Sylow defect by intersection. If $\mathbf M$ is toral it lifts torally, so $V_0$ is abelian. In $A_7$ a nontoral Levi in $\mathrm{SL}_8^\eta(q)$ yields nonabelian image \ref{D8actual}. An exception in $\SL_8^\eta(q)$ requires $8=2d_i$ with $d_i$ odd. Then, apply \ref{twolin} there. In nontoral $D_6$ apply \ref{spin-projection} at $N=12$.

\begin{itemize}
\item[{\bf Step 3.}] We examine the common involution in $A_1D_6$.
\end{itemize}
Then, $Q=Q_0$. The coroot lattice of $A_1D_6$ is of index $2$ in that of $E_7$ by determinants $2\cdot4$ and $2$. Both enter since nonzero weight classes $\lambda_i$ are of squared lengths $1/2$ and $1,3/2,3/2$ modulo $2\mathbb Z$ in the lattice. The root involution $u$ equals a spin involution outside $Z$ since a root takes value $-1$ on $u$. Hence, $\Z(\mathbf H)$ is the projected spin center $C$ of order $4$, and $u$ generates $\Z(\overline{\mathbf H})$.

Thus, projection to adjoint $A_1$ admits connected kernel for either $\mathbf B$ and to adjoint $D_6$ for $\overline{\mathbf H}$. Denote the kernel by $N$. On $\mathbf M$ the kernel $\mathbf M\cap N$ is Levi in $N$, so $\mathbf M\cap N$ is connected. Lang yields surjectivity on $F$-fixed points. If $A_1$ survives, $Q$ projects onto a Sylow subgroup of $\mathrm{PGL}_2(q)$ and \ref{space2}(i) applies.

Otherwise only the exceptional $D_6$ plane with $d_i=3$ remains for nontoral $\mathbf M$. Since $q$ is nonsquare, $P=Q$. Frobenius cycles three algebraic $A_1$ components of $\mathbf M$, inducing adjoint projection onto $\mathrm{PGL}_2(q^3)$ also in unitary type. The product $\SL_2^3$ induces the special Sylow image in $\PSL_2(q^3)$. If $X=I$, projection to the adjoint $D_6$ Levi admits connected kernel $N$. Its image contains the projection of $\mathrm{GL}_2^{\eta_i}(q^3)$ without spinor restriction. Thus, $Q$ induces Sylow action in $\mathrm{PGL}_2(q^3)$.

If $X=S$ only the special four group $C_2^2$ remains abelian. A Sylow subgroup of $\mathrm{SL}_2(q^3)$ maps onto $C_2^2$ in $V$ after projection and conjugation in $\mathbf M^F$. The plane kernel in $V$ is central since three components exhaust $\mathbf M'$. Thus, $Q/\Z(Q)$ is a quotient of $C_2^2$, so nonabelian $Q$ contains an abelian subgroup of index $2$.

\begin{itemize}
\item[{\bf Step 4.}] We exclude disconnected centralizers with $V_0$ abelian.
\end{itemize}
Only abelian $V_0$ remains, so $|V:V_0|=2$ with $\Z(V)=Z$ and $x^2=c$. Conjugation $\alpha$ on $V_0$ by $y\in V\setminus V_0$ satisfies $\alpha^2=1$ and $\C_{V_0}(\alpha)=Z$. Additively $(1+\alpha)V_0\le Z\le2V_0$, so $(1-\alpha)V_0\le2V_0$ with $|V_0:(1-\alpha)V_0|=2$. Thus, $V_0$ is cyclic with $d(Q)\le2$ and $d(P)\le3$. If $Q$ is nonabelian apply \ref{rank}.

If $X=I$ and $Q$ is abelian, $Q$ is elementary abelian and $x$ rational by choice of $z$. Thus, $Q_0=V_0/Z$ is cyclic of order $2$. In $E_6T_1$ the connected central torus contains $x$ of order $4$. Hence, the isogenous image $\overline{\mathbf T}$ shares its rational order with central $2$-part in $Q_0$, impossible. In $A_7$ the Levi is a maximal torus $\mathbf T$. Determinants $8$ and $2$ imply covering kernel $C_2$, so $\Z(\mathbf H)\simeq C_4$ and $4\mid q-\eta$ by rationality of $x$. The torus in $\overline{\mathbf H}$ is isogenous to its counterpart in $\mathrm{SL}_8^\eta(q)$. If $8=\sum_{i=1}^t d_i$ the valuation is
$\sum_i v_2(q^{d_i}-\eta^{d_i})-v_2(q-\eta)=(t-1)v_2(q-\eta)+\sum_i v_2(d_i)\ge2$,
equal to three for $t=1$. Again $|Q_0|\ge4$.
\end{proof}

\begin{prop}\label{big2}
If $B$ violates \textup{(L)} minimally at $p=2$ in odd characteristic, $S$ is neither of type $E_7$ nor of type $E_8$.
\end{prop}
\begin{proof}
In $E_7$ put $X=(G/\Z(G))\cap I$ with $Q=P\cap X$ as in Section~\ref{sevene}. The multiplier makes $\Z(G)$ a $2$-group, so central passage through $\Z(G)$ and intersection yield defect $Q$ in $X$ containing nonabelian $T$. Since $P/Q$ embeds in field automorphisms of $S$, trivial at $2$ for nonsquare $q$, apply \ref{eseven}.

In $E_8$ the field conditions hold on $P/T$. As in \ref{smalltwo} choose an involution $z\in T'\cap\Z(P)$. Then, $T$ is a defect group in $\C_S(z)$ of connected type $D_8$ or $A_1E_7$ \cite[Proposition~1.2]{LLS}, \cite[Table~1]{PW}. In $D_8$ apply \ref{eseven} and \ref{spin-projection} at $N=16$ since a torus implies abelian $T$.

In $A_1E_7$ the coroot index is $2$ by determinant $4$ and unimodularity. Both occur since classes $\lambda_i$ are of squared lengths $1/2,3/2$ modulo $2\mathbb Z$. Lang yields rational index $2$. Both diagonal actions share one discrepancy $c$ under $F$. Then, apply \ref{twojoin}. Some full lift of $Q_i$ is nonabelian since otherwise lifts of $T$ centralize each other coordinatewise. If $\widehat Q_1$ is nonabelian, \ref{lev2} excludes tori, so $Q_1$ is Sylow in $\mathrm{PGL}_2(q)$ and \ref{space2}(i) applies. Otherwise \ref{eseven}(1) makes $Q_2$ nonabelian. Apply (2) since the image of $P$ modulo $Q_2$ is a quotient of $P/T$.
\end{proof}

\subsection{The upper bound at two}\label{u2}
Suppose that $B$ violates (U) minimally at $p=2$. By Theorem~\ref{thm:reduction}, $R=D\cap K$ is nonabelian and $P=G/K\le\Out(S)$ abelian for $S=K/\Z(K)$. The central character on $\Z(G)$ is faithful. Moreover, by \cite[Theorems~2, 4.2 and \S3]{MSF} $P\ne1$ and $S$ is of Lie type in characteristic $\ell$.

\begin{lemma}\label{parity}
In {\rm Theorem~\ref{thm:reduction}} at $p=2$ let $K\le H\normal G$ with $G/H$ cyclic. Put $T=D\cap H$. Then, $\bar T=T/\Z(G)_2$ is neither dihedral nor semidihedral. Moreover, $\bar T$ is not generalized quaternion.
\end{lemma}
\begin{proof}
Otherwise $|\bar T|=2^d\ge8$. Since $\bar T$ contains an abelian subgroup of index $2$ and $|\Lin(\bar T)|=4$, exactly $2^{d-2}-1$ irreducibles are of degree $2$. One is fixed by $D/T$, so inflates to $T$ and extends to $D$ by cyclicity, excluding (L). In (U), $T=\bar T$ is the defect of invariant $b_H$ below $B$ on $H$ since $G=HD$. By \cite[Theorem~8.1]{Sa} the number of $\eta\in\Irr(b_H)$ of height $1$ is $2^{d-2}-1$ except for $3$ when $b_H$ is nonnilpotent with defect $Q_8$. Thus, some invariant $\eta$ extends to $G$ in the unique covering block $B$ with height $1$ by \eqref{RR-cl}.
\end{proof}

\begin{lemma}\label{odd-mult}
The exceptional $2'$-part of $\ker(K\to S)$ equals $1$.
\end{lemma}
\begin{proof}
By \cite[Table~6.1.3, Theorem~6.3.1]{GLS}, \cite[pp.~28--31]{Idem} exclude $\PSL_2(9)$ by \cite[Section~3]{MSF}, leaving $|\Z(K)|=3$. The outer involution for $G_2(3)$ inverts $\Z(K)$ since $3.G_2(3).2$ is centerless \cite{GAP}. In $\mathrm{PSU}_4(3)$, \ref{twolin} requires a reflection in $D_8$ with eigenvalues $1,-1$ on $\mathbb F_3^2$ since scalars centralize rotations. Each reflection $\sigma$ fixes one quotient line $L$ pointwise up to conjugacy. This determines $G$ since perfectness embeds $\Aut(K)$ in $\Aut(S)$. Sections inducing identical actions on $K$ differ by a central cocycle $\alpha$, removable by $H^2(P,\Z(K))=0$.

In $3_1.U_4(3).2_2$ and $3_2.U_4(3).2_3$ \cite{AT,GAP}, \texttt{exceptional2.g} records $(92,7),(65,5)$ classes and blocks. Then, in $b$ subtract from each $v_2(\chi(1))$ the minimum $\min_{\chi\in\Irr(b)}v_2(\chi(1))$. Thus, each group admits $3$ blocks with positive heights, with $4$ characters of height $1$ per block in $3_1.U_4(3).2_2$ and $6$ in $3_2.U_4(3).2_3$. Minimality yields positive height below $B$ since $R$ is nonabelian, so height $1$ in $B$ by \eqref{RR-cl}.
\end{proof}

\subsectionanchor{uA}
In type $A$ take $J=\SL_m^\epsilon(q)$ and $\tJ=\GL_m^\epsilon(q)$ with $K=J/W$ and $\Z(J)_2\le W\le\Z(J)$. Lift the block below $B$ to $b_J$ by central $2$-passage and the trivial $W_{2'}$-summand. Thus, heights and defect image $R$ remain unchanged. Let $L$ be the determinant preimage of $(C_{q-\epsilon})_2$. Take $E$ Sylow at $2$ among field and graph maps. In $ {}^2A$, $E$ is cyclic since inverse transpose $\gamma$ is a power of $F_p$.

\begin{lemma}\label{linear-lift}
Assume that $L$ and $E$ are as above.
\par\noindent{\rm (i)}~$m\ge3$ and up to conjugacy $P$ lies in $\Delta_2\rtimes E$ for the diagonal $2$-group $\Delta_2$.
\par\noindent{\rm (ii)}~Let $E_0$ be the image of $P$ in $E$ and $L_P$ the preimage of $P$ in $L\rtimes E$. Then, $G\simeq L_P/(\Z(\tJ)_2W)$.
\end{lemma}
\begin{proof}
If $m=2$ take $H$ inducing the inner-diagonal part. Then, $G/H$ is cyclic and $D\cap H\ge R$ is nonabelian dihedral in $\mathrm{PGL}_2(q)$ by \ref{space2}(i), contrary to \ref{parity}. Conjugation into $\Delta_2\rtimes E$ \cite{GLS} fixes $W$ since $\Z(J)$ is cyclic. The kernels from $L\rtimes E$ to $\Aut(S)$ and $\Out(S)$ are $\Z(\tJ)_2\Z(J)_{2'}$ and $J\Z(\tJ)_2$ respectively. Thus, (ii) induces the action on $K$. Apply the section argument of \ref{odd-mult}.
\end{proof}

Under $\tJ^*\simeq\tJ$ let $s$ be semisimple with $k$ eigenvalue orbits of lengths $d_i$ and multiplicities $m_i$ under $x\mapsto x^{\epsilon q}$. Then, $\tM=\C_{\tJ}(s)=\prod_i\GL_{m_i}^{\epsilon^{d_i}}(q^{d_i})$. By \cite[\S8.1, Proposition~8.5]{CS} the actions on $s$ permute partitions $\lambda_i$ of sizes $m_i$ modulo inner actions. Determinant twists scale $s$. Moreover, $\det(s)$ determines the character of $\Z(\tJ)$, trivial on $\Z(\tJ)_2$ for odd determinant order.

\begin{lemma}\label{fixed-general}
Some $E_0$-stable block $\tb$ of $\tJ$ covers $b_J$. Let $s$ denote the dual odd element.
\par\noindent{\rm (i)}~Then, $\Irr(\tb)=\mathcal E_2(\tJ,s)$ with defect $\tP\in\Syl_2(\tM)$ and some $m_i\ge2$.
\par\noindent{\rm (ii)}~If $\tc\in\Irr(\tb)$ restricts to $2^fu$ constituents on $J$ with $u$ odd, each is of height $h_{\tb}(\tc)-f$.
\end{lemma}
\begin{proof}
Each block in $\mathcal E_2(\tJ,s)$ meets $\mathcal E(\tJ,s)$ by \cite[Theorem~9.12]{CE}. The series $\mathcal E(\tJ,s)$ lies in $\tb$ by \cite[Lemma~3.3]{KM}. Thus, by \ref{lev2}, $\tP$ maps onto the full determinant $2$-part. Its intersection with $J$ maps onto nonabelian $R$, as in (i). Since $\tJ/J$ is cyclic, multiplicities are $1$. By reciprocity $[\tc_J,\tc_J]$ counts determinant twists fixing $\tc$. Dividing degrees establishes (ii).

No scalar $z$ with $2\mid |z|$ stabilizes the class of $s$, so the restriction length on $\mathcal E(\tJ,s)$ is odd. Thus, $L$ fixes $b_J$ and $L_P$-invariance implies $E_0$-invariance. Blocks form one orbit under $\Irr(\tJ/L)$ acting by twists from $\tJ/L$. Indeed, orbit sums are supported on $L$ and equal the conjugacy sum of $e_{b_L}$ for the unique covering block on $L$ above $b_J$. Odd orbit size yields an $E_0$-fixed choice.
\end{proof}

\begin{lemma}\label{A-hook}
Let $Q$ be an odd prime power and $\eta=\pm1$. If $l\geq4$, some unipotent $\chi\in\Irr(\GL_l^\eta(Q))$ satisfies $\chi(1)_2=2$.
\end{lemma}
\begin{proof}
Write $l=2h+e$ with $e=0,1$. Take a $2$-core of size $e$ and $2$-quotient $(\alpha,\beta)$ of size $h$. Hence, the unipotent hook formula yields $v_2(\binom h{|\alpha|}f^\alpha f^\beta)$ with $f^\lambda$ the symmetric group degree. Indeed, the $h$ even hooks are of lengths $2a$ for quotient hooks of length $a$ by the $2$-runner abacus. In $v_2(Q^j-\eta^j)$ the odd constant $v_2(Q-\eta)$ and even constant $v_2(Q^2-1)$ cancel, leaving $v_2(j/2)$ at even indices.

If $h=2,3$ take $((1),(1))$ and $((2,1),\varnothing)$ respectively. Otherwise choose the largest $2$-power $c$ with $c\le h$. Take $\alpha=(c/2,c/2)$ and $\beta$ the row of size $h-c$. Then, $\binom hc$ is odd and $f^\alpha=\binom c{c/2}/(c/2+1)$ satisfies $v_2(f^\alpha)=1$.
\end{proof}

\begin{lemma}\label{A-ext}
Suppose that $\tc\in\Irr(\tb)$ is trivial on $\Z(\tJ)_2$ with oddly many constituents on $J$. If distinct $E_0$-translates restrict disjointly, some $\chi\in\Irr(B)$ satisfies $h_B(\chi)=h_{\tb}(\tc)+\log_2|E_0:(E_0)_{\tc}|$.
\end{lemma}
\begin{proof}
Put $E_1=(E_0)_{\tc}$. Equidistribution leaves oddly many constituents in $b_J$, so choose one $\theta$ fixed by $E_1$. Its odd orbit implies $L$-invariance, so inertia equals $L_P\cap(L\rtimes E_1)$ by disjointness. Then, $W\le\ker\theta$ by the scalar condition and $b_J$.

Extend to $J\rtimes E_1$ by cyclicity for $ {}^2A$. In split type $A$ the transversal \cite[Proposition~2.19(b)]{SpD} contains an $E_1$-fixed extendible conjugate $\theta_0$. Moreover, transport determinants form an $E_1$-stable coset modulo $\det(\tJ_{\theta_0})$. Since $\det(\tJ_{\theta_0})$ contains the Sylow $2$-subgroup, this coset contains oddly many $2'$-elements $z$. Choose such an $E_1$-fixed $z$. Then, $\operatorname{diag}(z,1,\ldots,1)$ transports the extension.

Multiplicity $1$ yields a unique $E_1$-invariant extension under $\tc$ on $L$. Intertwining follows since intertwiners on $J$ differ by scalars. Restrict to $I$, descend by \ref{linear-lift}(ii) and induce to $G$. Thus, \ref{fixed-general}(ii) and \eqref{RR-cl} determine $h_B(\chi)$.
\end{proof}

\needspace{6\baselineskip}
\begin{prop}\label{UtwoA}
If $B$ fails \textup{(U)} minimally at $p=2$, $S$ is not of type $A$ and $K$ admits no exceptional $2'$-multiplier.
\end{prop}
\begin{proof}
By Lemma~\ref{odd-mult}, $K$ admits no exceptional $2'$-multiplier. Suppose that $S$ is of type $A$, so that $m\ge3$ by Lemma~\ref{linear-lift}(i). Choose an $E_0$-stable block $\tb$ covering $b_J$ and let $s$ be its dual element of odd order, as in Lemma~\ref{fixed-general}. By part~(i), at least one eigenvalue orbit of $s$ has multiplicity $m_i\ge2$. To obtain a contradiction, it suffices to construct a character of height $1$ in $B$.

\begin{itemize}
\item[{\bf Step 1.}] Suppose that $k=1$ and $m_1=2$.
\end{itemize}
The quadratic determinant twist can then fix a semisimple character $\tc$ of height $1$. In that event $\tc|_J$ has even length, so Lemma~\ref{A-ext} does not apply directly.
Put $m=2d$ with $d=d_1>1$ and $Q=q^d$ with $\eta=\epsilon^d$. Necessarily $Q\equiv\pm1\bmod8$ since otherwise $d$ is odd. Then, the norm on $\mathbb F_Q^\times$ would be bijective on $2$-parts with ambient involution $-1$ in $\tP\cap J=Q_8$, making $R$ abelian. Moreover, $E_0$ is cyclic. Otherwise in split type $E_0$ contains inversion and the $\sqrt q$-power. Inversion moves the odd orbit $\Omega$ and centralizes the $q$-cycle, so $d$ is even. Yet the $q$-cycle admits a square root on $\Omega$, impossible.

Let $L^+$ denote the square determinant subgroup of $L$ and put $L_0=L_P\cap L$. Then, given $|\zeta|=8$ and $\iota=\zeta^2$ take semisimple characters $\tc_u$ at $st_u$ with eigenvalues $u,u^{-1}$ for $t_u$ and $u=\zeta,\iota$. The $\eta Q$-stable pairs are of determinant $1$, with centralizer order $(Q-\eta)^2$ in $\tM$ if $4\mid Q-\eta$ and $Q^2-1$ otherwise. Thus, both are trivial on $\Z(\tJ)_2$ and of height $1$. Odd powers stabilize the $\iota$ pair and stabilize or negate the $\zeta$ pair uniformly on translates. Hence, only $\tc_\iota$ admits the quadratic twist. Order-$4$ twists change the $2$-parts to $\{1,-1\}$.

If $L_0\le L^+$ choose $\tc_\zeta$, stable modulo twists trivial on $L_0$. Choose an $E_0$-fixed constituent $\theta$ in $b_J$ as in \ref{A-ext}. Otherwise $\tc_\iota$ restricts with length $2u$ for odd $u$ and stabilizer $L^+$ in $L$, so height $0$ on $J$. Among the odd number of $L$-pairs in $b_J$ choose an $E_0$-stable pair. It forms one $L_P$-orbit since $L_0$ swaps its members. Take either as $\theta$. Given inertia $I$ in $L_P$, multiplicity $1$ and twists yield a unique $I$-invariant extension under $\tc_u$ on $I\cap L=L_0\cap L^+$. Then, extend over the cyclic quotient $I/(I\cap L)$, descend and induce by \ref{A-ext} to height $1+0$ or $0+1$.

\begin{itemize}
\item[{\bf Step 2.}] Assume now that $k>1$ or $m_1\ge3$.
\end{itemize}
Let $C$ denote the scalar stabilizer of $s^{\tJ^*}$, the class of $s$ on $\mathcal I=\{i:m_i\ge2\}$. If $E_0$ moves a $C$-orbit $\Omega$, choose $M$ maximal in $E_0$ containing its stabilizer. On $\mathcal I/C$ assign Steinberg to one of two $M$-orbits in $\Omega^{E_0}$ and trivial labels elsewhere. Thus, $\tc$ of height $0$ lies in an orbit of length $2$. Restrictions differ since a relating twist $\nu$ belongs to $C$ and stabilizes support. Apply \ref{A-ext} to $\tc$.

Otherwise take an odd $C$-orbit with $m_i\ge2$. Hence, some $i$ is $E_0$-fixed. If $m_i\ge4$ apply \ref{A-hook} with trivial labels elsewhere. If $m_i=2,3$ repeat the $\iota$ construction at $i$ with $Q=q^{d_i}$ and $\eta=\epsilon^{d_i}$, taking $1$ elsewhere. Centralizer order gains a factor $(Q-\eta)^{m_i-2}$, still yielding index of $2$-part $2$. No quadratic twist fixes $\tc$ since $1$ occurs but $-1$ does not among the $2$-parts, by $k>1$ when $m_i=2$. Both yield invariant characters of height $1$ by Jordan degrees and satisfy \ref{A-ext}.
\end{proof}

\subsectionanchor{proper2}
In $B,C,D,{}^2D,{}^3D_4,G_2,F_4,E_7,E_8$ adopt Section~\ref{proj2} for $S$. Thus, by \ref{UtwoA} and multipliers of $S$, $K=S$ and $G\le\Aut(K)$. Given simply connected $\bJ_0$ put $\bZ_0=\Z(\bJ_0)$ with $\bA=\bJ_0/\bZ_0$ and $A=\bA^F$, the inner-diagonal group. Thus, $K$ is the image of $\bJ_0^F$. Set $H=G\cap A$ and $\Delta=H/K\le A/K\simeq\bZ_0/(F-1)\bZ_0$ by Lang. Then, $\bZ_0$ is a $2$-group.

\begin{lemma}\label{levi-action}
Some central quotient $\bJ$ of $\bJ_0$ satisfies $H=J/\Z(\bJ)^F$ with $J=\bJ^F$. Moreover, conjugation on $H$ by each $g\in G$ lifts to a bijective morphism $\sigma$ of $\bJ$ with $\sigma F=F\sigma$.
\end{lemma}
\begin{proof}
In split $D_4$ choose a node $i$ fixed by the diagram $2$-group in $\mathfrak S_3$. If $\Delta=1,A/K$ take $C=1,\bZ_0$ respectively. Otherwise only type $D$ with $|A:K|=4$ occurs, so $F$ fixes $\bZ_0$. Thus, $C=\Delta$ is graph- and field-stable under $G$ by normality of $H$. Then, $\bJ=\bJ_0/C$ works since $C/(F-1)C$ maps onto $\Delta$. By \cite[\S2.5]{GLS} lift graph and field automorphisms $\sigma$ from $S$ to $J$ and compose them with $\operatorname{Int}(g)$ for lifts $g$ with central Frobenius discrepancy.
\end{proof}

Put $Z=\Z(\bJ)^F$ and lift the block $b$ of $H$ below $B$ to $b_J$. Its dual element $s$ of odd order admits connected centralizer $\C(s)$ by Steinberg since its lift through $Z_0$ of $2$-power order is uniquely odd. In $A,B,C,D$ without triality $\C(s)$ is Levi \cite[proof of Lemma~3.3]{KM}. If $\C(s)=\bJ^*$, $s=1$ by the center order, so $B$ is principal by \cite[Lemma~3.3]{KM}, \cite[Theorem~9.12]{CE} since $b$ uniquely covers the principal block of $K$. Exclude principal $B$ by \cite[Theorem~3.5]{MMR} since $G>K$ and $\OO^{2'}(G)=G$ by simplicity of $K$ and $G=KD$.

\begin{lemma}\label{stronger2}
Let $T$ be a defect group of $b$ in $H$. If
$T\normal U\le G$ with $U$ a $2$-group, $U/T$ cyclic,
and $U=T$ when $G=H$, $\mh(U)=1$.
Moreover, in types $D,{}^2D$ one may drop both hypotheses on $U/T$.
\end{lemma}
\begin{proof}
The normal subgroup $T\cap K$ of $U$ is conjugate to $R$, a nonabelian defect group on $K$. In classical types apply \ref{twosp} and \ref{twoorth} with $T\cap K$ and $U$. Indeed, normalizing $T\cap K$ suffices except on the plane $W$ without compensation in type $B$ and the symplectic plane in $C$. Both require that $q$ be nonsquare, so $G=H$ and $U=T$. Thus, $U>T\cap K$ implies a nonsquare multiplier in type $C$ or special orthogonal defect in type $B$. Neither qualification occurs in type $D$.

Apply the proof of \ref{smalltwo} in $G_2,{}^3D_4,F_4$ and \ref{eseven} to $T$ in $E_7$. Similarly, apply the proof of \ref{big2} with $T,U$ in $E_8$. In both $E$ types $G/H$ embeds in field automorphisms, so nonsquare $q$ implies that $U=T$.
\end{proof}

Call $s$ isolated if $\C^\circ(s)$ lies in no proper Levi $\mathbf L^*$. Otherwise take the minimal Levi $\bM^*=\C_{\bJ^*}(\Z^\circ(\C_{\bJ^*}(s)))$ and its dual $\bM$ with $M=\bM^F$ and $\bar M=M/Z$.

\begin{prop}\label{cycfull}
If $G/H$ is cyclic, $s$ is isolated.
\end{prop}
\begin{proof}
In $G_2$ in characteristic $3$ tori imply abelian defect \cite[Theorem~7.7]{BDR}. Otherwise $\bM^*$ selects one length of roots $\alpha$. Hence, exchanging lengths moves $s$ to another class. Thus, \ref{levi-action} yields lifts $\sigma$ for \ref{cyclic-Levi}. Then, $Y=\bar M\langle g\rangle$ is proper since $K$ is perfect and $|K|_\ell>|\bar M|_\ell$ by positive root counts for $\ell\mid q$ prime. The block over $c$ is of defect $U$ with $T=U\cap\bar M$ a defect group of $b$. Moreover, $U/T$ is cyclic with $U=T$ if $G=H$. By \ref{stronger2}, $\mh(U)=1$. Thus, minimality yields height $1$ there and in $B$ by \ref{cyclic-Levi}(iii).
\end{proof}

\subsectionanchor{splitort}
Only split $D_l$ allows noncyclic $G/H$. Indeed, in $ {}^2D_l$ the graph involution $\gamma$ is a field power. Triality $\tau$ is of order $3$ and graph-field operations in $G_2$ in characteristic $3$ form a cyclic group.

\begin{prop}\label{Dsplit}
In split $D_l$ the quotient $G/H$ is cyclic.
\end{prop}
\begin{proof}
Suppose that $G/H$ is noncyclic. Its image in the group of field and graph automorphisms is $\langle F_0\rangle\times\langle\gamma\rangle$, where $F_0$ has order $r$ and $\gamma$ is a graph involution. Choose the node as in Lemma~\ref{levi-action} and write $q=q_0^r$, where $F_0$ is the split $q_0$-Frobenius.

Take $\bJ=\bJ_0$, $J=\bJ^F$ and $K=J/Z$. Let $b$ be the block of $K$ covered by $B$ and $b_J$ its lift to $J$. Since $B$ is nonprincipal, the dual element $s\in\bA$ of $b_J$ has a proper connected Levi centralizer $\bM^*$. The rational class of $s$ is stable under both $F_0$ and $\gamma$ since $b_J$ and $\mathcal E_2(J,s)$ are diagonal-invariant.

\begin{itemize}
\item[{\bf Step 1.}] We choose a representative of the class of $s$ over $\mathbb F_{q_0}$.
\end{itemize}
By Lang's theorem, we may take the odd-order lift $\hat s$ of $s$ in the split dual $\SO$ over $\mathbb F_{q_0}$. Its centralizer is $\GL$ on reciprocal pairs and $\SO$ on the $1$-space. Connectedness leaves the class over $\mathbb F_q$ unchanged. Graph invariance requires a nonzero $1$-space $V_0$ since otherwise $\C_{\mathrm O}(s)\le\SO$. The even nondegenerate $V_0$ represents each nonzero value over $\mathbb F_{q_0}$. By Witt place the reflection line $L$ of the last hyperbolic swap in $V_0$. Then, correct $\det$ by perpendicular reflection in $V_0$. Thus, $\gamma$ acts on spin with $\gamma F_0=F_0\gamma$.

The spin preimage $\bM$ above that Levi is dual to $\bM^*$. Indeed, on the orthogonal lattices $\mathbb Z^l$ roots and coroots are $\pm e_i\pm e_j$. Cycle paired bases by $F_0$ exchanging negative cycles. On the $1$-space take a rational torus $\mathbf T_0$ with a plane through $L$. Thus, identical signed permutations on $\mathbb Z^l$ act on both lattices. Hence, $F_0,\gamma$ fix $e_s^M$ by permuting scalar labels $\lambda_i$ or changing a coordinate of twist $1$. Order one eigenvalue per nontrivial pair $\{\lambda,\lambda^{-1}\}$. Thus, the partial sums determine a $\gamma$-stable parabolic.

\begin{itemize}
\item[{\bf Step 2.}] We construct a subgroup $Y<G$ and a $Y$-equivariant bimodule $V$.
\end{itemize}
Let $c$ on $\bar M=M/Z$ correspond to $b$ by \cite{BDR} and central passage. Then, embed $\bJ$ regularly via the pinned torus $\mathbf T$ over $\Z(\bJ)$, extending $F_0,\gamma$. Hence, the image $L$ of $(\bM\Z(\btJ))^F$ on $K$ satisfies $LK=A$ by Lang. Moreover, $L\cap K=\bar M$ since the scalar kernel $C$ lies in the enlarged Levi $\widetilde{\mathbf M}$. Thus, $Y=G\cap(L\rtimes\langle F_0,\gamma\rangle)$ satisfies $G=KY$ and $K\cap Y=\bar M$ by independence modulo $A$, with $Y<G$ as in \ref{cycfull}.

On $\bJ^r$ apply componentwise $F_0$ followed by cyclic left shift $\tau$ \cite[Sections~5.2--5.3]{Ru}. Projection onto coordinate $1$ matches fixed points with $J$ and $\tau$ with $F_0^{-1}$, also for $\bM$ and the embedding. Moreover, the product $\mathbf P^r$ admits actions of $\tau,\gamma$ on the Deligne--Lusztig variety $X$ of orders dividing $r,2$ with $\tau\gamma=\gamma\tau$. Conjugations by $\widetilde{\mathbf M}^F$ normalize the radical $\mathbf U$ and satisfy both semidirect relations. Scalars $z$ act trivially and $m\in M$ acts by $v\mapsto mvm^{-1}$.

Then, take cohomology in degree $\dim X$ with stable right idempotent $e_s^M$. The product of $F_0$-translates yields the Levi bimodule $V_0$ by \cite[Proposition~5.3, Corollary~5.5]{Ru}. The constant product $\mathbf P^r$ yields $V_0$ by \cite[Proposition~5.7]{Ru} since $\C(s)\le\bM^*$ coordinatewise. Select matched tensors of multiplicity $1$ in $b_J$ trivial on $Z$ \cite{BDR}. Equal central actions select exactly $c$ on the right. Thus, the $Y$-equivariant $(K,\bar M)$-bimodule $V$ makes $c$ invariant.

\begin{itemize}
\item[{\bf Step 3.}] We construct a character of $B$ of height $1$.
\end{itemize}
Given defect $U$ over $c$ in $Y$, $U\cap\bar M$ is a defect of $b$ by \cite[Theorem~7.7]{BDR}. Thus, $\mh(U)=1$ by \ref{stronger2}. By minimality take $W$ of height $1$ there. On $V\otimes_{\bar M}W$ the $K$-action on $V$ and diagonal $Y$-action agree on $\bar M$, determining a $G$-module $V_W$. Equivalence induces a $Y$-equivariant isomorphism $\End_K(V_W)\simeq\End_{\bar M}(W)$, so $\End_G(V_W)$ consists of scalars. By semisimplicity $V_W$ is simple and lies in $B$ by unique covering. Matching heights on $\bar M$ multiplies the $2$-part of the degree by $|K:\bar M|_2$, exactly the defect index change since $Y/\bar M\simeq G/K$.
\end{proof}

\subsectionanchor{isop2}
If $s$ is isolated take $\bJ=\bJ_0$ and $K=J/W$ with $b_J$ above the block of $K$. Write the odd-order element as $s$. Isolation agrees for $H$ and $K$ by \cite[Proposition~4.6]{STV} since $s$ lifts uniquely at odd order through $2$-isogenies.

\begin{prop}\label{iso-other}
Under {\rm Section~\ref{proper2}}, suppose that $B$ violates \textup{(U)} minimally at $p=2$. If $s$ is isolated, $K$ cannot be of type $ {}^3D_4,F_4,E_8,G_2$ or $E_7$.
\end{prop}
\begin{proof}
In $ {}^3D_4,F_4,E_8$ and $G_2$ outside characteristic $3$ only field automorphisms contribute at $2$ since $|\tau|=3$. Apply \cite[Theorem~5.9]{MSF}. If $S$ is of type $G_2$ in characteristic $3$, only $s=1$ is isolated for odd $|s|$ \cite[Table~9]{KQ}. Only $b_0$, the principal block of $K$, admits nonabelian defect \cite[Table~10]{KJ}. Section~\ref{proper2} excludes $b_0$ by \cite[Theorem~3.5]{MMR}, also in $E_7$.

\begin{itemize}
\item[{\bf Step 1.}] Then, we exclude unipotent $b_J$ in $E_7$.
\end{itemize}
By \cite[Table~10]{KJ} the lifted defect $\widehat R$ contains a cyclic subgroup $T$ of order $2^a$ and index $2$, with $\Z(\widehat R)=W$ of order $2$. Moreover, each $x$ outside $T$ squares centrally and acts on $T$ by a power $j$ with $2$ fixed points. Thus, $v_2(j-1)=1$ and $j^2\equiv1\bmod2^a$ imply that $j\equiv-1\bmod2^{a-1}$. The nonabelian group $R=\widehat R/W$ is dihedral. If $G/K$ is cyclic apply \ref{parity}. Otherwise $H=A$ and $q$ is square. Moreover, by \cite[Table~10]{KJ}, $2^a=(q-1)_2\ge8$ and $Q=D\cap A$ contains $R$ with index $2$.

Given $T=\langle y\rangle$ put $u=yW$. The torus $\mathbf T_0=\Z^\circ(\C_{\bJ}(y))$ is split since $y$ is conjugate into a split torus $\mathbf T$ on which elements of order dividing $q-1$ are rational, with connected centralizer of $y$. Moreover, $\dim\mathbf T_0>0$. Indeed, only one isolated vertex $v$ is of adjoint order divisible by $4$, namely that at node $4$ and order $4$ \cite[Theorem~5.1, Table~III]{Bon}. Both lifts of $v$ are of order $4$ since $\varpi_4^\vee$ is of coroot coordinates $(4,6,8,12,9,6,3)$ by the Cartan matrix. Lifts of $v$ differ by a central involution $c$. Thus, this excludes $|y|\ge8$.

The adjoint image $\mathbf T_1$ of $\mathbf T_0$ equals $\Z^\circ(\C^\circ(u))$. Since $\langle u\rangle$ is characteristic in $R$, $Q$ normalizes $\mathbf T_1$. By \ref{pcentral} take an odd-order $v\in A$ with $Q\in\Syl_2(\C_A(v))$. It centralizes $u$ and lies in $\C^\circ(u)$ since the component index divides $2$ by lifting. Thus, $v$ centralizes $\mathbf T_1$. The $Q$-stable Sylow subgroup $U$ of $\mathbf T_1^F$ lies in $Q$ of order $2^{a+1}$. Since $|U|\ge2^a$ and $Q$ is nonabelian, $U$ is cyclic of index $2$ in $Q$ from a split torus of dimension $1$. It meets $R$ in the rotations since it centralizes $u$ and $|U\cap R|\ge2^{a-1}$. A reflection of $R$ acts by a power congruent to $-1$ modulo $2^{a-1}$ and squares to $1$. Thus, $Q$ is dihedral or semidihedral. Apply \ref{parity} to $A$.

\begin{itemize}
\item[{\bf Step 2.}] Suppose that $s\ne1$ is isolated in $E_7$.
\end{itemize}
Then, $|A:K|=2$ with $H=K$ or $A$ and $G/H$ embeds in field automorphisms of $S$. By \cite[Tables~1 and~4, Proposition~5.3]{KQ} only $|s|=3$ occurs with centralizer type $A_5 A_2$. One block contains $\mathcal E_2(J,s)$ by lines $1,2$ and their Ennola duals, so $\mathcal E_2(J,s)=\Irr(b_J)$ by \cite[Theorem~9.12]{CE}.

Lift $s$ uniquely to odd-order $s'$ in the simply connected dual of $A$ with connected isogenous centralizer $\C(s')$ of equal rational order. In $\mathcal E(A,s')$ of $A$ take $\psi$ with the dimension-$6$ label of \ref{A-hook} on $A_5$ and trivial label on $A_2$. Moreover, central isogeny matches labels on $A_5,A_2$. The actions of field automorphisms $F_0$, diagonal and graph automorphisms stabilize $\nu_i$ since ranks distinguish factors. Invariance of $b_J$ and diagonal invariance of $\mathcal E(J,s)$ imply that field automorphisms stabilize $s^{\bJ^{*F}}$, the class of $s$. Thus, they stabilize $s'$. By Jordan equivariance for connected center, $\psi$ is invariant.

Twisting by $1\ne\lambda\in\Irr(A/K)$ on $A/K$ replaces $s'$ by $zs'$ for the dual central involution $z$, changing the order of $s'$. Thus, $\psi|_K$ is irreducible and inflates into $\mathcal E(J,s)$ for $s$ by \cite[Proposition~4.6]{STV}. Its degree at $2$ is twice $|\bJ^{*F}:\C_{\bJ^{*F}}(s)|_2$. Semisimple degrees attain the index at $2$. Indeed, if a $2$-element $t$ centralizes $s$, the full rational centralizer at $st$ lies in that at $s$. The Jordan denominator from the stabilizer $A_\nu$ divides the component order for disconnected $\C(st)$. Hence, the height is $1$. If $H=A$ take $\psi$ of unchanged height since $\psi_K$ is irreducible and invariant. If $H=K$ the restriction $\psi_K$ is invariant under diagonal twists of $\sigma$. Extend over cyclic $G/H$.
\end{proof}

Now, let $J=E_6^\epsilon(q)_{\rm sc}$ with algebraic group $\bJ$.

\begin{prop}\label{EX-e6}
Suppose that $b_J$ is a $2$-block of $J$ of nonabelian defect. Assume a $2$-group $P$ of field and graph automorphisms stabilizes $b_J$. Denote its odd-order element by $s$.
\par\noindent{\rm (i)}~If $s$ is isolated, some $\theta\in\Irr(b_J)^P$ satisfies $h_{b_J}(\theta)=1$.
\par\noindent{\rm (ii)}~Otherwise (i) holds or some $\theta\in\Irr_0(b_J)$ satisfies $|P:P_\theta|=2$.
\end{prop}

\begin{proof}
If $s=1$, only the principal block of $J$ admits nonabelian defect \cite[Table~10]{KJ}. Put $e=1$ if $4\mid q-1$ and $e=2$ otherwise. A Sylow $\Phi_e$-torus centralizes only a maximal torus $\mathbf T$. The relative Weyl group is $W(E_6)$ if $4\mid q-\epsilon$, otherwise $W(F_4)$ by folding. Take the reflection character $\rho$ of degree $6$ in $W(E_6)$ or the character of degree $2$ from $W(F_4)/W(D_4)\simeq S_3$. By the degree congruence modulo $\Phi_e(q)$ in \cite[proof of Proposition~4.5]{BM} some unipotent $\theta$ satisfies $\theta(1)_2=2$. Moreover, $\theta$ descends. Field and graph maps fix $\theta$ by \cite[Theorem~4.5.11]{GM}, \cite[Lemma~2.2]{U}.

\begin{itemize}
\item[{\bf Step 1.}] We determine the connected centralizer $\C^\circ(s)$ in the remaining cases.
\end{itemize}
Assume henceforth that $s\ne1$. If $s$ is isolated, $\C^\circ(s)$ is of type $A_2^3$ \cite[Table~1]{KQ}. Otherwise $\C^\circ(s)$ equals the minimal containing Levi $\bM^*$, including the quasi-isolated $D_4$ case with torus. Indeed, $s$ is isolated in $\bM^*$ with components of types $A,D$. Connected odd centralizers in $\bM^*$ are Levis by eigenspaces on $\widehat M$, lifting uniquely in adjoint orthogonal type $D$ by Section~\ref{proper2}.

\begin{itemize}
\item[{\bf Step 2.}] We compute character heights in $\tJ$ and describe the action of $P$ on the labels.
\end{itemize}
Adjoin $\mathbb G_m$ to $\bJ$ along $\mu_3$ with Frobenius power $\epsilon q$, inversion and field powers. If $3\mid q$, the geometric intersection is trivial. For $\tJ=\btJ^F$ fixed points yield $\tJ/J\simeq C_{q-\epsilon}$ and $|\tJ:J\Z(\tJ)|=(3,q-\epsilon)$. Thus, the Sylow $2$-preimage is $J\times\Z(\tJ)_2$. By \ref{fixed-general} covering blocks of $b_J$ form an odd orbit. Then, choose $P$-stable $\tb$. Its odd-order dual element $\ts$ maps to $s$ up to conjugacy \cite[Proposition~4.6]{STV}.

The centralizer $\bC$ at $\ts$ is connected since $(\btJ^*)'$ is simply connected. It maps onto $\C^\circ_{\bJ^*}(s)$ with torus kernel $\mathbf T_0$ since the image contains $\mathbf T^*$ and all root groups centralizing $s$. Thus, all components are classical. If $\ts$ is non-isolated, $\bC$ is Levi and its derived group $\bC'$ is simply connected. By \cite[Proposition~3.3]{KJ} for $\btJ$ with connected center $\Z(\btJ)$ and simple simply connected $\btJ'$, $\Irr(\tb)=\mathcal E_2(\tJ,\ts)$. Put $C=\bC^F$. Then, at $\ts t$ for a $2$-element $t\in C$ with unipotent label $\nu$ the height is $v_2(|C:\C_C(t)|)+v_2(\nu(1))$. Indeed, centralizers are connected and $|(\btJ^*)^F:C|_2$ is the common part attained at $t=1$ with trivial label $\nu=1$.

By \cite[Theorem~3.1]{CS13} elements of $P$ transport labels. Conjugating $\ts$ back determines the action on factors $H_i$ of the adjoint quotient of $\bC$ indexed by $F$-orbits. Conjugators differ by elements of $C$, so $P$ acts unambiguously. Central twists $z$ fix labels before transport. Some $H_i$ occurs since toral $\bC$ implies abelian defect in $\tJ$ by \cite[Theorem~7.7]{BDR} and in $J$ by intersection.

\begin{itemize}
\item[{\bf Step 3.}] Suppose that $P$ stabilizes a rational factor $H$.
\end{itemize}
This holds for $A_2^3$ since all $3$ factors lie in orbits of equal $2$-power length. Take $t=1$ and trivial labels outside $H$. In type $A_{m-1}^\eta$ over $Q$ with $m\ge4$ take $t=1$ and the label in \ref{A-hook} via isogeny $\pi$. If $m=2,3$ take trivial labels and $t$ with the order-$4$ eigenvalue pair $\iota,-\iota$ of \ref{UtwoA}, adding $1$ if $m=3$. When $\ts$ is non-isolated, $\SL_m^\eta(Q)$ is a rational direct factor in $\bC'$ for $\bC$. The centralizer attains all determinants $\det(g)$ through split coordinates or torus norm $N$, also via the extra line if $m=3$. Hence, a single special class $t^H$ is stable under field automorphisms of $H$ and graph and diagonal actions on $H$. Its index at $2$ is $2$ by \ref{UtwoA} and remains unchanged in $C$ by inner-diagonal action. For isolated $A_2$ factors the central product map $\pi$ from $\mathbf T\times\prod_i\SL_3$ admits odd kernel $\ker\pi$ and odd cokernel since each $\Z(\SL_3)$ is of order $3$. Thus, centralizers lift uniquely on $2$-elements across the odd kernel. Hence, $t^H$ is invariant and $|C:\C_C(t)|_2=2$. The label is trivial at $t$.

In types $D_4,D_5$ rank excludes repetition. Then, take $t=1$. In $D_5,{}^2D_5,{}^2D_4$ choose the unipotent label of degree $2$-part $2$ from \cite[Proposition~4.5, proof]{BM} via the quotient $\mathfrak S_d$ of degree $\ge3$ of the relative Weyl group $W$ and the same congruence. Moreover, labels $\nu$ are nondegenerate and invariant \cite[Theorem~4.5.11]{GM}. In $D_4$ choose a node $i$ fixed by the diagram $2$-group in $\mathfrak S_3$. The nondegenerate symbol with rows $(2,3),(0,1)$ is invariant, of degree $q^3(q^2+1)^2(q^2-q+1)/2$ by \cite[formula preceding Proposition~3.4]{Ng}. For $ {}^3D_4$ the product $\Spin_8\times\mathbf T$ induces a rational isomorphism since $A$, its kernel, embeds in $C_2^2$ with $A^F=H^1(F,A)=1$. Take the invariant unipotent degree $q^3(q+\delta)^2(q^4-q^2+1)/2$ with $\delta=\pm1$ and $4\mid q-\delta$ \cite[Appendix~E]{Cr}. Both degrees are $2$ modulo $4$. Thus, the formula yields invariant height $1$.

\begin{itemize}
\item[{\bf Step 4.}] We treat moving factors of $\bC$ and restrict to $J$.
\end{itemize}
If $P$ fixes no factor, consider dual twists $z$ from $\tJ/J$ with $z\ts$ rationally conjugate to $\ts$. They induce an odd permutation group $C_0$ modulo inner action. Transport of $z$ implies that $P$ normalizes $C_0$. Moreover, a stable $C_0$-orbit contains a fixed $H_i$. By \ref{UtwoA} split a moving $P$-orbit on the set of $C_0$-orbits into two halves. At $t=1$ take Steinberg labels on one half $\Lambda$ and trivial labels elsewhere. Thus, characters $\tc,\tc'$ of height $0$ restrict disjointly since a relating twist $z$ must stabilize $\Lambda$.

Restriction to $J$ is multiplicity free since $\tJ/J$ is cyclic. Length is odd by $|\tJ:J\Z(\tJ)|$. Heights agree since the central factor $\Z(\tJ)_2$ enters the defect in $J\times\Z(\tJ)_2$ with odd index. Equidistribution among blocks $b_J^g$ leaves oddly many constituents in $b_J$. Thus, the stabilizer fixes one $\theta$ in $b_J$ with unchanged orbit length.
\end{proof}

\needspace{5\baselineskip}
\begin{cor}\label{EX-e6done}
The group $K$ of {\rm Section~\ref{u2}} is neither of type $E_6$ nor of type $ {}^2E_6$.
\end{cor}
\begin{proof}
Since the diagonal group $\Delta$ is odd, conjugate $P$ into field and graph automorphisms. If $K=J/W$, these stabilize $W$ and $G\simeq K\rtimes P$ by \ref{odd-mult}. Central passage to $J$ yields nonabelian defect in $b_J$ and $W$ acts trivially. Moreover, the character $\theta$ from \ref{EX-e6} extends to $J\rtimes P_\theta$ by cyclicity in twisted type. For $E_6(q)$ apply \cite[Theorem~3.10, proof, end]{CS19}. If $P_\theta$ is noncyclic, the graph involution $\gamma$ belongs to $P_\theta$. Thus, the central character of $\theta$ is trivial. Put $J_0=J\Z(\tJ)$ in the regular embedding $\tJ$. Depending on $|\theta^\Delta|$, apply that argument to a $P_\theta$-invariant extension of $\theta$ or to the character induced from $J_0$. Then, restrict to $J\rtimes P_\theta$, descend modulo $W$ and induce to height $h_{b_J}(\theta)+\log_2|P:P_\theta|=1$ in $B$.
\end{proof}

\subsection{Proof of Theorem~\ref{EMtotal}}
\begin{proof}%Proof of Theorem~\ref{EMtotal}
If $D$ is abelian, $\mh(B)=\mh(D)=\infty$ by \cite{KQ}. Otherwise suppose that $\mh(B)\ne\mh(D)$. Choose $B$ minimal as in Theorem~\ref{thm:reduction}. Then, $K=\OO^p(G)$ is quasisimple and $G=KD$. By \cite[\S3, Theorem~4.2]{MSF}, $S=K/\Z(K)$ is of Lie type in characteristic $\ell\ne p$.

Suppose that $\mh(D)>\mh(B)$. Since $Z=\Z(G)$, Theorem~\ref{thm:reduction}(iii) implies that $P=DZ/Z$ satisfies $\mh(P)=r>1$. If $p$ is odd, $P$ is the image of $D$ on $S$. Hence, Lemma~\ref{component-height}(ii) with $N=K$ yields $\mh(P)=1$, a contradiction. If $p=2$ and $S$ is classical, apply Propositions~\ref{twolin}, \ref{twosp} and \ref{twoorth}. If $S$ is exceptional, apply Propositions~\ref{smalltwo} and \ref{big2}. Thus, $\mh(D)\le\mh(B)$.

Now, suppose that $\mh(B)>\mh(D)$. Each proper section $H/L$ of $G$ satisfies $|H/L:\Z(H/L)|\le |H:\Z(H)|\le |G:\Z(G)|$. Since $|H/L|<|G|$, minimality covers the sections $H/L$ in \cite[\S5]{MSF}, including proper Levi extensions in $G/Z_0$ for $Z_0\le\Z(G)$.

If $p$ is odd, only $p=3$ remains by \cite[Theorems~3, 4.2 and~5.12]{MSF}. Either $G/K$ induces triality on $S$ of type $D_4$ or $G/K$ induces non-field automorphisms on $S$ of type $E_6^\epsilon$. Proposition~\ref{e6up} excludes $E_6^\epsilon$. If $S$ is of type $D_4$ outside Lemma~\ref{known}, triality at $p=3$ contradicts the argument for $N=K$ in the proof of Theorem~\ref{thm:reduction}. Otherwise $R=D\cap K$ is nonabelian by Proposition~\ref{common-transfer}. Since triality $\tau$ permutes the multiplier involutions of $S$ transitively when present, $K=S$. Then, $D$ normalizes $R$ and induces triality on $S$. By Lemmas~\ref{pcentral}(ii) and \ref{trial-full}, $R\in\Syl_3(K)$. Thus, the block $b$ below $B$ on $K$ is of full defect. Proposition~\ref{trial-U} yields $\chi\in\Irr(B)$ with $h_B(\chi)=1$, since an extension from $K$ to $G$ keeps the height by \eqref{RR-cl}. Hence, $\mh(B)=1\le\mh(D)$.

Finally, suppose that $p=2$. Proposition~\ref{UtwoA} excludes type $A$ and Corollary~\ref{EX-e6done} excludes $E_6^\epsilon$. In Section~\ref{proper2} the quotient $G/H$ is cyclic by Proposition~\ref{Dsplit} in split $D_l$ and by the description of $\Out(S)$ otherwise. Hence, $s$ is isolated by Proposition~\ref{cycfull}. If $S$ is classical, $B$ is principal and \cite{AGS} yields $\mh(B)\le\mh(D)$. Proposition~\ref{iso-other} excludes the remaining exceptional types $S$. Thus, $\mh(B)=\mh(D)$ in every case.
\end{proof}

\end{document}